\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{cyrletters}{"58}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\calE}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\BoxAv}{\mathbb E_{\rm box}}
\newcommand{\CondAv}{\mathbb E_{\rm cond}}
\newcommand{\unif}{\mathbb E_*}
\newcommand{\loc}{\mathbb E_{\rm loc}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\Reg}{Reg}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Elliptic curve central values and Tate--Shafarevich groups]{Moments and value distribution of elliptic curve central $L$-values and Tate--Shafarevich group orders}
\author[Axiom Math]{Axiom Math\\Lead Investigator: Jesse Thorner}
\hypersetup{
  pdftitle={Moments and value distribution of elliptic curve central L-values and Tate--Shafarevich group orders},
  pdfauthor={Axiom Math},
  pdfkeywords={Elliptic curves, central L-values, Tate--Shafarevich groups, Birch--Swinnerton-Dyer formula, moments, value distribution}
}
\begin{document}

\begin{abstract}
For an elliptic curve $E/\Q$, let $\Sha(E/\Q)$ denote its Tate--Shafarevich group and $L(s,E)$ its Hasse--Weil $L$-function. We prove that for every fixed $k>0$, each of the mean values of $(H^{-1/12}\#\Sha(E/\Q))^k$ and $L(1/2,E)^k$, averaged over all rational elliptic curves of naive height at most $H$, has order of magnitude between $(\log H)^{k^2/10-k/2+o_k(1)}$ and $(\log H)^{k(k-1)/2}$. We use the strong Birch--Swinnerton-Dyer theorem, GRH for Hasse--Weil $L$-functions, and, for the lower moments, GRH for Dirichlet $L$-functions.  We also prove one-sided central limit theorems for $H^{-1/12}\#\Sha(E/\Q)$ and the positive values of $L(1/2,E)$, also averaged over all rational elliptic curves of naive height at most $H$.  The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

\subsection{Moments of central values}
Every elliptic curve over $\Q$ has a unique short equation $y^2=x^3+ax+b$ with $a,b\in\Z$, $4a^3+27b^2\ne0$, and $(a,b)$ primitive, that is, with no prime $p$ such that $p^4\mid a$ and $p^6\mid b$. Its naive height is $h(E)=\max(4|a|^3,27b^2)$, and $\calE(H)$ is the set of $\Q$-isomorphism classes with $h(E)\le H$. Bhargava and Shankar \cite{bs2,bs} ordered elliptic curves this way to show that the average size of the $2$- and $3$-Selmer groups is $3$ and $4$, that the average rank is bounded, and that a positive proportion of curves have rank zero. With $L(s,E)$ normalized to have center $1/2$, this paper concerns the moments $\sum_{E\in\calE(H)}L(1/2,E)^k$ for real $k>0$ and, through the Birch--Swinnerton-Dyer formula, the moments of the order of the Tate--Shafarevich group $\Sha(E/\Q)$ over $\calE(H)$, including curves of positive rank.

The distinction between central values and group orders matters in positive rank. By the strong Birch--Swinnerton-Dyer theorem, the central value vanishes there, but the group order enters the first nonzero central Taylor coefficient through a formula that also involves the regulator. The normalization $H^{-1/12}\#\Sha(E/\Q)$ uses the family cutoff $H$, not the individual height.

For families of $L$-functions with orthogonal symmetry Keating and Snaith \cite{ks} conjectured, from random matrix theory, that the $k$th moment of the central values grows like the size of the family times the $k(k-1)/2$th power of the logarithm of the conductor, and Conrey, Farmer, Keating, Rubinstein and Snaith \cite{cfkrs} refined the prediction to a full asymptotic. For the quadratic twists of a fixed elliptic curve the first moment has the predicted order of magnitude \cite[Lemma~6.3.3]{ppvw}. For a level-one cuspidal Hecke eigenform $f$ of weight divisible by $4$, Soundararajan and Young \cite[Theorem~1.2]{sy} proved the conjectured second-moment asymptotic for twists by characters of positive fundamental discriminants $8d$ with $d$ odd and squarefree. They assume the generalized Riemann hypothesis for the quadratic twists of $f$, for $\zeta(s)$, and for $L(s,\Sym^2 f)$. Upper bounds of the conjectured order of magnitude up to an arbitrarily small power of this logarithm follow on the generalized Riemann hypothesis from Soundararajan's method \cite[Section~4]{sound}, and Harper \cite{harper} removed this factor for the Riemann zeta function by treating many Dirichlet polynomials at once. Radziwi\l\l{} and Soundararajan \cite{rs} studied the quadratic twists $E_d$ of a fixed elliptic curve of conductor $N$, restricting to fundamental discriminants $d$ coprime to $2N$ for which the twist has root number $+1$. They proved unconditional sharp upper moment bounds for $0\le k\le1$ and a Gaussian upper-tail bound for $\log L(1/2,E_d)$ centered at $-\tfrac12\log\log|d|$. They also formulated a corresponding conjecture for $\log(\#\Sha(E_d)/\sqrt{|d|})$ \cite[Conjecture~1]{rs}. Lower bounds come from the method of Rudnick and Soundararajan \cite{pnas}, which compares the moment with a mixed moment against a short Dirichlet polynomial; Radziwi\l\l{} and Soundararajan \cite{rs-cont} extended it to all real $k\ge1$.

The family of all elliptic curves is harder because the distribution of its root numbers is not known. Brumer \cite{brumer} and Heath-Brown \cite{hb} bounded the average analytic rank by $2.3$ and $2$, respectively, on the generalized Riemann hypothesis. Young \cite[Section~1.2]{young} obtained the bound $25/14$ by combining a prime-sum estimate under the generalized Riemann hypothesis for Dirichlet $L$-functions with the Riemann hypothesis for elliptic curve $L$-functions. Young also evaluated the smoothly weighted average of the first sum in an unbalanced approximate functional equation of length $X^\nu$ for every $\nu<7/9$ \cite[Theorem~1.4]{young}. The proof uses the Riemann hypothesis for the elliptic curve and symmetric-square $L$-functions in the preliminary reduction and the Dirichlet generalized Riemann hypothesis in the remainder estimate \cite[Sections~4.1--4.2, 4.5 and~4.7]{young}. His family consists of curves with positive coefficients $a,b$, with $b$ odd and no prime $p$ such that both $p^2\mid a$ and $p^3\mid b$. The weight is a nonnegative smooth function of $(a/X^{1/3},b/X^{1/2})$ with compact support in the positive quadrant. On the arithmetic side Delaunay \cite{delaunay} proposed Cohen--Lenstra type heuristics for $\Sha$, and Park, Poonen, Voight and Wood \cite[Theorem~6.4.2(c)]{ppvw} showed, assuming the Birch--Swinnerton-Dyer formula and that the average of $L(1/2,E)$ over curves of height at most $H$ is $H^{o(1)}$ \cite[Conjecture~6.3.2]{ppvw}, that the average over these curves of the quantity equal to $\#\Sha(E/\Q)$ in rank zero and to $0$ in positive rank is $H^{1/12+o(1)}$.

\subsection{Results}
All height-family estimates are as $H\to\infty$.

\begin{theorem}\label{main}
For every fixed $k>0$,
\begin{equation}\label{Zheadline}
 (\log H)^{k^2/10-k/2+o_k(1)}
 \ll_k\frac{1}{\#\calE(H)}\sum_{E\in\calE(H)}L(1/2,E)^k
 \ll_k(\log H)^{k(k-1)/2}
\end{equation}
and
\begin{equation}\label{actualmoments}
 H^{k/12}(\log H)^{k^2/10-k/2+o_k(1)}
 \ll_k\frac{1}{\#\calE(H)}\sum_{E\in\calE(H)}(\#\Sha(E/\Q))^k \ll_k H^{k/12}(\log H)^{k(k-1)/2}.
\end{equation}
\end{theorem}

Both averages are over the full height family. The upper exponent $k(k-1)/2$ is negative for $0<k<1$. Proposition~\ref{precise-lower-moments} gives the explicit powers of $\log\log H$ absorbed into the lower bounds. Rank-zero curves supply the lower bound for the group-order moment in Section~\ref{momentsect}; the upper bound uses estimates for the leading coefficient and the regulator in arbitrary rank, developed in Sections~\ref{allrank-arith} and~\ref{allrank-mom}.

At $k=1$ the theorem gives $H^{o(1)}$ for the average central value and $H^{1/12+o(1)}$ for the average group order. The central-value conclusion was conjectured in \cite[Conjecture~6.3.2]{ppvw} and first proved by Huang \cite[Theorem~1.1]{huang}.

\subsection{Relation to previous work}
Huang \cite[Theorem~1.1]{huang} proved that for every $\varepsilon>0$
\[
 (\log H)^{-\frac{101}{18}-\varepsilon}\ll_\varepsilon\frac1{\#\calE(H)}\sum_{E\in\calE(H)}L(1/2,E)\ll(\log H)^{\frac{1}{2}}\log\log H.
\]
He deduced from the Birch--Swinnerton-Dyer formula that the average over these curves of $\#\Sha(E/\Q)$, counted as zero in positive rank, is $H^{1/12+o(1)}$ \cite[Corollary~1.3]{huang}. At $k=1$ Theorem~\ref{main} improves both bounds, to $(\log H)^{-2/5+o(1)}$ and $O(1)$. His lower bound follows the same plan as ours: Young's unbalanced approximate functional equation, Poisson summation in the coefficients, and an average over small quadratic twists in which the dual sum is bounded by Cauchy's inequality. He evaluates a long sum of length slightly beyond $H^{2/3}$ with Gallagher's hybrid large sieve \cite{gallagher} where we use Dirichlet GRH and elliptic RH, and he twists by primes $d\equiv1\bmod 24$ of size $(\log H)^{1+\delta}$, grouping the curves by the squarefree part of the ratio of discriminant to conductor. His upper bound combines the long sum with a mean square estimate for the short dual sum, whereas ours rests on Lemma~\ref{pointwise} and Harper's method, which also give the higher moments.

Huang \cite[Remark~1.2]{huang} suggested that the upper bounds for $\log L$ of Soundararajan and Chandee, combined with Harper's method, may give the bound $O(1)$ for the first moment under the generalized Riemann hypothesis for $L(s,E)$ and $L(s,\Sym^2E)$. We carry this out in the upper bound of Theorem~\ref{main}, using only the Riemann hypothesis for $L(s,E)$.

\subsection{Value distribution}
We study the value distribution of positive central values and normalized group orders by bounding the upper tails of their logarithms. The bounds come from a pointwise comparison with a short prime sum. The proofs are in Sections~\ref{tailsect} and~\ref{allrank-tail}, respectively.

\begin{theorem}\label{clt}
Let $\bar\Phi(V)=(2\pi)^{-1/2}\int_V^\infty e^{-t^2/2}\,dt$. Uniformly for $V\in\R$, as $H\to\infty$,
\begin{equation}\label{tails}
 \frac{\#\left\{E\in\calE(H):\;L(1/2,E)>0,~\frac{\log L(1/2,E)+\frac12\log\log H}{\sqrt{\log\log H}}\ge V\right\}}{\#\calE(H)}
 \le \bar\Phi(V)+O\!\left(\frac{\log\log\log H}{\sqrt{\log\log H}}\right)
\end{equation}
and
\begin{equation}\label{actualtail}
 \frac{\#\left\{E\in\calE(H): \frac{\log(H^{-1/12}\#\Sha(E/\Q))+\frac12\log\log H}{\sqrt{\log\log H}}\ge V\right\}}{\#\calE(H)}
 \le \bar\Phi(V)+O\!\left(\frac{\log\log\log H}{\sqrt{\log\log H}\,\log\log\log\log H}\right).
\end{equation}
\end{theorem}

The group-order numerator includes curves of all ranks. In both bounds the Gaussian term has coefficient one and the error is additive. These are upper bounds, not limit laws or relative tail estimates.

The curves with $L(1/2,E)=0$, among them all curves of root number $-1$, are omitted from the numerator of the central-value proportion in \eqref{tails} but not from its denominator. Keating and Snaith \cite[Section~3.2, equation~(79)]{ks} conjectured a Gaussian limit for the logarithms of central values in conductor-ordered families with even orthogonal symmetry. For curves of root number $+1$ ordered by naive height, the analogous prediction is that $\log L(1/2,E)$, centered at $-\tfrac12\log\log H$ and scaled by $\sqrt{\log\log H}$, tends in distribution to a standard Gaussian, with vanishing central values assigned logarithm $-\infty$. If this Gaussian law holds and the root-number-$+1$ subfamily has limiting proportion $1/2$ in $\calE(H)$, then the central-value proportion in \eqref{tails} tends to $\bar\Phi(V)/2$ for each fixed $V$. Theorem~\ref{clt} gives only an upper bound, with Gaussian term $\bar\Phi(V)$, because the method does not separate the two root numbers.

In the twist family, Radziwi\l\l{} and Soundararajan \cite[Theorem~2]{rs} fix a curve of conductor $N$ and take the proportion among fundamental discriminants $|d|\le X$ coprime to $2N$ for which the twist has root number $+1$. They obtain the upper bound $\bar\Phi(V)+o(1)$ for each fixed threshold $V$ as $X\to\infty$, with centering and scaling given by $-\tfrac12\log\log|d|$ and $\sqrt{\log\log|d|}$, respectively.

\subsection{Simultaneous windows}
Write $\mathcal R_0(H)=\{E\in\calE(H):\rk E(\Q)=0\}$. The central-value lower bound uses a restricted first moment of $L(1/2,E)$ on bands defined by a prime sum. Its analytic inputs are Dirichlet GRH and the Riemann hypothesis for standard elliptic $L$-functions. Interpolation gives the moment lower bound on each band. For group orders we first restrict the twists by a Tamagawa bound, then use that bound and the strong Birch--Swinnerton-Dyer theorem to transfer the contribution from curves with $L(1/2,E)>0$. The simultaneous windows for central values and normalized orders are a separate consequence of the band estimates, given in Proposition~\ref{sim}.

\begin{proposition}\label{sim-headline}
For each fixed $u\ge0$, a proportion at least $(\log H)^{-5u^2/2-o(1)}$ of the curves in $\calE(H)$ lie in $\mathcal R_0(H)$ and satisfy
\[
 L(1/2,E)=(\log H)^{u-1/2+o(1)},\qquad
 H^{-1/12}\#\Sha(E/\Q)=(\log H)^{u-1/2+o(1)}.
\]
\end{proposition}

To deduce Proposition~\ref{sim-headline} from Proposition~\ref{sim}, fix $u$ and apply the latter with $\varepsilon=1/j$ for each positive integer $j$. For each $j$ choose a height threshold $H_j$ beyond which both windows hold as in Proposition~\ref{sim} and the implied lower-bound constant is at least $(\log H)^{-1/j}$. The resulting proportion is at least $(\log H)^{-5u^2/2-2/j}$ for $H\ge H_j$. Choose the thresholds strictly increasing and unbounded. On $H_j\le H<H_{j+1}$ use the estimates for $j$; then $j\to\infty$ with $H$, giving the asserted proportion and the two simultaneous windows.

Taking $u=k/5$ in Proposition~\ref{sim-headline} gives the lower exponent $k^2/10-k/2$ in Theorem~\ref{main}, since the proportion is measured against the full family.

\subsection{Recent results used in the proofs}\label{inputs}
We use three recently proved theorems. We record the statements in the forms needed below.
\begin{enumerate}[leftmargin=*,label=\textnormal{(\arabic*)}]
 \item Dirichlet GRH \cite{dir} gives zero-freeness in $\Re s>1/2$ for $L(s,\chi)$, the meromorphic continuation of $\sum_{n\ge1}\chi(n)n^{-s}$. This applies to characters of every positive modulus, with the pole at $s=1$ for principal characters understood separately. For an imprimitive character the extra finite Euler factors are nonzero in this half-plane.
 \item All zeros of the completed standard $L$-function of each elliptic curve over $\Q$ lie on $\Re s=1/2$ in the unitary normalization \cite[Theorem~1.1]{erh}. We refer to this result as elliptic RH. We do not use the symmetric-square result in \cite[Theorem~1.3]{erh}.
 \item The strong Birch--Swinnerton-Dyer theorem \cite[Theorem~1.1 and equation~(1.1), p.~1]{strongbsd} gives finiteness of the Tate--Shafarevich group, equality of algebraic and analytic ranks, and the exact all-prime leading-coefficient formula for every elliptic curve over $\Q$.
\end{enumerate}
Elliptic RH is the only one of these results used for the central-value upper moment and upper tail. The group-order bounds also use the strong Birch--Swinnerton-Dyer theorem. The lower moment bounds and simultaneous windows use Dirichlet GRH in evaluating the long sum. The height-family count and the order-zero band count use none of these inputs.

\subsection{Method of proof}
For the upper bound we bound $\log L(1/2,E)$ above by a short sum over primes, using the explicit formula in the form of Soundararajan \cite{sound} and Chandee \cite{chandee} and keeping the first nonzero Taylor coefficient at the center (Lemma~\ref{pointwise}). Harper's multiscale argument \cite{harper} then compares the moments with those of a model with independent local variables, because polynomials in the normalized traces of Frobenius at small primes have essentially the same average over the integer points of a box as over independent residue classes. Because the prime-square terms are included in the local averages, no bound for the symmetric square at the center is needed.

No cancellation is known between the root numbers of the full family and the dual sum of the approximate functional equation, so for the lower bound we twist base curves $y^2=x^3+ax+b$, with $a$ of size $X^{1/3}$ and $b$ of size $X^{1/2}$, by squarefree integers $d\equiv1\bmod 12$ of size $D$, at most a power of $\log X$. As in Young \cite{young}, the first sum of the approximate functional equation has length about $X^{0.76}$, and we evaluate its average over the base curves for each $d$, using Dirichlet GRH and elliptic RH. The squarefull part of this sum is controlled on average over the box, without a pointwise symmetric-square estimate. The dual sum is multiplied by the root number of the twist, which is the unknown root number of the base curve times the quadratic character of $d$ at the conductor of the base curve. After the Cauchy--Schwarz inequality over the base curves only the second factor remains, and since it oscillates in $d$ the dual contribution is small. The passage to a height cutoff costs a factor $D^{-4}$ in the number of twisted curves.

To reach the moments we combine the mixed-moment method of Rudnick and Soundararajan \cite{pnas} with a restriction on the size of a sum over primes. In place of their Dirichlet polynomial we use a polynomial in the traces of Frobenius that approximates a weighted bump function of this sum about a chosen center and is bounded above by a scaled indicator of an event on which the sum lies within $O(1)$ of that center. On this event we bound the first moment from below (Section~\ref{mixedsect}) and the moments of order $0$ and of a fixed order $q\in(1,2)$ from above (Lemma~\ref{bandzero} and Proposition~\ref{sharp}), with matching powers of $\log H$. H\"older's inequality then gives the $k$th moment, interpolating between the orders $k$, $1$ and $q$ when $0<k<1$, and the optimal choice of the center, given the factor $D^{-4}$, gives the exponent $k^2/10-k/2$.

The lower moment bound for group orders and the simultaneous windows use the rank-zero specialization \eqref{bsd} of the Birch--Swinnerton-Dyer formula. The real period is $\gg H^{-1/12}$ for every curve of height at most $H$ and $\asymp H^{-1/12}$ on the twists. Torsion is bounded, and the Tamagawa product on the twists is at most $4^{1+\omega(d)}$. Restricting to twists with controlled Tamagawa product excludes only a proportion $o(1)$ of the twists (Lemma~\ref{tam}). We count the resulting rank-zero curves without duplication and divide their contribution by $\#\calE(H)\asymp H^{5/6}$.

The full-family upper moment and upper tail for $\Sha$ use the leading coefficient and regulator in \eqref{bsd-all}. On curves of sufficiently large conductor, a lower bound for the regulator controls the rank-dependent factor in the bound for the leading coefficient. Proposition~\ref{large-conductor} shows that the remaining curves are sparse. It also gives the pointwise bound $\#\Sha(E/\Q)\ll_\varepsilon h(E)^{1/12+\varepsilon}$, using the strong Birch--Swinnerton-Dyer theorem and elliptic RH. The moment estimate needs this bound because sparsity alone does not control the contribution from these curves. In the multiscale argument, we detect ranks exceeding the scale-dependent bound by a separate prime sum. Its joint tilted mean with the moment weight introduces only a bounded factor.

For the full-family Gaussian bound we use two prime cutoffs in a single distribution function. The sum over the smaller primes carries most of the variance. We compare the contribution from the remaining primes and the prime-square terms jointly with that sum, rather than estimating a separate tail for the remainder. This comparison preserves the Gaussian term with coefficient one and permits the smaller additive error in \eqref{actualtail}.

\subsection{Organization}
Section~\ref{normsect} fixes the normalization and records the leading-coefficient formula and its rank-zero specialization. Sections~\ref{basebox}--\ref{heightsect} choose the twists, bound the dual sum, evaluate the long sum, and give period and Tamagawa estimates. Sections~\ref{polysect} and \ref{approxsect} compare averages of polynomial weights with averages over independent models and construct the polynomials that approximate the bump functions. Section~\ref{sharpsect} proves the central-value upper estimates, Section~\ref{mixedsect} the restricted first-moment lower bound, and Section~\ref{momentsect} derives the moment lower bounds and Proposition~\ref{sim}. Section~\ref{tailsect} proves the upper-tail bound for central values. Sections~\ref{allrank-arith}--\ref{allrank-tail} prove the upper moment and upper-tail bounds for group orders. All logarithms are natural.

\section{Normalization and arithmetic results}\label{normsect}
We specify the normalization of the $L$-function and the regulator, then count the curves in the height family.

Each $\Q$-isomorphism class has a unique primitive integral short equation. Starting with a short equation over $\Q$, we clear denominators by scaling and then remove common fourth and sixth powers from the respective coefficients. Two rationally isomorphic short equations have coefficients related by $(a,b)\mapsto(u^4a,u^6b)$ for some $u\in\Q^\times$. In lowest terms, a prime dividing the numerator of $u$ would violate primitivity of the target, and a prime dividing its denominator would violate primitivity of the source. The same argument applies if one coefficient is zero, since every prime power divides zero. The pair $(0,0)$ is singular and thus excluded. Consequently $u=\pm1$ and the coefficients coincide.

\subsection{\texorpdfstring{$L$}{L}-functions}
We use the unitary normalization, in which the Euler products converge absolutely for $\Re s>1$ and the functional equation relates the completed $L$-function at $s$ to its dual at $1-s$. We write $\mathrm i=\sqrt{-1}$ for the imaginary unit and reserve $i$ for an index.

Let $E/\Q$ have conductor $N_E$. At a prime $p$, define $a_E(p)$ as $p+1$ minus the number of points on the projective reduction of a minimal equation, counting the singular point at a prime of bad reduction. Put $\lambda_E(p)\coloneqq a_E(p)/\sqrt p$. With $\ind$ denoting an indicator, we have
\[
 L(s,E)=\prod_p\bigl(1-\lambda_E(p)p^{-s}+\ind_{p\nmid N_E}p^{-2s}\bigr)^{-1}
 \qquad (\Re s>1).
\]
By modularity \cite[Theorem~A]{mod}, the completed function is entire of order one and satisfies
\begin{equation}\label{unitary}
 \Lambda(s,E)\coloneqq\Bigl(\frac{\sqrt{N_E}}{2\pi}\Bigr)^s
 \Gamma(s+1/2)L(s,E),\qquad
 \Lambda(s,E)=\epsilon_E\Lambda(1-s,E),
\end{equation}
where $\epsilon_E\in\{1,-1\}$ is the root number. Write $\alpha_p,\beta_p$ for the reciprocal roots of the unitary local polynomial at $p$, adjoining zeros when the degree is less than two. Both have modulus at most one, by Hasse's bound at good primes and the local factor at bad primes.

For a Dirichlet character $\chi$ modulo $m_\chi$, let $\chi^*$ be its primitive inducing character. Comparing the Euler products on $\Re s>1$ and then continuing meromorphically gives
\begin{equation}\label{dirichlet-factorization}
 L(s,\chi)=C_\chi(s)L(s,\chi^*),\qquad
 C_\chi(s)\coloneqq\prod_{p\mid m_\chi}(1-\chi^*(p)p^{-s}).
\end{equation}
For primitive $\chi$, the dual $L$-function is $L(s,\overline\chi)$. The character of modulus one has $L$-function $\zeta$. We estimate the finite factors $C_\chi(s)$ in Section~\ref{rawlong}.

\subsection{Positivity and the leading-coefficient formula}
The first nonzero Taylor coefficient of $L(s,E)$ at $1/2$ is positive. Indeed, on the real ray $s>1/2$ the function is real, nonzero by elliptic RH, and tends to $1$ as $s\to+\infty$, so it is positive throughout. Continuity gives $L(1/2,E)\ge0$. If the order of vanishing is $j$, then the limit of $L(s,E)/(s-1/2)^j$ from the right is nonnegative and, by definition of $j$, nonzero.

The arithmetic factors in the leading-coefficient formula use minimal models and the full real period. Write $\Sha(E/\Q)$ for the kernel of $H^1(\Q,E)\to\prod_v H^1(\Q_v,E)$ and set $T_E\coloneqq\#E(\Q)_{\rm tors}$. If $\omega_E$ is a minimal N\'eron differential, put $\Omega_E\coloneqq\int_{E(\R)}|\omega_E|$, integrating over all real components. At each finite prime put $c_p(E)\coloneqq[E(\Q_p):E_0(\Q_p)]$, where $E_0(\Q_p)$ consists of the points with nonsingular reduction on a minimal model. Let $C_E\coloneqq\prod_{p<\infty}c_p(E)$ and $r\coloneqq\rk E(\Q)$.

We normalize the regulator using the divisor $2[0]$. For $P\in E(\Q)$, write $h_{\mathbb P^1}(x(P))$ for the absolute logarithmic Weil height under the map $x:E\to\mathbb P^1$, with $x(0)=\infty$. This height is $\log\max(|a|,|b|)$ at a reduced fraction $a/b$ and is zero at infinity. The pole divisor of $x$ is $2[0]$, so the height associated with this divisor gives the diagonal of the regulator pairing:
\begin{equation}\label{height-normalization}
 B_E(P,P)=\widehat h_{2[0]}(P)
 =\lim_{j\to\infty}4^{-j}h_{\mathbb P^1}(x([2^j]P)).
\end{equation}
The pairing $B_E$ is the symmetric bilinear polarization of this quadratic form. We write $\Reg_E$ for the determinant of its matrix on a $\Z$-basis of $E(\Q)/E(\Q)_{\rm tors}$, with the empty determinant equal to $1$.

\begin{lemma}\label{rankbridge}
The function $L(s,E)$ has order of vanishing $r$ at $1/2$. With $L_E^*\coloneqq L^{(r)}(1/2,E)/r!$, the order of the finite group $\Sha(E/\Q)$ is
\begin{equation}\label{bsd-all}
 \#\Sha(E/\Q)=\frac{T_E^2 L_E^*}{\Omega_E C_E\Reg_E}.
\end{equation}

In rank zero, $L(1/2,E)>0$ and
\begin{equation}\label{bsd}
 L(1/2,E)=\frac{\Omega_E\#\Sha(E/\Q)\prod_p c_p(E)}{T_E^2}.
\end{equation}
Conversely, if $L(1/2,E)>0$, then $E$ has rank zero and satisfies \eqref{bsd}.
\end{lemma}

\begin{proof}
Theorem~1.1 of \cite{strongbsd} gives finiteness of $\Sha(E/\Q)$, equality of the algebraic and analytic ranks, and the leading-coefficient formula in the arithmetic normalization with center $1$. The change of variable from $s$ to $s+1/2$ preserves both the order of vanishing and the leading Taylor coefficient. The real period in that formula includes all real components, and the regulator uses the pairing in \eqref{height-normalization}. This yields \eqref{bsd-all}.

If $r=0$, then $L_E^*=L(1/2,E)$ and $\Reg_E=1$. Rearranging \eqref{bsd-all} gives \eqref{bsd}, whose right-hand side is positive. Conversely, $L(1/2,E)>0$ implies that the analytic rank is zero. Rank equality then gives $r=0$, so the same formula applies.
\end{proof}

\subsection{Conventions}
All logarithms are natural. We write $f\ll g$ or $f=O(g)$ if $|f|\le Cg$ for a constant $C$, and $f\asymp g$ if $f\ll g\ll f$ with $f,g$ nonnegative. Implied constants may depend on fixed weights, cutoffs, parameter ranges, and any indicated subscripts. The notation $o(1)$ refers to the limit as the size parameter tends to infinity with all fixed parameters held constant.

We write $\mathbb P$, $\E$, and $\operatorname{Var}$ for probability, expectation, and variance under the law specified by the subscript. A finite nonempty set in the subscript denotes the uniform law on that set.

We denote the greatest common divisor by $(m,n)$ and the M\"obius, totient, and divisor functions by $\mu$, $\varphi$, and $\tau$, respectively. For a positive integer $n$, write $\omega(n)$ for the number of distinct prime factors and $\rad(n)$ for their product. Put $x_+\coloneqq\max(x,0)$. The letter $p$ denotes a prime and $v_p$ its valuation. We write $\int_{(c)}$ for integration upward on the line of real part $c$.

A form of H\"older's inequality will convert a restricted first moment into a lower bound for a higher moment. On a finite measure space, if $k>1$, $Z\in L^k$ is nonnegative, and $f$ has finite nonzero $L^{k/(k-1)}$ norm, then $Zf$ is integrable and
\begin{equation}\label{mixedholder}
 \int Z^k\ge\frac{|\int Zf|^k}{\bigl(\int |f|^{k/(k-1)}\bigr)^{k-1}}.
\end{equation}
Rudnick and Soundararajan \cite{pnas} take $f$ to be a short Dirichlet polynomial. We take $f$ to be the indicator that a sum over primes belongs to an interval of bounded length.

\subsection{Size of the family}\label{height-population}
We count primitive short equations of height at most $H$ by M\"obius inversion. Let $\mathsf B_H$ be the set of integer pairs in the rectangle $|a|\le A_H\coloneqq(H/4)^{1/3}$, $|b|\le B_H\coloneqq(H/27)^{1/2}$. For $z\ge2$, let $\mathcal P_z$ consist of the pairs in $\mathsf B_H$ satisfying the primitivity conditions at primes $p\le z$, without imposing nonsingularity.

There are $O(H^{1/2})$ pairs on the axes. There are at most two singular pairs for each fixed $a$, since singularity requires $4a^3+27b^2=0$. For pairs with $ab\ne0$, the simultaneous divisibilities $n^4\mid a$ and $n^6\mid b$ require $n\le H^{1/12}$. Inverting the primitivity condition gives the following count of primitive pairs with $ab\ne0$:
\begin{equation}\label{full-population-count}
 \begin{aligned}
 4\sum_{n\le H^{1/12}}\mu(n)
 \Bigl\lfloor\frac{(H/4)^{1/3}}{n^4}\Bigr\rfloor
 \Bigl\lfloor\frac{(H/27)^{1/2}}{n^6}\Bigr\rfloor
 &=\frac{4(H/4)^{1/3}(H/27)^{1/2}}{\zeta(10)}+O(H^{1/2}).
 \end{aligned}
\end{equation}
The factor $4$ counts the two signs of each nonzero coefficient. Replacing the floors by their arguments gives a total error of $O(H^{1/2})$, by summing $O(A_H/n^4+B_H/n^6+1)$. Extending the remaining series to $1/\zeta(10)$ adds a tail of size $O(H^{-3/4})$ before multiplication by $4A_HB_H$. Removing singular pairs and accounting for those on the axes gives $\#\calE(H)=4A_HB_H/\zeta(10)+O(H^{1/2})$.

The unique primitive short equation identifies $\calE(H)$ with a subset of $\mathcal P_z$. Away from the axes and the singular locus, every pair in the difference fails the primitivity test at some $p>z$. For each such $p$, at most $4A_HB_H/p^{10}$ pairs with $ab\ne0$ satisfy $p^4\mid a$ and $p^6\mid b$. Summing this bound and allowing for the $O(H^{1/2})$ exceptional pairs yields
\begin{equation}\label{all-population-ratio}
 \frac{\#\mathcal P_z}{\#\calE(H)}=1+O(z^{-9}+H^{-1/3}).
\end{equation}

For the two normal comparisons, use the following product law at a fixed $z$. Independently at each prime $p\le z$, draw a uniform coefficient pair modulo $p^6$ subject to the primitivity condition at $p$. At each $p>z$, draw a uniform pair modulo $p$. Write $\CondAv$ for expectation under this law, including its extension to auxiliary independent variables, and $\operatorname{Var}_{\rm cond}$ for variance. The modulus recording all the local conditions up to $z$ is $M_z\coloneqq\prod_{p\le z}p^6$.

\section{Base curves and twists}\label{basebox}
We construct the twists used in the first moment and split their central values into a long sum and a shorter dual sum.

Let $X$ tend to infinity and put $A\coloneqq X^{1/3}$ and $B\coloneqq X^{1/2}$. Fix a nonzero smooth function $0\le w\le1$ compactly supported in $(1,1.01)^2$ and put $w_X(a,b)\coloneqq w(a/A,b/B)$. In any sum weighted by $w_X$, we evaluate the summand only on its support. Write
\[
 F=F(a,b)\coloneqq4a^3+27b^2,\qquad E_{a,b}\colon y^2=x^3+ax+b,
\]
so that $E_{a,b}$ has discriminant $-16F$. Let $\mathcal B$ be the set of integer pairs with $A<a<1.01A$, $B<b<1.01B$, $b$ odd, and $3\nmid a$. These congruence conditions give $(F,6)=1$. Let $\mathcal S\subset\mathcal B$ consist of the pairs for which $F$ is squarefree. In the long sum we impose this condition by a truncated sieve, with the error controlled by Lemma~\ref{sieve}.

For $(a,b)\in\mathcal S$, let $N_{a,b}$ and $\epsilon_{a,b}$ denote the conductor and root number of $E_{a,b}$. Every discriminant valuation is less than $12$, so the equation is minimal at every prime. At each prime $p\mid F$ the discriminant valuation is one and the reduction is multiplicative of type $\mathrm I_1$. The valuation at $2$ is four, and the reduction there is additive because $2\mid c_4=-48a$. At all other primes the reduction is good. The conductor--discriminant inequality from Ogg's formula \cite[Chapter~IV, Theorem~11.1]{silverman-advanced} therefore gives
\[
 N_{a,b}=2^\nu F,\qquad 0\le\nu\le4.
\]
Only this range for $\nu$ will be needed.

We write $(n/p)$ for the Legendre symbol, with value zero when $p\mid n$, and $(n/d)$ for the Jacobi symbol. Probability and expectation with subscript $p$ or $p^2$ refer to uniform residue pairs modulo $p$ or $p^2$, respectively, unless stated otherwise.

Fix $C_0>0$ and let $1\le D\le(\log X)^{C_0}$. Let $\D$ consist of the squarefree integers $d\in[D,1.01D]$ with $d\equiv1\bmod12$ and $\varphi(d)/d\ge c_0$, where $c_0>0$ is a sufficiently small fixed constant. As $D\to\infty$, we have $\#\D\asymp D$ uniformly in this range. Before imposing the totient condition, we count the integers by expanding $\mu^2(d)=\sum_{m^2\mid d}\mu(m)$. For each $(m,6)=1$, the conditions $m^2\mid d$ and $d\equiv1\bmod12$ select one residue class modulo $12m^2$. Thus the count is
\[
 \sum_{\substack{m\le\sqrt{1.01D}\\(m,6)=1}}\mu(m)
 \Bigl(\frac{0.01D}{12m^2}+O(1)\Bigr)
 =\frac{0.01D}{12}\prod_{p\ge5}(1-p^{-2})+O(\sqrt D),
\]
where the error includes the tail of the absolutely convergent series.

The totient condition removes at most a small proportion of these integers. The interval contains at most $1.01D/p$ multiples of $p$, so
\[
 \sum_{D\le d\le1.01D}\sum_{p\mid d}\frac1p
 \ll D\sum_p\frac1{p^2}\ll D.
\]
Since $-\log(1-1/p)\le2/p$, Markov's inequality bounds the number with $\log(d/\varphi(d))>\log(1/c_0)$ by $O(D/\log(1/c_0))$. For sufficiently small $c_0$ this leaves a positive proportion of the squarefree integers in the progression. We also use $1/p\le-\log(1-1/p)$, which gives
\begin{equation}\label{totient}
 \sum_{p\mid de}\frac1p\le\log\frac d{\varphi(d)}
 +\log\frac e{\varphi(e)}\le2\log(1/c_0)\qquad(d,e\in\D).
\end{equation}

For $d\in\D$, put $\chi_d(n)\coloneqq(n/d)$. For every $(a,b)\in\mathcal B$ define
\[
 E_{a,b}^d\colon y^2=x^3+ad^2x+bd^3.
\]
We call $(a,b,d)$ eligible if $(a,b)\in\mathcal S$, $d\in\D$, and $(F,d)=1$. For an eligible triple, $d$ is a positive fundamental discriminant (with $d=1$ giving the trivial twist) and is coprime to $N_{a,b}$. The coprime twisting formula \cite[p.~2 of the arXiv preprint]{rs} gives conductor $N_{a,b}d^2$ and root number $\epsilon_{a,b}\chi_d(N_{a,b})$. Twisting multiplies the discriminant by $d^6$. The valuations at primes dividing $d$ are then six, and those at all other primes are unchanged. In particular, the displayed twist is minimal at every prime.

Distinct eligible triples give distinct $\Q$-isomorphism classes. Indeed, $(a,b)=1$ for $(a,b)\in\mathcal S$, since a prime dividing both coefficients would have its square dividing $F$. The radical of $(ad^2,bd^3)$ is therefore $d$. The two coefficients of the primitive short equation recover $d$ and then $a,b$, so uniqueness proves the assertion.

\subsection{Local coefficients}
We define periodic Euler coefficients on all integer pairs so that the averaging can take place before squarefreeness is imposed. At an odd prime $p$, put $I_p\coloneqq\ind_{p\nmid F(a,b)}$ and set
\begin{equation}\label{loc}
 \lambda_{a,b}(p)\coloneqq-\frac1{\sqrt p}\sum_{x\bmod p}
 \Bigl(\frac{x^3+ax+b}{p}\Bigr),\qquad
 \sum_{j\ge0}\lambda_{a,b}(p^j)t^j=\frac1{1-\lambda_{a,b}(p)t+I_pt^2}.
\end{equation}
At $2$ take the local series to be $1$. Extend multiplicatively with $\lambda_{a,b}(1)=1$. For each $n$, the resulting function of $(a,b)$ is periodic modulo $\rad(n)$ in both coordinates.

The coefficients satisfy $|\lambda_{a,b}(n)|\le\tau(n)$ for every pair. At a nonsingular odd prime the point count and Hasse's bound give reciprocal roots of modulus one, so the coefficient of $t^j$ is a sum of $j+1$ terms of modulus one. If the reduced cubic has a double root $h_{\rm rep}$ and a distinct simple root $h_{\rm simp}$, the square factor contributes character one except at $h_{\rm rep}$, where it contributes zero. The sum in \eqref{loc} is thus the sum of $(\frac{x-h_{\rm simp}}p)$ over $x\ne h_{\rm rep}$. The full sum is zero and the omitted term is $\pm1$, so $\lambda_{a,b}(p)=\pm1/\sqrt p$. If the cubic has a triple root, its character sum is zero. This includes all singular short cubics at $3$. In either singular case $I_p=0$, so $|\lambda_{a,b}(p^j)|\le1$. Multiplicativity and the local series at $2$ give the divisor bound.

On $\mathcal S$ these periodic coefficients agree with the unitary Euler coefficients of $E_{a,b}$. At odd primes minimality and the point counts for good and multiplicative reduction give precisely the factors in \eqref{loc}. At $2$ the Euler factor is $1$ because the reduction is additive. For pairs outside $\mathcal S$ we use only periodicity and the divisor bound, which hold even when the displayed model is not minimal and the coefficients need not agree with those of the curve. We suppress the subscript of $\lambda_{a,b}$ when the pair is understood.

\subsection{The approximate functional equation}
We place the splitting point far enough to the right that the dual sum can be completed successively in the two box variables. For $z>0$, set
\[
 P_z(a,b;d)\coloneqq\sum_{n\ge1}\frac{\lambda_{a,b}(n)\chi_d(n)}{\sqrt n}
 \exp(-2\pi n/z).
\]
For $0.759\le\theta\le0.761$ and every eligible triple,
\begin{equation}\label{afe}
 L(1/2,E_{a,b}^d)=P_{X^\theta}(a,b;d)
 +\epsilon_{a,b}\chi_d(N_{a,b})P_{N_{a,b}d^2/X^\theta}(a,b;d).
\end{equation}

Write $L(s)$ for the $L$-function of the twist. In the weight-two newform twisting formula, $\chi_d$ is primitive with $\chi_d(-1)=1$ and has a Gauss sum whose square is $d$. The conductor and sign are therefore as above, and the Euler coefficients are $\lambda_{a,b}(n)\chi_d(n)$. Mellin inversion of the exponential, with the Dirichlet series absolutely convergent on the line of integration, gives
\begin{equation}\label{PUintegral}
 P_z=\frac1{2\pi\mathrm i}\int_{(5/4)}\Gamma(s-1/2)
 \Bigl(\frac z{2\pi}\Bigr)^{s-1/2}L(s)\,ds.
\end{equation}
Move the line to $\Re s=-1/4$. Stirling's formula and polynomial growth in vertical strips make the horizontal integrals tend to zero. The only pole of the gamma factor crossed is at $s=1/2$. Its contribution is $L(1/2,E_{a,b}^d)$, which is zero if the singularity is removable. By $\Gamma(s+1/2)=(s-1/2)\Gamma(s-1/2)$ and \eqref{unitary}, the integrand on the new line satisfies
\[
 \begin{aligned}
 \Gamma(s-1/2)\Bigl(\frac z{2\pi}\Bigr)^{s-1/2}L(s)
 ={}&-\epsilon_{a,b}\chi_d(N_{a,b})\Gamma(1/2-s)\\
 &\times\Bigl(\frac{N_{a,b}d^2}{2\pi z}\Bigr)^{1/2-s}L(1-s).
 \end{aligned}
\]
Changing variables by $s\mapsto1-s$ places the line at real part $5/4$. By \eqref{PUintegral}, the new integral, including its factor $1/(2\pi\mathrm i)$, is $-\epsilon_{a,b}\chi_d(N_{a,b})P_{N_{a,b}d^2/z}$. Substituting $z=X^\theta$ and rearranging gives \eqref{afe}.

\section{The dual sum}\label{rawshort}
We bound the average of the dual sum in \eqref{afe} without estimating the individual root numbers of the base curves. Completing first in $b$ gives cancellation that reduces the periods of the terms to be completed in $a$. In this section, $1\le D\le(\log X)^{C_0}$ and $\D$ may be any set of squarefree integers in $[D,1.01D]$ congruent to $1\bmod12$. No totient condition or lower bound for $\#\D$ is needed.

\begin{proposition}\label{short}
The sum of the second term of \eqref{afe} over $(a,b)\in\mathcal S$ and $d\in\D$ with $(d,F)=1$, weighted by $w_X(a,b)$, is $\ll AB\sqrt{D\log X}$ uniformly for $1\le D\le(\log X)^{C_0}$ and $0.759\le\theta\le0.761$. The same bound holds if each $\epsilon_{a,b}$ is replaced by an arbitrary factor of modulus at most one.
\end{proposition}

\begin{proof}
We group the pairs according to the at most five possible values of the exponent $\nu$ in $N_{a,b}=2^\nu F$. For each such $\nu$ define, on the entire support of $w_X$,
\[
 T_\nu(a,b)\coloneqq\sum_{d\in\D}\chi_d(2^\nu F)
 \sum_{n\le X^{0.245}}\frac{\lambda_{a,b}(n)\chi_d(n)}{\sqrt n}
 \exp\Bigl(-\frac{2\pi nX^\theta}{2^\nu Fd^2}\Bigr).
\]
The character $\chi_d(F)$ vanishes unless $(d,F)=1$, so $T_\nu$ includes the coprimality restriction. On the support, $F\asymp X$, and therefore $2^\nu Fd^2/X^\theta\ll X^{0.241}(\log X)^{2C_0}$. For $n>X^{0.245}$, half of the exponential decay bounds the term by a factor of at most $\exp(-cX^{0.004}(\log X)^{-2C_0})=O_j(X^{-j})$ for every $j$. The remaining exponential makes the sum polynomially bounded, since $|\lambda_{a,b}(n)|\le\tau(n)\le n$. Thus the total truncation error over the polynomially many pairs and twists is $O(X^{-100})$.

Cauchy--Schwarz on the pairs of a given $\nu$, using $w_X\ge0$ and the bound one for the modulus of the base sign, bounds the absolute value of their truncated contribution by
\[
 \Bigl(\sum_{(a,b)\in\mathcal S}w_X(a,b)\Bigr)^{1/2}
 \Bigl(\sum_{a,b\in\Z}w_X(a,b)|T_\nu(a,b)|^2\Bigr)^{1/2}.
\]
The first factor is $O(\sqrt{AB})$. The nonnegative sum in the second factor now ranges over all integer pairs, without squarefreeness or any local restriction. It remains to show that
\begin{equation}\label{msq}
 \sum_{a,b}w_X(a,b)|T_\nu(a,b)|^2\ll ABD\log X.
\end{equation}

Expand the square and fix twists $d,e$ and odd indices $n_1,n_2\le X^{0.245}$; the even indices have coefficient zero. Apart from constants of modulus at most one, the periodic part is $\chi_d(F)\chi_e(F)\lambda_{a,b}(n_1)\lambda_{a,b}(n_2)$. Its period divides $m\coloneqq\rad(den_1n_2)$ in each coordinate. The smooth weight is
\[
 w_X(a,b)\exp\Bigl(-\frac{2\pi X^\theta}{2^\nu F}
 \Bigl(\frac{n_1}{d^2}+\frac{n_2}{e^2}\Bigr)\Bigr).
\]
All its derivatives of fixed order in the scaled variables $a/A,b/B$ are uniformly bounded. Indeed, on the support, $F/X$ is a smooth function of these variables bounded away from zero. Differentiating the exponential gives bounded multiples of $t^j e^{-t}$, where $t\ge0$ is the argument of the exponential with its sign reversed.

The period satisfies $m\ll D^2X^{0.49}$, so $m/B\ll X^{-0.009}$ and we can complete in $b$. For fixed $a$, write $g(b)$ for the periodic part and $W_{\rm comp}(b/B)$ for the weight, with Fourier transform $\widehat W_{\rm comp}(t)\coloneqq\int_\R W_{\rm comp}(x)e^{-2\pi\mathrm itx}\,dx$. Poisson summation on each residue class gives
\[
 \sum_b g(b)W_{\rm comp}(b/B)=\frac Bm\sum_{l\in\Z}\widehat W_{\rm comp}(Bl/m)
 \sum_{b_0\bmod m}g(b_0)e^{2\pi\mathrm ilb_0/m}.
\]
The zero frequency is the integral of the weight in $b$ times the complete mean of $g$. Integration by parts gives $|\widehat W_{\rm comp}(t)|\ll_j(1+|t|)^{-j}$, also after any fixed number of derivatives in the other scaled coordinate. The residue sum has modulus at most $m\tau(n_1)\tau(n_2)$, so for $j>1$ the nonzero frequencies contribute $O_j(B\tau(n_1)\tau(n_2)(m/B)^j)$. Summing over $a,d,e,n_1,n_2$ with the factors $(n_1n_2)^{-1/2}$ gives the error
\[
 O_j\bigl(ABD^2X^{0.245}(\log X)^2X^{-0.009j}\bigr)=O(X^{-100})
\]
for sufficiently large fixed $j$, by $\sum_{n\le z}\tau(n)/\sqrt n\ll\sqrt z\log(2z)$.

The complete mean in $b$ vanishes if $p\nmid de$ and $v_p(n_1n_2)=1$ for any prime $p$. By the Chinese remainder theorem the corresponding local factor is the mean of $\lambda_{a,b}(p)$ over $b\bmod p$ for fixed $a$. This mean is zero by \eqref{loc}, since for each $x$ the expression $x^3+ax+b$ ranges over all residues as $b$ varies. Thus, for a term to survive, the part of $n_1n_2$ prime to $de$ must be squarefull: each of its prime divisors has exponent at least two. Its radical is at most $\sqrt{n_1n_2}$, so $m\le de\sqrt{n_1n_2}\ll D^2 X^{0.245}\ll AX^{-0.08}$. We can now apply the same completion in $a$. The mean in $b$ is periodic in $a$ with period dividing $m$ and remains bounded by $\tau(n_1)\tau(n_2)$. The weight integrated in $b$ is $B$ times a smooth function of $a/A$ with uniformly bounded derivatives, so the nonzero frequencies in $a$ again contribute a negligible error. This is why the initial period needs to be smaller than $B$ but can exceed $A$. After both completions the integral of the smooth weight is $O(AB)$, and we can take absolute values of the joint residue means without losing the cancellation used in the completions.

The Chinese remainder theorem factors the joint mean into averages over pairs modulo each odd $p\mid m$. The needed identities are
\begin{equation}\label{aver}
 \E_p\lambda(p)=0,\qquad \E_p\lambda(p)^2=1-p^{-1},\qquad
 \E_p\lambda(p^2)=0.
\end{equation}
The first is the mean in $b$ already computed. For the second, expand the square of the trace in \eqref{loc}. For distinct $x,y$ the affine forms $x^3+ax+b$ and $y^3+ay+b$ are independent under the uniform law on $(a,b)$ because the matrix of their linear parts has determinant $x-y\ne0$. Their character product thus has mean zero. Each of the $p$ diagonal terms has mean $1-1/p$, and the normalization is $1/p$. Finally, for $p\ge5$ the $p$ singular pairs are parametrized by $(-3t^2,2t^3)$, where $t$ is the repeated root; the singular pairs at $3$ are exactly those with $a=0$. Hence $\E_p I_p=1-1/p$. The last identity in \eqref{aver} follows from $\lambda(p^2)=\lambda(p)^2-I_p$ in \eqref{loc}.

At an odd prime $p\nmid de$, write $i=v_p(n_1)$ and $j=v_p(n_2)$. The term $(i,j)=(0,0)$ contributes one. By \eqref{aver}, both terms of total degree one vanish, and of total degree two only $(1,1)$ contributes, with weighted absolute mean $(1-1/p)/p$. The remaining weighted absolute means total at most
\[
 \sum_{i+j\ge3}(i+1)(j+1)p^{-(i+j)/2}\ll p^{-3/2},
\]
by the local divisor bound. The whole local sum is therefore at most $1+1/p+O(p^{-3/2})$. To sum over $n_1,n_2$ after taking absolute values, we may discard their size bounds while restricting their prime divisors to at most $X^{0.245}$. The enlarged nonnegative sum factors into local sums, and Mertens' theorem bounds the product away from $de$ by $O(\log X)$.

At primes dividing $(d,e)$, a nonzero factor $\chi_d(n_1)\chi_e(n_2)$ requires $i=j=0$, and the local mean has modulus at most one. At a prime dividing exactly one of $d,e$, say $p\mid d$, we have $i=0$ and the local means are $\E_p[(F/p)\lambda(p^j)]$. Here $p\ge5$. For $j=0$, the sum over $b$ is $(p-1)(27/p)$ at $a=0$. At $a\ne0$, factoring out $(27/p)$ leaves $\sum_b(\frac{b^2+4a^3/27}{p})=-1$: the equation $v^2=b^2+4a^3/27$ has $p-1$ solutions, since it is equivalent to $(v-b)(v+b)=4a^3/27$. On the other hand, its number of solutions is $p$ plus that character sum. The sum at $a\ne0$ is thus $-(27/p)$ for each $a$, so the sum over all $a$ vanishes. For $j=1$, take a nonsquare $z$ modulo $p$. The bijection $(a,b)\mapsto(z^2a,z^3b)$ preserves $(F/p)$, since it multiplies $F$ by $z^6$. Substitution of $zx$ for $x$ in the transformed trace multiplies its character sum by $(z^3/p)=-1$. The mean for $j=1$ therefore vanishes as well. The terms with $j\ge2$ total $O(1/p)$ after weighting, by the divisor bound. These estimates also apply to a prime of $de$ exceeding $X^{0.245}$, at which only $i=j=0$ can occur.

To sum over the twists, put $g=(d,e)$, $d_{\rm red}=d/g$, and $e_{\rm red}=e/g$. Because $d,e$ are squarefree, the primes dividing exactly one of them are precisely those dividing $d_{\rm red}e_{\rm red}$. For fixed $d,e$, the bound furnished by the means, divided by $AB$, is at most
\[
 C\log X\,\frac{C^{\omega(d_{\rm red})+\omega(e_{\rm red})}}{d_{\rm red}e_{\rm red}},
\]
with $C$ depending only on $w$. For fixed $d_{\rm red},e_{\rm red}$, there are $\ll D/\max(d_{\rm red},e_{\rm red})$ choices of $g$, because $g\max(d_{\rm red},e_{\rm red})\le1.01D$. Moreover,
\[
 \begin{aligned}
 \sum_{d_{\rm red},e_{\rm red}\ge1}
 \frac{C^{\omega(d_{\rm red})+\omega(e_{\rm red})}}
 {d_{\rm red}e_{\rm red}\max(d_{\rm red},e_{\rm red})}
 &\le\Bigl(\sum_{d_{\rm red}\ge1}\frac{C^{\omega(d_{\rm red})}}{d_{\rm red}^{3/2}}\Bigr)^2<\infty.
 \end{aligned}
\]
The inequality follows from $\max(d_{\rm red},e_{\rm red})\ge\sqrt{d_{\rm red}e_{\rm red}}$, and the series converges by its Euler product $\prod_p(1+C/(p^{3/2}-1))$. Together with the completion errors, this proves \eqref{msq}. Cauchy--Schwarz now gives the required bound for each $\nu$ and hence for their sum. The only property of the base signs used in that inequality is their modulus bound.
\end{proof}
\section{The long sum}\label{rawlong}
We evaluate the box average of the first sum in \eqref{afe}. The main term is a product of local averages in which the squarefree condition and the Euler coefficients are evaluated on the same residues. After completing the box sums, we bound the nonzero frequencies by a version of Young's calculation \cite[Theorem~1.4]{young} that is uniform in the twist $d$.

\begin{proposition}\label{long}
Uniformly for $1\le D\le(\log X)^{C_0}$, $d\in\D$, and $0.759\le\theta\le0.761$, we have, with $c=10^{-7}$,
\[
 \frac1{AB}\sum_{\substack{(a,b)\in\mathcal S\\(F,d)=1}}
 w_X(a,b)P_{X^\theta}(a,b;d)=c(d)+O(X^{-c}),\qquad c(d)\asymp1.
\]
The constant $c(d)$ is given by \eqref{constant}, and the implied constants in $c(d)\asymp1$ are uniform in $D$ and $d$ in the stated range.
\end{proposition}

We fix $\eta\coloneqq10^{-5}$ throughout this section. The two truncation estimates below are uniform in the ranges for $D$, $d$, and $\theta$ in Proposition~\ref{long}. The constants implicit in exponents $O(\eta)$ are absolute, and losses of the form $X^\varepsilon$ are available for arbitrarily small fixed $\varepsilon>0$ chosen after $\eta$.

An integer $n\ge1$ is squarefull if every prime dividing it occurs to exponent at least two; this includes $n=1$. The squarefull part $\mathfrak q(n)$ is the product of the powers $p^j\parallel n$ with $j\ge2$. Thus $n=r_0\mathfrak q(n)$, where $r_0$ is squarefree and $(r_0,\mathfrak q(n))=1$.

\subsection{Analytic estimates}
We need bounds for the Dirichlet and elliptic curve $L$-functions on fixed strips to the right of the critical line. Both types of $L$-function have Euler products and functional equations of fixed degree, with archimedean parameters in a fixed finite set.

Fix $0<\delta<1/4$. Write $\mathcal C(t)\coloneqq\mathfrak f(3+|t|)^m$, where $\mathfrak f$ is the arithmetic conductor (or modulus) and $m$ is the degree. Dirichlet GRH and elliptic RH give, for the respective $L$-functions on $\Re s\ge1/2+\delta$, $L(s),1/L(s)\ll_{\delta,\varepsilon}\mathcal C(\Im s)^\varepsilon$. For a principal $L$-function the bound for $L(s)$ applies outside a fixed neighborhood of its pole at $s=1$.

For a pole-free primitive $L$-function, continue the Euler-product logarithm from $2+\mathrm it$ to the zero-free disc of radius $3/2-\delta/4$ centered there. Absolute convergence at real part $2$ and the functional equation with Stirling's formula at real part $-1$ give bounds by fixed powers of $\mathcal C(t)$ on the two boundary lines. The Phragm\'en--Lindel\"of principle gives a bound of the same kind throughout the strip, and absolute convergence suffices to the right of $2$. In particular, $\Re\log L$ is bounded above on the disc by $O_\delta(\log(2\mathcal C(t)))$. The Euler product bounds the logarithm at the center, so Borel--Carath\'eodory bounds its modulus by $O_\delta(\log(2\mathcal C(t)))$ on the smaller disc of radius $3/2-\delta/2$. On the disc of radius $1/2$, absolute convergence bounds the logarithm by a constant. Hadamard's three circles theorem now gives a bound of $O_\delta((\log(2\mathcal C(t)))^{1-c_\delta})$ on the disc of radius $3/2-\delta$, for some $c_\delta>0$. Exponentiating the resulting bounds for $\log L$ and $-\log L$ gives the estimates for $L$ and $1/L$.

For $\zeta$, apply the same argument to $(s-1)\zeta(s)/(s+2)$. On the inner disc the logarithms of both $\zeta(s)$ and $(s-1)/(s+2)$ are bounded, so the same interpolation applies. Removing the regularizing factor gives the estimate for $\zeta$ away from the pole and for $1/\zeta$ throughout the half-plane.

The missing Euler factors of an imprimitive character, and their inverses, contribute at most $O_{\delta,\varepsilon}(\mathfrak f^\varepsilon)$ when the modulus is $\mathfrak f$. Indeed, on $\Re s\ge1/2+\delta$ each such factor is bounded in modulus by $\exp(Cp^{-1/2-\delta})$. For all sufficiently large $p$, $Cp^{-1/2-\delta}\le\varepsilon\log p$; the finitely many smaller primes affect only the constant. The same argument bounds a product of factors $1+O(p^{-c})$, with $c>0$ fixed, over prime divisors of an integer of size $X^{O(1)}$ by $O_\varepsilon(X^\varepsilon)$.

For every $(a,b)\in\mathcal B$, the conductor--discriminant inequality applied to the displayed integral twist bounds its conductor by $O(Xd^6)$. On the half-plane of absolute convergence put $L_{\rm per}(s)\coloneqq\sum_n\lambda(n)\chi_d(n)n^{-s}$. Its Euler factors agree with those of $L(s,E_{a,b}^d)$ away from the primes dividing $2dF$. At each remaining prime, multiply the true Euler factor by the correction given by the product of the true reciprocal Euler polynomial and the periodic Euler factor. By the local root bounds, this correction is holomorphic for $\Re s>0$ and equals $1+O(p^{-1/2-\delta})$ on $\Re s\ge1/2+\delta$. Since $2dF=X^{O(1)}$, the preceding estimates give
\begin{equation}\label{per-strip}
 |L_{\rm per}(s)|\ll_{\delta,\varepsilon}X^\varepsilon(3+|\Im s|)^\varepsilon
 \qquad (\Re s\ge1/2+\delta).
\end{equation}
Using $L_{\rm per}$ on the initial line in \eqref{PUintegral} gives $P_{X^\theta}$ for every pair in the box. The bound \eqref{per-strip} and the decay of the gamma factor justify moving the line to $\Re s=1/2+\delta$. Choosing the conductor and Euler-factor exponents sufficiently small, we obtain a bound of
\[
 O_{\delta,\varepsilon'}\Bigl(X^{\theta\delta+\varepsilon'}
 \int_\R|\Gamma(\delta+\mathrm it)|(1+|t|)^{\varepsilon'}\,dt\Bigr).
\]
The integral is finite by Stirling's formula. For any given $\varepsilon>0$, take $\delta$ and $\varepsilon'$ small enough to obtain
\begin{equation}\label{pbd}
 P_{X^\theta}(a,b;d)\ll_\varepsilon X^\varepsilon.
\end{equation}

\subsection{Truncating the squarefree sieve}
We control the error in the squarefree sieve by counting pairs with a large square divisor of $F$ and using the pointwise bound for the long sum on those pairs.

\begin{lemma}\label{sieve}
For each $\varepsilon>0$, the number of pairs in $\mathcal B$ for which $\mathfrak l^2\mid F$ for some squarefree $\mathfrak l>X^\eta$ is $O_\varepsilon(ABX^{-\eta/2+\varepsilon})$. Replacing $\mu^2(F)$ in the long sum by $\sum_{\mathfrak l\le X^\eta,\ \mathfrak l^2\mid F}\mu(\mathfrak l)$ incurs a total error of $O(ABX^{-\eta/4})$, even with an additional factor of modulus at most one.
\end{lemma}

\begin{proof}
Let $\mathfrak l>X^\eta$ be squarefree with $\mathfrak l^2\mid F$. If some prime divisor $p$ of $\mathfrak l$ exceeds $X^{\eta/2}$, then $p^2\mid F$ for such a prime. Otherwise, multiply the prime divisors of $\mathfrak l$ until the product first exceeds $X^{\eta/2}$. The resulting squarefree integer $\mathfrak l_0$ satisfies $X^{\eta/2}<\mathfrak l_0\le X^\eta$ and $\mathfrak l_0^2\mid F$.

First consider primes $X^{\eta/2}<p\le A$. Since $(F,6)=1$, only $p\ge5$ can occur. For each $a$ prime to $p$, the congruence $p^2\mid F$ allows at most two classes of $b$ modulo $p^2$: the roots modulo $p$ are nonzero and hence lift uniquely. If $p\mid a$, then $p\mid b$. The resulting number of pairs is
\[
 \ll\sum_{X^{\eta/2}<p\le A}
 \Bigl(A\Bigl(\frac B{p^2}+1\Bigr)+\Bigl(\frac Ap+1\Bigr)\Bigl(\frac Bp+1\Bigr)\Bigr)
 \ll ABX^{-\eta/2}+A^2.
\]
Here $p\le A\le B$ bounds the product of the two parenthesized counting factors by $O(AB/p^2)$.

For $p>A$, write $F=np^2$, so that $n\ll X^{1/3}$ and
\[
 (27b)^2-27np^2=-108a^3.
\]
We bound the number of solutions for each fixed $a,n$. If $27n=m^2$, the identity $(27b-mp)(27b+mp)=-108a^3$ determines $b,p$ from a signed divisor of $108a^3$. This gives at most $2\tau(108a^3)$ solutions. Otherwise $27b+p\sqrt{27n}$ has norm $-108a^3$ in $\Q(\sqrt{27n})$, so its principal ideal divides $(108a^3)$. For each rational prime power $\mathfrak p_0^j\parallel108a^3$, there are at most two prime ideals above $\mathfrak p_0$, and each occurs in $(108a^3)$ to exponent at most $2j$. Thus the number of possible ideals is at most $\prod_{\mathfrak p_0^j\parallel108a^3}(2j+1)^2\le\tau(108a^3)^4=X^{o(1)}$.

Both real embeddings of the generator have absolute value $\asymp\sqrt X$. For the first embedding this follows from the box bounds and $p\sqrt{27n}=\sqrt{27F}$; for the second it follows by dividing the absolute norm by the first. The quotient of two generators of the same ideal and norm is a unit of norm one. If the ratio $t$ of their absolute values in the first embedding exceeds one, the absolute trace of the unit is an integer $t+t^{-1}>2$. Hence $t\ge(3+\sqrt5)/2$. The absolute values therefore lie in an interval $[c\sqrt X,C\sqrt X]$ and are separated by a fixed multiplicative factor, with at most two generators at each absolute value. There are $O(1)$ generators per ideal, uniformly in the field. In both cases the number of solutions for fixed $a,n$ is $O_\varepsilon(X^\varepsilon)$. Summing over $a$ and $n$ gives $O_\varepsilon(X^{2/3+\varepsilon})$ for $p>A$.

It remains to count pairs with $\mathfrak l_0^2\mid F$ for $X^{\eta/2}<\mathfrak l_0\le X^\eta$. For each $p\mid\mathfrak l_0$, we have $p\ge5$. Among pairs modulo $p^2$, each of the $p^2-p$ units $a$ permits at most two residues of $b$, and each of the $p$ nonunits permits $p$ residues. The density is thus at most $3/p^2$. By the Chinese remainder theorem, the density modulo $\mathfrak l_0^2$ is at most $3^{\omega(\mathfrak l_0)}/\mathfrak l_0^2$. Since $\mathfrak l_0^2\le X^{2\eta}<A\le B$, each residue pair occurs in the box at most $O(AB/\mathfrak l_0^4)$ times. Summing the resulting counts over $\mathfrak l_0$ gives
\[
 \ll AB\sum_{\mathfrak l_0>X^{\eta/2}}\frac{3^{\omega(\mathfrak l_0)}}{\mathfrak l_0^2}
 \ll_\varepsilon ABX^{-\eta/2+\varepsilon}.
\]
Together with the prime-divisor estimates and $A^2=X^{2/3}$, $AB=X^{5/6}$, this proves the unconditional count.

For the weighted assertion, expand $\mu^2(F)=\sum_{\mathfrak l^2\mid F}\mu(\mathfrak l)$. The discarded part vanishes except on the pairs just counted and has modulus at most $\tau(F)\ll_\varepsilon X^\varepsilon$. The bound \eqref{pbd} from elliptic RH applies on the whole box, giving $P_{X^\theta}\ll_\varepsilon X^\varepsilon$. Since the additional weight has modulus at most one and $w_X$ is bounded, the total error is $O_\varepsilon(ABX^{-\eta/2+3\varepsilon})$. Taking $\varepsilon=\eta/12$ gives the asserted error.
\end{proof}

\subsection{Fourier bounds for the square index}
We use cancellation in the complete Fourier coefficients of $\lambda(p^2)$ to bound sums of square-index coefficients on the box.

\begin{lemma}\label{sqindex}
Let $p\ge5$ be prime. For $(a,b)\in\mathbb F_p^2$, write $F=4a^3+27b^2$ and put $e_p(v)\coloneqq e^{2\pi\mathrm iv/p}$ and
\[
 V_p(a,b)\coloneqq\frac1p\Bigl(\sum_{x\in\mathbb F_p}
 \Bigl(\frac{x^3+ax+b}{p}\Bigr)\Bigr)^2-\ind_{F\ne0},
\]
where the Legendre symbol is extended by zero. The normalized Fourier coefficient
\[
 \widehat V_p(j_a,j_b)\coloneqq p^{-2}\sum_{a,b\in\mathbb F_p}V_p(a,b)e_p(j_aa+j_bb)
\]
vanishes at $(0,0)$ and is $O(p^{-1})$ at every other frequency, with an absolute implied constant.

Let $A=X^{1/3}$, $B=X^{1/2}$, and let $\mathcal B$ consist of the integer pairs in $(A,1.01A)\times(B,1.01B)$ with $b$ odd and $3\nmid a$. Suppose $1\le M_{\mathrm{sf}}\le X^{0.381}$ and the deterministic complex weights $b_m$, with $|b_m|\le1/M_{\mathrm{sf}}$, are supported on squarefree $m\in[M_{\mathrm{sf}},2M_{\mathrm{sf}})$ prime to $6$. Then for every $\varepsilon>0$,
\[
 \left(\frac1{AB}\sum_{(a,b)\in\mathcal B}
 \left|\sum_m b_m\prod_{p\mid m}V_p(a,b)\right|^2\right)^{1/2}
 \ll_\varepsilon X^\varepsilon\bigl(M_{\mathrm{sf}}^{-1/2}+A^{-1/2}+M_{\mathrm{sf}}/(AB)^{1/2}\bigr).
\]
\end{lemma}

\begin{proof}
The zero Fourier coefficient vanishes by \eqref{aver}, since $V_p=\lambda(p^2)$. At a nonzero frequency the constant function has Fourier sum zero, so the contribution of $\ind_{F\ne0}$ to the unnormalized sum is the negative of the sum over $F=0$. There are $p$ such pairs, parametrized by $(-3h_{\rm rep}^2,2h_{\rm rep}^3)$ for $h_{\rm rep}\in\mathbb F_p$. Their contribution is therefore $O(p)$.

Write $\chi$ for the quadratic character modulo $p$. In the diagonal terms $x=y$ of the squared trace, put $u=x^3+ax+b$. The phase is $(j_a-j_bx)a+j_bu-j_bx^3$, so the sum over $a$ vanishes unless $j_a=j_bx$. If $j_b=0$, this has no solution at a nonzero frequency. If $j_b\ne0$, there is exactly one solution $x$, and the remaining sum $\sum_{u\ne0}e_p(j_bu)$ has modulus one. The factor $p$ from summing over $a$ cancels $p^{-1}$ in the definition of $V_p$.

For $x\ne y$, the change of variables $u=x^3+ax+b$, $v=y^3+ay+b$ is bijective and gives
\[
 j_aa+j_bb=\frac{j_a-j_by}{x-y}u+\frac{j_bx-j_a}{x-y}v
 -j_a(x^2+xy+y^2)+j_bxy(x+y).
\]
Let $\mathfrak g_p\coloneqq\sum_u\chi(u)e_p(u)$ be the quadratic Gauss sum. The identities $\sum_u\chi(u)e_p(cu)=\chi(c)\mathfrak g_p$ and $\mathfrak g_p^2=\chi(-1)p$ give the factor $\chi(-1)\chi((j_a-j_by)(j_bx-j_a))$ after division by $p$. The exponential contains only the last two terms of the phase. For $j_b=0$ the character factor is constant and the binary quadratic form has determinant $3j_a^2/4\ne0$. Diagonalizing the form reduces the complete sum to two quadratic Gauss sums, whose product has modulus $p$. Omitting the diagonal changes the complete sum by at most $p$.

For $j_b\ne0$, set $c=j_a/j_b$, $x'=x-c$ and $y'=y-c$. The character factor becomes $\chi(x'y')$ and the phase becomes $j_bx'y'(x'+y')+3j_ax'y'-j_bc^3$. We may restore the diagonal with error at most $p$. For $t=x'+y'$ and $z=x'y'$, the number of pairs with those values is $1+\chi(t^2-4z)$, as seen by solving the quadratic with roots $x'$ and $y'$. The contribution from the $1$ vanishes: for $z\ne0$ the sum over $t$ is zero, and for $z=0$ we have $\chi(z)=0$. Up to a constant of modulus one, the remaining sum is
\[
 \sum_{t,z}\chi\bigl(z(t^2-4z)\bigr)e_p\bigl(z(j_bt+3j_a)\bigr).
\]
The terms with $t=0$ contribute at most $p$. For $t\ne0$, put $z=t^2u$ and $P(t)=t^2(j_bt+3j_a)$. The inner sum is then $\mathcal K(P(t))$, where
\[
 \mathcal K(v)\coloneqq\sum_u\chi(u(1-4u))e_p(vu)
 =\chi(-1)e_p(v/8)\sum_{s\ne0}e_p\bigl(s+v^2/(256s)\bigr).
\]
To obtain the identity, substitute $u=(x+1)/8$ and expand $\chi(1-x^2)$ as $\mathfrak g_p^{-1}\sum_{s\ne0}\chi(s)e_p(s(1-x^2))$. Completing the square in $x$ contributes the phase $v^2/(256s)$ and the Gauss sum $\chi(-s)\mathfrak g_p$. The Gauss sum cancels $\mathfrak g_p^{-1}$, and the factors $\chi(-s)$ and $\chi(s)$ give $\chi(-1)$. In particular $|\mathcal K(0)|=1$, so the roots of $P$ contribute a bounded error.

We apply Katz's rank-two Kloosterman sheaf theorem \cite[Theorems~4.1.1 and 11.1]{katz}. For the nontrivial additive character $e_p$, the sheaf on $\mathbb G_m$ with trace $-\sum_{s\ne0}e_p(s+w/s)$ at $w\ne0$ is lisse and pure of weight $1$. It is tame at zero, has Swan conductor $1$ at infinity, and has connected geometric monodromy group $\mathrm{SL}_2$. On $U=\{t:P(t)\ne0\}$, pull it back along the separable degree-six map $P(t)^2/256$ and tensor with the rank-one Artin--Schreier sheaf of trace $e_p(P(t)/8)$. Denote the resulting lisse sheaf of weight $1$ by $\mathcal H$. Its trace is $\mathcal K(P(t))$ up to a constant of modulus one.

The pullback remains geometrically irreducible. After removing the branch values and their preimages, the map is a connected finite \'etale cover. The geometric fundamental group of the cover maps to a finite-index subgroup of the geometric fundamental group of the target open set. The latter group surjects onto the geometric fundamental group of $\mathbb G_m$. The pullback thus has Zariski-dense image in the connected group $\mathrm{SL}_2$, and the rank-one twist preserves irreducibility. At the finite punctures the ramification indices are among $2,4,6$, and the index at infinity is $6$. All are prime to $p$ since $p\ge5$, so by tame base change the pullback is tame at each finite puncture and has Swan conductor $6$ at infinity. The additive twist is unramified at finite points and has Swan conductor at most $3$ at infinity, since its defining polynomial has degree $3$ prime to $p$. The largest break of the tensor product is at most the larger of the two largest breaks. Both the rank and total Swan conductor of $\mathcal H$ are therefore bounded absolutely.

By the compact-support trace formula, the trace sum over $U(\mathbb F_p)$ is the alternating sum of Frobenius traces on $H_c^i$. Here $H_c^0=0$ because $U$ is connected affine, while $H_c^2=0$ by duality because the irreducible rank-two dual representation has no invariants. The Grothendieck--Ogg--Shafarevich formula for the lisse sheaf gives
\[
 \chi_c(U,\mathcal H)=\rk(\mathcal H)\,
 \chi_c(U,\overline{\mathbb Q}_{\ell'})-\sum\operatorname{Swan}(\mathcal H),
 \qquad \ell'\ne p.
\]
At most three finite points have been removed from the affine line, so the conductor bound implies $\dim H_c^1=O(1)$. By Deligne's weight theorem \cite[Th\'eor\`eme~3.3.1]{deligne}, the weights of $H_c^i$ for a lisse pure sheaf of weight $w$ are at most $w+i$. Thus the eigenvalues on $H_c^1$ have absolute value at most $p$ and the trace sum is $O(p)$. Adding the preceding errors and dividing by $p^2$ proves the local estimate.

For the box bound, majorize the indicator of the box by a fixed, smooth, compactly supported nonnegative weight $w_0(a/A,b/B)$. Dropping the congruence conditions can only increase the resulting sum of squares. Expand the square and, for each pair $m,m'$, put $g=(m,m')$, $l=mm'/g$ and $l_1=mm'/g^2$. The product of the two coefficient functions is periodic modulo $l$. Its local factors are $V_p$ for $p\mid l_1$ and $V_p^2$ for $p\mid g$, the latter real with Fourier coefficients bounded in modulus by $9$ since $|V_p|=|\lambda(p^2)|\le3$. The Chinese remainder theorem only rescales the local frequencies by units. Hence every normalized complete Fourier coefficient is bounded by $C^{\omega(l)}/l_1$. The zero coefficient vanishes when $m\ne m'$, since then $l_1>1$ and a local zero coefficient vanishes. When $m=m'$ it is $O_\varepsilon(X^\varepsilon)$: indeed $C^{\omega(l)}\ll_{C,\varepsilon}l^\varepsilon$ by bounding $C$ by $p^\varepsilon$ for large primes and absorbing the smaller primes into the constant.

Poisson summation gives the weights $\widehat w_0(Aj_a/l,Bj_b/l)$, of modulus at most a constant times $(1+A|j_a|/l)^{-2}(1+B|j_b|/l)^{-2}$. The bound $\sum_{j\ge1}(1+cj)^{-2}\le1/c$ gives factors $l/A$ and $l/B$ for the two nonzero coordinate axes and $l^2/(AB)$ for the frequencies with both coordinates nonzero. Thus the total normalized nonzero-frequency contribution for each pair is
\[
 O_\varepsilon\Bigl(\frac{X^\varepsilon}{l_1}
 \Bigl(\frac lA+\frac lB+\frac{l^2}{AB}\Bigr)\Bigr)
 =O_\varepsilon\Bigl(X^\varepsilon\Bigl(\frac gA+\frac gB+\frac{mm'}{AB}\Bigr)\Bigr).
\]
Summing over common divisors gives
\[
 \sum_{m,m'}g\le\sum_{j\le2M_{\mathrm{sf}}}j(2M_{\mathrm{sf}}/j)^2
 \ll M_{\mathrm{sf}}^2\log(2M_{\mathrm{sf}}).
\]
Also $mm'\le4M_{\mathrm{sf}}^2$, there are $O(M_{\mathrm{sf}})$ diagonal pairs, and $|b_m\overline{b_{m'}}|\le1/M_{\mathrm{sf}}^2$. Combining the zero and nonzero frequencies, using $A\le B$, and absorbing the logarithm in $X^\varepsilon$ gives the stated bound after taking square roots.
\end{proof}

\subsection{Truncating the squarefull part}
We truncate the squarefull part in mean square. The box estimate in Lemma~\ref{sqindex} gives cancellation for the portion of the tail that cannot be bounded absolutely.

\begin{lemma}\label{boxcut}
Write $\mathfrak q(n)=\prod_{p^j\parallel n,\ j\ge2}p^j$. Fix a smooth function $0\le\chi_{\rm cut}\le1$ equal to $1$ on $[0,1]$ and to $0$ on $[2,\infty)$. Let $P_{X^\theta}^{\rm cut}$ be obtained by inserting the factor $\chi_{\rm cut}(\mathfrak q(n)/X^\eta)$ in $P_{X^\theta}$. Then
\begin{equation}\label{cutnorm}
 \|P_{X^\theta}-P_{X^\theta}^{\rm cut}\|_{2,\mathcal B}\ll X^{-\eta/16},
 \qquad \|f\|_{2,\mathcal B}^2\coloneqq\frac1{AB}\sum_{(a,b)\in\mathcal B}|f(a,b)|^2.
\end{equation}
The normalized mean absolute difference has the same bound, and the difference exceeds $X^{-\eta/20}$ in absolute value at $O(ABX^{-\eta/40})$ pairs. These estimates hold uniformly also for bounded $D$ and require neither squarefreeness of $F$ nor $(F,d)=1$.
\end{lemma}

\begin{proof}
We separate the square-index coefficients from the remaining squarefull factors by a local generating series. At each odd prime set $\alpha_{p,\mathrm{Eul}}=\chi_d(p)\lambda(p)$, $\beta_{p,\mathrm{Eul}}=\chi_d(p)^2I_p$, and $C_{p,j}=\chi_d(p)^j\lambda(p^j)$ for $j\ge1$. Set these quantities to zero at $2$. With a formal variable $Z$ recording the exponent of $p$ in $\mathfrak q(n)$, define $H_p(s,Z)$ by
\[
 1+\alpha_{p,\mathrm{Eul}}p^{-s}+\sum_{j\ge2}C_{p,j}Z^j
 =\frac{(1+\ind_{p\ge5}C_{p,2}Z^2)H_p(s,Z)}
 {1-\alpha_{p,\mathrm{Eul}}p^{-s}+\beta_{p,\mathrm{Eul}}p^{-2s}}.
\]
For $\Re s\ge1/2+\delta$ we take coefficient majorants $h_{p,j}\ge|[Z^j]H_p(s,Z)|$ independent of $(a,b)$ and $s$, with $h_{p,1}=0$. For $p\ge5$ they may be chosen so that
\[
 \sum_{j\ge0}h_{p,j}p^{-2j/5}
 \le1+O\bigl(p^{-1-2\delta}+p^{-1/2-\delta-4/5}+p^{-6/5}\bigr).
\]
Indeed, writing $H_p-1$ over the denominator $1+C_{p,2}Z^2$ leaves a constant term of size $O(p^{-2\Re s})$ and a $Z^2$ coefficient of size $O(p^{-\Re s})$ in the numerator. Its coefficients of $Z^j$ for $j\ge3$ are $O(j+1)$ by $|\lambda(p^j)|\le j+1$. The inverse denominator is majorized coefficientwise by $\sum_{j\ge0}3^jZ^{2j}$, whose value at $Z=p^{-2/5}$ is bounded since $3\cdot5^{-4/5}<1$. For $p=2,3$ the denominator defining $H_p$ is $1$, and the same divisor bound gives a bounded coefficient norm at $p^{-2/5}$. Put
\[
 H_{\mathfrak b}(s)\coloneqq\prod_p[Z^{v_p(\mathfrak b)}]H_p(s,Z),\qquad
 H_{\mathfrak b}^*\coloneqq\prod_p h_{p,v_p(\mathfrak b)}.
\]
Expanding the absolutely convergent product of nonnegative majorants shows that $|H_{\mathfrak b}(s)|\le H_{\mathfrak b}^*$ and $\sum_{\mathfrak b}H_{\mathfrak b}^*\mathfrak b^{-2/5}\ll_\delta1$.

For any fixed $\mathfrak q=\mathfrak q(n)$, write $n=r_0\mathfrak q$. The Dirichlet series in $r_0$ for this $\mathfrak q$ is
\[
 L_{\rm per}(s)\sum_{m^2\mathfrak b=\mathfrak q}a_mH_{\mathfrak b}(s),
 \qquad a_m\coloneqq\ind_{m\,\mathrm{squarefree}}\ind_{(m,6d)=1}\lambda(m^2).
\]
To see this, extract the appropriate coefficient of $Z$ in each local identity. The local denominators multiply to give $L_{\rm per}(s)$. Each choice of a $Z^2$ term from $1+C_{p,2}Z^2$ has $p\ge5$ and contributes zero when $p\mid d$; otherwise it contributes $\lambda(p^2)$. The primes at which this term is chosen give $m$, and the remaining exponents give $\mathfrak b$, with no coprimality restriction between $m$ and $\mathfrak b$.

Let $T_{\mathrm{sf}}\coloneqq X^{0.762}$, put $\chi_{\rm rem}\coloneqq1-\chi_{\rm cut}$, and denote by $\mathcal R$ the portion of $P_{X^\theta}-P_{X^\theta}^{\rm cut}$ with $\mathfrak q(n)\le T_{\mathrm{sf}}$. When $\mathfrak q(n)>T_{\mathrm{sf}}$, we have $n\ge\mathfrak q(n)$ and the smoothing exponential is at most $e^{-\pi X^{0.001}}e^{-\pi n/X^\theta}$. The divisor bound $|\lambda(n)|\le\tau(n)$ makes this tail $O(X^{-100})$ pointwise. Mellin inversion, followed by the shift to $\Re s=1/2+\delta$ justified by \eqref{per-strip} and gamma decay, gives
\[
 \begin{aligned}
 \mathcal R={}&\frac1{2\pi\mathrm i}\int_{(1/2+\delta)}
 \Gamma(s-1/2)(X^\theta/(2\pi))^{s-1/2}L_{\rm per}(s)\\
 &\qquad\times\sum_{\mathfrak b} H_{\mathfrak b}(s)\mathfrak b^{-s}
 \sum_{m^2\mathfrak b\le T_{\mathrm{sf}}}a_m m^{-2s}\chi_{\rm rem}(m^2\mathfrak b/X^\eta)\,ds.
 \end{aligned}
\]

For $\mathfrak b>X^{2\eta/3}$, bound the inner sum absolutely by $\sum_m\tau(m^2)m^{-1-2\delta}<\infty$. Since $\Re s-2/5\ge1/10$, the majorant for $H_{\mathfrak b}$ bounds the sum over this range by $O_\delta(X^{-\eta/15})$. For $\mathfrak b\le X^{2\eta/3}$, the support of $\chi_{\rm rem}$ requires $m>X^{\eta/6}$. In each dyadic range $[M_{\mathrm{sf}},2M_{\mathrm{sf}})$ with $M_{\mathrm{sf}}\gg X^{\eta/6}$ and $M_{\mathrm{sf}}\le X^{0.381}$, the weights
\[
 m^{-2s}\chi_{\rm rem}(m^2\mathfrak b/X^\eta)\ind_{m^2\mathfrak b\le T_{\mathrm{sf}}}\ind_{(m,6d)=1}
\]
are deterministic and bounded by $1/M_{\mathrm{sf}}$. Since $\lambda(m^2)=\prod_{p\mid m}V_p$ for squarefree $m$ prime to $6$, Lemma~\ref{sqindex} bounds the box norm of the inner sum on each range by $O_\varepsilon(X^{\varepsilon-\eta/12})$. Here the second and third terms of the box bound are at most $X^{-1/6}$ and $X^{0.381-5/12}$. The triangle inequality over all dyadic ranges loses only an arbitrarily small power of $X$. Although $H_{\mathfrak b}(s)$ depends on the pair, we may bound it by $H_{\mathfrak b}^*$ before taking the norm and summing over $\mathfrak b$ with the convergent majorant.

Using the pointwise bound \eqref{per-strip} and taking the norm inside the integral now gives
\[
 \|\mathcal R\|_{2,\mathcal B}\ll_{\delta,\varepsilon}
 X^{0.761\delta+\varepsilon-\eta/15}
\]
with an arbitrarily small combined loss $\varepsilon>0$. Taking $\delta=\varepsilon=\eta/1000$ gives a saving of $(194717/3000000)\eta>\eta/16$. Restoring the pointwise tail changes the norm by at most $O(X^{-100})$ since $\#\mathcal B\ll AB$. This proves \eqref{cutnorm}. Cauchy--Schwarz gives the same bound for the normalized mean absolute difference. The second-moment bound, applied at threshold $X^{-\eta/20}$, gives at most $O(ABX^{-2(\eta/16-\eta/20)})=O(ABX^{-\eta/40})$ exceptional pairs.
\end{proof}

\subsection{The weighted long sum}
We evaluate the long sum with a product of local weights. For odd $p\nmid d$, the periodic Euler factor at the center is
\[
 G_p\coloneqq\bigl(1-\chi_d(p)\lambda(p)/\sqrt p+I_p/p\bigr)^{-1}.
\]
Each $G_p$ is positive. When $I_p=1$, the denominator is $|1-\chi_d(p)\alpha_p/\sqrt p|^2$, where $\alpha_p$ is one of the conjugate local roots. When $I_p=0$, the denominator is either $1$ or the positive value of a real linear factor at $1/\sqrt p$.

\begin{proposition}\label{long-weighted-comparison}
For $D,d,\theta$ in the ranges of Proposition~\ref{long}, put $\kappa\coloneqq10^{-10}$ and let $N_{\rm loc}$ be an integer with $1\le N_{\rm loc}\le X^\kappa$ and $(N_{\rm loc},6d)=1$. For each $p\mid N_{\rm loc}$, let $f_p$ be periodic in $(a,b)$ modulo $p$, with $\|f_p\|_\infty\le1$, and put $W_{\rm loc}\coloneqq\prod_{p\mid N_{\rm loc}}f_p$. Then, uniformly in these choices, for every fixed $\varepsilon>0$,
\begin{multline}\label{long-weighted-evaluation}
 \frac1{AB}\sum_{\substack{(a,b)\in\mathcal S\\(F,d)=1}}
 w_X(a,b)W_{\rm loc}(a,b)P_{X^\theta}(a,b;d)\\
 =c(d)\prod_{p\mid N_{\rm loc}}\frac{\E_{p^2}[f_p\ind_{p^2\nmid F}G_p]}{c_p^\flat}
 +O_\varepsilon(X^{-\eta/16+\varepsilon}),
\end{multline}
where $c(d)$ and $c_p^\flat$ are given by \eqref{constant}.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{long} and \ref{long-weighted-comparison}]
We first truncate the squarefree sieve. Lemma~\ref{sieve} applies to the uncut $P_{X^\theta}$ by the pointwise bound \eqref{pbd}, giving normalized error $O(X^{-\eta/4})$. The truncated sieve is bounded pointwise by $\tau(F)=X^{o(1)}$. We may therefore use the mean absolute bound of Lemma~\ref{boxcut} to truncate $\mathfrak q(n)$ at a further normalized error of $O_\varepsilon(X^{-\eta/16+\varepsilon})$ for any fixed $\varepsilon>0$. This order of truncation uses the pointwise estimate only for the uncut series.

Write $n=r_0\mathfrak q$ with $\mathfrak q=\mathfrak q(n)$. For the surviving indices put
\[
 M\coloneqq6d\mathfrak l^2\mathfrak q N_{\rm loc}\le X^{3\eta+\kappa+o(1)}\le X^{4\eta},\qquad
 r_\parallel\coloneqq(r_0,M),\qquad r_\perp\coloneqq r_0/r_\parallel.
\]
Both $r_\parallel$ and $r_\perp$ are squarefree, with $(r_\perp,M)=1$, $r_\parallel\mid\rad(M)$, and $(r_\parallel,\mathfrak q)=1$. We restrict to $(r_\parallel\mathfrak q,2d)=1$, since even indices have zero coefficient and $\chi_d$ vanishes at indices sharing a prime with $d$.

We now split the box into pairs of residue classes $(a_0,b_0)$ modulo $M$. A pair is admissible if $b_0$ is odd, $3\nmid a_0$, $\mathfrak l^2\mid F(a_0,b_0)$, and $(F(a_0,b_0),d)=1$. In particular no pair is admissible if $(\mathfrak l,d)>1$. Each congruence is fixed on the residue pair, as are $\lambda(r_\parallel\mathfrak q)$ and the weight $W_{\rm loc}$, which has modulus at most one. For fixed $\mathfrak l,\mathfrak q,r_\parallel$ and an admissible residue pair, the normalized summand, with that weight omitted, is
\[
 \begin{aligned}
 &\frac{\mu(\mathfrak l)\chi_{\rm cut}(\mathfrak q/X^\eta)\lambda_{a_0,b_0}(r_\parallel\mathfrak q)
 \chi_d(r_\parallel\mathfrak q)}{\sqrt{r_\parallel\mathfrak q}}\,
 \frac{\chi_d(r_\perp)e^{-2\pi r_\perp r_\parallel\mathfrak q/X^\theta}}{\sqrt{r_\perp}}\\
 &\hspace{3em}\times\frac1{AB}
 \sum_{\substack{a\equiv a_0\bmod M\\ b\equiv b_0\bmod M}}
 w_X(a,b)\lambda_{a,b}(r_\perp).
 \end{aligned}
\]
The remaining sum is over squarefree $r_\perp$ prime to $M$. The complete-residue main term comes from $r_\perp=1$; for $r_\perp>1$ we complete the inner sum modulo $r_\perp M$.

\subsection{The complete-residue main term}
We evaluate the $r_\perp=1$ terms by Poisson summation modulo $M$. Put $I_w\coloneqq\int_{\R^2}w$. For each residue pair, the zero frequency contributes $ABI_w/M^2$. By Schwartz decay in both coordinates and $A\le B$, the nonzero frequencies contribute $O_j(AB(M/A)^j/M^2)$ for $j>2$. Summing over the at most $M^2$ residue pairs for each of the $X^{2\eta+o(1)}$ choices of $\mathfrak l,\mathfrak q,r_\parallel$ gives normalized error $O_j(X^{2\eta+o(1)}(X^{4\eta}/A)^j)$.

In the complete average, the local term at each prime incorporates both the sieve and the series. For $p\ge5$ with $p\nmid d$, set $i=v_p(\mathfrak l)\in\{0,1\}$ and $j=v_p(n)$, and take $f_p=1$ when $p\nmid N_{\rm loc}$. The term for $(i,j)$ is
\begin{equation}\label{diagterms}
 (-1)^i\chi_d(p)^j p^{-j/2}
 \E_{p^2}\bigl[f_p\ind_{p^{2i}\mid F}\lambda(p^j)\bigr].
\end{equation}
If $j=1$, $i=0$, and $p\nmid N_{\rm loc}$, the term does not occur in the $r_\perp=1$ sum, as $p$ would not divide $M$. Its mean vanishes by \eqref{aver}, so we may insert it. Every other first power belongs to $r_\parallel$, and the powers $j\ge2$ belong to $\mathfrak q$. With the cutoffs and the smoothing exponential removed, summing in $i$ gives $\ind_{p^2\nmid F}$, and summing in $j$ gives $G_p$.

At a prime dividing $d$ there is no series contribution beyond $j=0$, and the condition $p\nmid F$ gives density $1-1/p$. At $2$, the series is trivial and the condition that $b$ be odd gives a factor $1/2$. At $3$, the first power belongs to $r_\parallel$ since $3\mid M$. The factor is therefore $c_3\coloneqq\E_3[\ind_{3\nmid a}G_3]$. On the six allowed pairs, $I_3=1$ and $\chi_d(3)=1$. Direct summation over $x\bmod3$ gives raw traces $0,0,0,0,-3,3$, hence
\begin{equation}\label{c3}
 c_3=\frac{4(3/4)+3/7+3}{9}=\frac57.
\end{equation}

To justify extending the local sums, weight each term of \eqref{diagterms} by $p^{(i+j\ind_{j\ge2})/10}$. For $p\nmid N_{\rm loc}$, the terms with $i=0$ and $j=1,2$ vanish by \eqref{aver}. The terms with $i=0$ and $j\ge3$ have total absolute value $O(p^{-6/5})$, since the weight leaves the factor $p^{-2j/5}$ and $|\lambda(p^j)|\le j+1$. The terms with $i=1$ have total absolute value $O(p^{-2+1/10})$, by the density estimate in Lemma~\ref{sieve} and the same coefficient bound. For $p\mid N_{\rm loc}$ we use the coefficient bound without cancellation, giving an absolute constant per prime. The weighted series at $3$ is bounded as well. Thus the product of the weighted absolute sums is $O(C^{\omega(N_{\rm loc})})=X^{o(1)}$.

The product of the added weights on a term is $(\mathfrak l\mathfrak q)^{1/10}$. Where either cutoff differs from one this product is at least $X^{\eta/10}$, so removing the cutoffs costs $O(X^{-\eta/10+o(1)})$ once the smoothing exponential is replaced by one. To estimate that replacement on the original truncated range, note that $r_\parallel\mid3\mathfrak l N_{\rm loc}$, since we have discarded indices sharing a prime with $2d$. Thus $r_\parallel\mathfrak q\ll X^{2\eta+\kappa}$. The absolute sum bound and $\theta\ge0.759$ give error $O(X^{2\eta+\kappa-0.759+o(1)})$ for replacing the exponential by one.

The unweighted complete average is therefore
\begin{equation}\label{constant}
 c(d)=\frac{I_w}{2}\,c_3\prod_{p\mid d}(1-1/p)
 \prod_{\substack{p\ge5\\p\nmid d}}c_p^\flat,
 \qquad c_p^\flat\coloneqq\E_{p^2}[\ind_{p^2\nmid F}G_p].
\end{equation}
To estimate $c_p^\flat$, first average without the sieve. The means at $j=1,2$ vanish by \eqref{aver}, and the terms at $j\ge3$ contribute $O(p^{-3/2})$. Inserting the sieve changes the factor by $O(p^{-2})$, since $G_p$ is uniformly bounded and $p^2\mid F$ has density $O(p^{-2})$. Thus $c_p^\flat=1+O(p^{-3/2})$. Each factor is positive because $G_p>0$ and some residue pairs have good reduction. The product away from $d$ is consequently bounded above and below uniformly, and the totient condition on $d$ gives $c(d)\asymp1$ independently of $D,d$. With the weight $W_{\rm loc}$, the factor at each $p\mid N_{\rm loc}$ becomes $\E_{p^2}[f_p\ind_{p^2\nmid F}G_p]$ in place of $c_p^\flat$. This gives the product in \eqref{long-weighted-evaluation}.

\subsection{Completion away from the fixed modulus}
We now complete the inner box sum modulo $r_\perp M$ for each $r_\perp>1$. Write $e(x)\coloneqq\exp(2\pi\mathrm ix)$, $e_m(x)\coloneqq e(x/m)$, and
\[
 \widehat w(v_1,v_2)\coloneqq\int_{\R^2}w(x,y)e(-v_1x-v_2y)\,dx\,dy.
\]
The Chinese remainder representative with residues $a_0\bmod M$ and $a_1\bmod r_\perp$ is $a_0r_\perp\overline{r_\perp}+a_1M\bar M$, where $\overline{r_\perp}$ inverts $r_\perp$ modulo $M$ and $\bar M$ inverts $M$ modulo $r_\perp$. Using the analogous representative for the second coordinate, we apply Poisson summation to the box sum before division by $AB$. At frequency $(j_a,j_b)\in\Z^2$, this gives
\[
 \frac{AB}{(r_\perp M)^2}\widehat w\Bigl(\frac{Aj_a}{r_\perp M},\frac{Bj_b}{r_\perp M}\Bigr)
 e_M\bigl(\overline{r_\perp}(j_aa_0+j_bb_0)\bigr)
\]
times the complete sum
\begin{equation}\label{gauss}
 \sum_{a,b\bmod r_\perp}\lambda_{a,b}(r_\perp)e_{r_\perp}\bigl(\bar M(j_aa+j_bb)\bigr)
 =\begin{cases}
 \displaystyle\mu(r_\perp)r_\perp\,\epsilon_{r_\perp}\Bigl(\frac{j_bM}{r_\perp}\Bigr)
 e_{r_\perp}(-j_a^3\overline{j_b^2M}), & (j_b,r_\perp)=1,\\
 0, & (j_b,r_\perp)>1,
 \end{cases}
\end{equation}
where $\epsilon_{r_\perp}=1$ or $\mathrm i$ according as $r_\perp\equiv1$ or $3\bmod4$, and bars denote inverses in the indicated modulus.

To prove \eqref{gauss}, use multiplicativity and \eqref{loc} to write $\lambda_{a,b}(r_\perp)=\mu(r_\perp)r_\perp^{-1/2}\sum_{x\bmod r_\perp}((x^3+ax+b)/r_\perp)$. Substitute $y=x^3+ax+b$. Summing over $a$ imposes $j_bx\equiv j_a\bmod r_\perp$ and gives $r_\perp$ for each admissible $x$. If $(j_b,r_\perp)>1$, the sum over $y$ vanishes because the Jacobi symbol is primitive modulo the odd squarefree $r_\perp$, while the additive character is trivial at a common prime. Otherwise $x=j_a\overline{j_b}$ and the sum over $y$ is the quadratic Gauss sum $\epsilon_{r_\perp}\sqrt{r_\perp}(\bar Mj_b/r_\perp)$. The multiplier in \eqref{gauss} follows from $(\bar M/r_\perp)=(M/r_\perp)$, and the exponential comes from the term $-\bar Mj_bx^3$ in the phase. In particular $r_\perp>1$ forces $j_b\ne0$. Additive reciprocity separates the last phase as
\begin{equation}\label{recip}
 e_{r_\perp}(-j_a^3\overline{j_b^2M})=e_{j_b^2M}(j_a^3\overline{r_\perp})\,
 e\Bigl(-\frac{j_a^3}{j_b^2Mr_\perp}\Bigr).
\end{equation}

\subsection{Ranges}
We restrict the length of the completed sum by the smoothing exponential and the frequencies by Fourier decay. On smooth dyadic ranges $r_\perp\asymp R$, the resulting bounds are
\[
 R\ll X^{0.761+\eta},\qquad |j_a|\ll X^\eta RM/A,\qquad
 1\le|j_b|\ll X^\eta RM/B,
\]
with total error $O(X^{-100})$.

For the restriction on $R$, insert a smooth cutoff in the original series that equals one for $n\le X^{0.761+\eta}$ and vanishes for $n\ge2X^{0.761+\eta}$. When $n>X^{0.761+\eta}$, the smoothing exponential is at most $\exp(-\pi X^\eta)\exp(-\pi n/X^{0.761})$. The divisor bound for the coefficients and the bound $\tau(F)$ for the truncated sieve then give a negligible tail. After completion, the discarded frequencies have $\max(A|j_a|,B|j_b|)/(r_\perp M)\gg X^\eta$. Keeping a summable factor $(1+|x|)^{-2}(1+|y|)^{-2}$ in the Schwartz bound, we obtain a total weight of $O_j(X^{-\eta j}(1+r_\perp M/A)(1+r_\perp M/B))$ for the discarded frequencies when $j>2$. All remaining factors and the number of terms are bounded by fixed powers of $X$, so a sufficiently large fixed $j$ gives the asserted error.

The condition $|j_b|\ge1$ gives $R\gg BX^{-O(\eta)}$ since $M\le X^{4\eta}$. The lower bound still excludes $r_\perp=1$ after enlarging the ranges by bounded factors for smooth partitions. In the normalized sum the factors $r_\perp$ from \eqref{gauss}, $(r_\perp M)^{-2}$ from Poisson summation, and $r_\perp^{-1/2}$ from the series combine to give $M^{-2}r_\perp^{-3/2}$. When $j_a=0$ we sum absolutely over $r_\perp,j_b$. The at most $M^2$ residue pairs cancel the normalization $M^{-2}$. For fixed $\mathfrak l,\mathfrak q,r_\parallel$, the bound, apart from trace and divisor factors, is
\[
 R^{-3/2}R\cdot X^\eta RM/B=X^\eta MR^{1/2}/B.
\]
The ranges above make this a negative power of $X$. For the remaining terms take dyadic ranges $|j_a|\asymp J$ and $|j_b|\asymp K$ with $J,K\ge1$.

\subsection{Separation of the residue phases}
We expand the residue phases in multiplicative characters so that we can sum in $r_\perp$ and in the unit part of $j_a$ separately. Fix $j_b$ and the sign of $j_a$, put $m=j_b^2M$, and write $j_a=\pm j_{a,0}j_{a,1}$ with $j_{a,0},j_{a,1}>0$. Here every prime dividing $j_{a,0}$ divides $m$, and $(j_{a,1},m)=1$. For fixed $j_{a,0}$, the phase $\epsilon_{r_\perp}e_M(\overline{r_\perp}(\pm j_{a,0}j_{a,1}a_0+j_bb_0))$ depends only on the class of $r_\perp$ in the units modulo $4M$ and the class of $j_{a,1}$ in the units modulo $M$. This dependence holds even when $j_{a,0}$ is not a unit.

For the first factor on the right of \eqref{recip}, expand $u\mapsto e_m(\pm j_{a,0}^3u)$ on the units modulo $m$, then substitute $u=j_{a,1}^3\overline{r_\perp}$. The terms are $c_\chi\chi^3(j_{a,1})\overline\chi(r_\perp)$, where $c_\chi$ is the average of $e_m(\pm j_{a,0}^3u)\overline{\chi(u)}$ over the units. The triangle inequality gives $|c_\chi|\le1$, and Parseval gives $\sum_\chi|c_\chi|^2=1$. Hence Cauchy--Schwarz gives
\[
 \sum_{\chi\bmod m}|c_\chi|\le\sqrt{\varphi(m)}.
\]
The joint phase on the two unit groups also has modulus one. The same argument on the product group bounds the $\ell^1$ norm of its character coefficients by $\sqrt{\varphi(4M)\varphi(M)}\le2M$.

The remaining factors $(j_bM/r_\perp)$ and $\chi_d(r_\perp)$ are characters in $r_\perp$ on the support. In particular, $(j_bM/\cdot)$ is a Kronecker character modulo $4|j_b|M$ on odd units. Thus a separated term is proportional to $\mu(r_\perp)\chi'(r_\perp)\psi(j_{a,1})$. Here $\chi'$ is the product of $\overline\chi$, the $r_\perp$-character of the joint expansion, $(j_bM/\cdot)$, and $\chi_d$, lifted to modulus $4m$. This retains the full support since $(r_\perp,j_bM)=1$ and $2\mid M$. The other character is $\psi=\chi^3\psi_0$ modulo $m$, where $\psi_0$ is the $j_{a,1}$-character of the joint expansion, of modulus $M$. Both moduli are polynomially bounded in $X$, and the characters need not be primitive.

For each fixed $\psi_0$, at most $3^{\omega(m)}=X^{o(1)}$ characters $\chi$ give a principal $\psi$. In fact, any nonempty fiber of cubing on the character group has the size of the kernel. A cyclic unit group at an odd prime power contributes at most three elements to the kernel, while the unit group at a power of $2$ is a $2$-group and contributes only the identity.

\subsection{The oscillatory Mellin bound}
We treat the second factor in \eqref{recip} as part of the smooth weight. Its phase varies in only one direction in logarithmic coordinates, which gives a square-root bound for the $L^1$ norm of the Mellin transform.

Put $F_0=J^3/(K^2MR)$ and scale $r_\perp$ by $R$ and $j_{a,1}$ by $J/j_{a,0}$. After extracting $R^{-3/2}$, write $W_{\rm osc}(x,y)$ for the scaled weight, where $x=r_\perp/R$ and $y=j_{a,0}j_{a,1}/J$ lie in a fixed compact subset of $(0,\infty)$. Define
\[
 \widetilde W_{\rm osc}(z,w')\coloneqq\int_0^\infty\!\!\int_0^\infty
 W_{\rm osc}(x,y)x^zy^{w'}\,\frac{dx}{x}\frac{dy}{y}.
\]
For each fixed pair of real parts used below, its $L^1$ norm over the imaginary parts satisfies
\begin{equation}\label{mellin}
 \|\widetilde W_{\rm osc}\|_{L^1}\ll_\varepsilon X^\varepsilon(1+F_0)^{1/2}.
\end{equation}
The same estimate holds with a sufficiently small fixed polynomial weight in the imaginary parts, with the exponent chosen in terms of $\varepsilon$.

The amplitude before the oscillatory factor has bounded derivatives in $\log x$ and $\log y$. Derivatives of $\widehat w$ introduce powers of its scaled arguments, which are absorbed by Schwartz decay. Derivatives of the real exponential introduce polynomial factors times that exponential. The dyadic cutoffs are differences of dilates of a fixed cutoff, and the fixed real powers from the Mellin transform preserve the derivative bounds.

Use the logarithmic coordinates
\[
 y_1=3\log(|j_a|/J)-\log(r_\perp/R),\qquad y_2=\log(|j_a|/J),
\]
which are obtained by a fixed invertible linear change from $(\log x,\log y)$. In these coordinates the oscillatory factor is $e(cF_0e^{y_1})$ with $|c|\asymp1$. Let $\varrho_1,\varrho_2$ be the dual frequencies. Integrating by parts in $y_2$ bounds the resulting amplitude and each of its fixed derivatives in $y_1$ by $O_j((1+|\varrho_2|)^{-j})$ on a fixed interval. Plancherel gives the same bound for the $L^2$ norm in $\varrho_1$, since the oscillatory factor has modulus one. For $|\varrho_1|\le C(1+F_0)$, Cauchy--Schwarz therefore bounds the $L^1$ norm in $\varrho_1$ by this $L^2$ bound times $O((1+F_0)^{1/2})$.

For sufficiently large fixed $C$, the derivative of $2\pi cF_0e^{y_1}+\varrho_1y_1$ has modulus $\gg|\varrho_1|$ outside that range, and its higher derivatives are $O_j(|\varrho_1|)$. Integrating by parts $j$ times in $y_1$ bounds the transform there by $O_j((1+|\varrho_2|)^{-j}|\varrho_1|^{-j})$. Integrating the bounds over both frequencies proves the unweighted estimate. A weight $(1+|\varrho_1|+|\varrho_2|)^{\varepsilon'}$ increases the bound by at most $O((1+F_0)^{\varepsilon'})$, using sufficiently many integrations by parts in the tails. Since $F_0\ll X^4$ by the ranges above, choosing $\varepsilon'$ sufficiently small proves \eqref{mellin} with the asserted weight.

\subsection{Principal and nonprincipal \texorpdfstring{$\psi$}{psi}}
We shift the $r_\perp$-integral using the reciprocal Dirichlet $L$-function furnished by the M\"obius factor in \eqref{gauss}. In the $j_{a,1}$-integral we shift past real part one for nonprincipal $\psi$. For principal $\psi$ we stay to the right of the pole and instead use the smaller number of terms.

The finite product $C_\chi$ in \eqref{dirichlet-factorization} and its reciprocal satisfy our bounds for missing Euler factors on $\Re s\ge1/2+\varepsilon$. On the initial lines the series $\sum_{r_\perp}\mu(r_\perp)\chi'(r_\perp)r_\perp^{-z}$ and $\sum_{j_{a,1}}\psi(j_{a,1})j_{a,1}^{-w'}$ converge absolutely. By Mellin inversion the double sum for a separated character term, apart from its fixed coefficient, is therefore
\[
 \frac{R^{-3/2}}{(2\pi\mathrm i)^2}
 \int_{(2)}\int_{(2)} \widetilde W_{\rm osc}(z,w')R^z(J/j_{a,0})^{w'}
 \frac{C_\psi(w')L(w',\psi^*)}{C_{\chi'}(z)L(z,\chi'^*)}\,dw'\,dz .
\]
For each fixed $X$, the smooth, compactly supported weight gives rapid decay in bounded strips, justifying shifts before we apply the uniform bound \eqref{mellin}. By Dirichlet GRH the denominator from the $r_\perp$-series permits a shift to $\Re z=1/2+\varepsilon$ even if $\chi'$ is principal: a pole of the original $L$-function is a zero of its reciprocal. The dyadic support excludes $r_\perp=1$, so extending to the full Dirichlet series introduces no term at $1$. For nonprincipal $\psi$ we shift to $\Re w'=1/2+\varepsilon$; for principal $\psi$ we move only to $\Re w'=1+\varepsilon$.

For a fixed residue pair and fixed $j_b,j_{a,0}$, first sum over $\chi$ for each term of the joint character expansion. For nonprincipal $\psi$ the sum of the absolute coefficients is at most $\sqrt{\varphi(m)}\ll K\sqrt M$. For principal $\psi$ it is at most $3^{\omega(m)}$, by the count above and $|c_\chi|\le1$. Both estimates hold uniformly in the two characters of the joint expansion, whose coefficients have total absolute value at most $2M$. Next sum over the $O(K)$ choices of $j_b$ and over $j_{a,0}$, using
\[
 \sum_{j_{a,0}\mid m^\infty} j_{a,0}^{-1/2}
 =\prod_{p\mid m}(1-p^{-1/2})^{-1}\ll_\varepsilon X^\varepsilon,
\]
which also bounds the sum with exponent $1$.

In the next two estimates we suppress the common factor $2M$, the normalization $M^{-2}$, and the trace factors. We allow a further common factor $X^\eta$ for the contour parameters, \eqref{mellin}, and the factors $X^{o(1)}$ from the count of principal terms and the sum over $j_{a,0}$. To see that this suffices, take $\varepsilon=\eta/100$ on the new lines. Since $R,J\ll X$, the extra real powers contribute at most $O(X^{2\varepsilon})$, retaining $j_{a,0}^{-1/2}$ or $j_{a,0}^{-1}$ as appropriate. The moduli $4m,m$ are $\ll X^2$. Use \eqref{mellin} with loss $X^{\eta/10}$ and take the two conductor exponents below $\eta/100$, small enough that the polynomial weight in \eqref{mellin} absorbs the combined growth in the imaginary parts. The conductors then contribute at most $O(X^{4\eta/100})$. On the principal numerator line $\Re w'=1+\varepsilon$, absolute convergence bounds the Dirichlet series by $\zeta(1+\varepsilon)$. These losses and the $X^{o(1)}$ factors fit inside $X^\eta$.

For nonprincipal $\psi$, after the common factors are removed the two contours contribute $R^{1/2}J^{1/2}$, while the sums over $j_b$ and $\chi$ contribute $K^2\sqrt M$. The bound is therefore
\[
 \begin{aligned}
 R^{-3/2}R^{1/2}J^{1/2}K^2\sqrt M(1+F_0)^{1/2}
 &\ll\frac{K^2J^{1/2}\sqrt M}{R}+\frac{KJ^2}{R^{3/2}}\\
 &\ll X^{3\eta}M^3R^{3/2}X^{-7/6}.
 \end{aligned}
\]
Indeed, substituting $K\ll X^\eta RM/B$ and $J\ll X^\eta RM/A$ into the first term gives a factor $X^{5\eta/2}$ and denominator $A^{1/2}B^2=X^{7/6}$. The second term is $O(X^{3\eta}M^3R^{3/2}/(A^2B))$, with $A^2B=X^{7/6}$.

For principal $\psi$, the line $\Re w'=1+\varepsilon$ contributes $J$ in place of $J^{1/2}$, but the sum over $\chi$ contributes no factor $K\sqrt M$. The corresponding estimate is
\[
 \begin{aligned}
 \frac{KJ}{R}(1+F_0)^{1/2}
 &\ll\frac{KJ}{R}+\frac{J^{5/2}}{\sqrt M R^{3/2}}\\
 &\ll X^{5\eta/2}M^2RX^{-5/6}.
 \end{aligned}
\]
Here the first term is $O(X^{2\eta}M^2R/(AB))$ and the second is $O(X^{5\eta/2}M^2R/A^{5/2})$. Both $AB$ and $A^{5/2}$ equal $X^{5/6}$.

Summing over the at most $M^2$ residue pairs cancels $M^{-2}$, and the joint expansion restores the factor $2M$. The choices of $\mathfrak l,\mathfrak q$ contribute $O(X^{2\eta})$. The divisor count for $r_\parallel$, the trace bound at $r_\parallel\mathfrak q$, and the number of dyadic ranges contribute $X^{o(1)}$. A further monomial of degree $O((\log\log X)^2)$ whose local factors are bounded by $2$ contributes at most $2^{O((\log\log X)^2)}=X^{o(1)}$.

At $R=X^{0.761}$ the powers of $X$ in the nonprincipal and principal bounds, apart from $O(\eta)$ corrections, are $-151/6000$ and $-217/3000$, respectively. The corresponding power in $X^\eta MR^{1/2}/B$ for $j_a=0$ is $-239/2000$. To account for the corrections, use $R\ll X^{0.761+\eta}$ and $M\le X^{4\eta}$. The nonprincipal bound has correction at most $(3+12+4+2+1+3/2)\eta=23.5\eta$, apart from $o(1)$ in the exponent. The summands come from the frequency ranges, the factor $M^3$, the joint expansion, the number of choices of $\mathfrak l,\mathfrak q$, the contour loss, and the upper limit on $R$. In the principal case the analogous correction is at most $(5/2+8+4+2+1+1)\eta=18.5\eta$. For $j_a=0$ it is at most $(1+4+2+1/2)\eta=7.5\eta$. Thus all three corrections are at most $25\eta+o(1)$ and leave a saving greater than $\eta$.

Combining the nonzero-frequency bounds with the complete-residue calculation and the two truncation estimates proves \eqref{long-weighted-evaluation} with error $O_\varepsilon(X^{-\eta/16+\varepsilon})$ for every fixed $\varepsilon>0$. Taking $N_{\rm loc}=1$ and $\varepsilon$ sufficiently small gives Proposition~\ref{long} with $c=\eta/100=10^{-7}$.
\end{proof}
\section{Periods and local factors}\label{heightsect}
We estimate the real periods and Tamagawa products in the height family and in the family of twists. A lower bound for the period gives an upper bound for the group order in terms of the leading coefficient and the regulator. In rank zero, a period upper bound and control of the Tamagawa product give a comparison in the opposite direction on the twists.

\subsection{The real period}
We bound the period from below for every curve of height at most $H$. The invariant differential on the primitive short equation is $dx/(2y)$. Write $u_{\mathrm W}$ for the scale of the change of coordinates from a global minimal equation to this short equation. The discriminants satisfy $\Delta_{\rm short}=u_{\mathrm W}^{12}\Delta_{\min}$, and the pullback of $dx/(2y)$ is $u_{\mathrm W}^{-1}\omega_E$ by the transformation laws \cite[Chapter~III, Section~1 and Chapter~VIII, Section~8]{aec}. Minimality gives $v_p(\Delta_{\min})\le v_p(\Delta_{\rm short})$ at each prime, so $v_p(u_{\mathrm W})\ge0$ for every $p$ and $|u_{\mathrm W}|\ge1$.

For $h(E)\le H$, set $x=H^{1/6}x'$, $y=H^{1/4}y'$, $a'=aH^{-1/3}$ and $b'=bH^{-1/2}$. We have $|a'|,|b'|\le1$, so $x'^3+a'x'+b'$ lies between $5$ and $31$ on $[2,3]$. The change of variables contributes the factor $H^{-1/12}$ to the differential. Integrating over the positive real branch above this interval and using $|u_{\mathrm W}|\ge1$, we obtain
\[
 \Omega_E\ge H^{-1/12}\int_2^3\frac{dx'}{2\sqrt{x'^3+a'x'+b'}}
 \ge\frac{H^{-1/12}}{2\sqrt{31}}.
\]
The torsion bound $\#E(\Q)_{\rm tors}\le16$ follows from Mazur's theorem \cite[Theorem~8]{mazur}. Since each Tamagawa number is at least one, the strong Birch--Swinnerton-Dyer theorem in the form \eqref{bsd-all} gives
\begin{equation}\label{order-conversion}
 H^{-1/12}\#\Sha(E/\Q)\le512\sqrt{31}\,\frac{L_E^*}{\Reg_E}
 \qquad(h(E)\le H).
\end{equation}

\subsection{Two-sided comparison on the twists}
We take $H=40XD^6$ and show that the periods of the twists are of order $H^{-1/12}$. For $d\in\D$ and $(a,b)\in\mathcal S$ with $(F,d)=1$, the twisted equation has coefficients $ad^2$ and $bd^3$ and discriminant $-16Fd^6$. The discriminant valuations are $4$ at $2$, $1$ at the primes of $F$, and $6$ at the primes of $d$. Every valuation is less than $12$, so the equation is minimal. Its height is less than $H$, since
\[
 \max\{4(1.01)^3,27(1.01)^2\}(1.01)^6<40.
\]

The rescaled coefficients $a'=ad^2H^{-1/3}$ and $b'=bd^3H^{-1/2}$ lie in fixed compact subintervals of $(0,\infty)$. The cubic in $x'$ is strictly increasing, since its derivative is $3x'^2+a'$. Its unique real root $r_{\rm real}$ is uniformly bounded: it is negative and satisfies $|r_{\rm real}|^3+a'|r_{\rm real}|=b'$. On writing $x'=r_{\rm real}+z$, we have
\[
 x'^3+a'x'+b'=z\big((z+3r_{\rm real}/2)^2+3r_{\rm real}^2/4+a'\big).
\]
For bounded $z>0$ this is at least $cz$ for a uniform $c>0$. For $z\ge3|r_{\rm real}|+1$ the squared term is at least $z^2/4$, giving a lower bound of $z^3/4$ for the cubic. The period integral over both branches above $x'\ge r_{\rm real}$ is therefore bounded after rescaling, by comparison with $z^{-1/2}$ at zero and $z^{-3/2}$ at infinity. Together with the lower bound for all curves of height at most $H$, this proves $\Omega_E\asymp H^{-1/12}$ on the twists.

At each prime of $F$, the unramified twist preserves type $\mathrm I_1$, whose Tamagawa number is one. At each prime of $d$, which is at least $5$, the twist of the good reduction curve has type $\mathrm I_0^*$. The reduction at $2$ is additive as well. The Tamagawa number at each of these additive primes is at most $4$ by Tate's algorithm \cite{tate}. There are no other bad primes, so $\prod_pc_p(E)\le4^{1+\omega(d)}$. Using $\#E(\Q)_{\rm tors}\ge1$ for the lower bound and the torsion bound for the upper bound, we deduce from the period estimate and \eqref{bsd} that
\begin{equation}\label{shaestimate}
 4^{-\omega(d)}L(1/2,E)\ll H^{-1/12}\#\Sha(E/\Q)\ll L(1/2,E)
\end{equation}
on the twisted curves of rank zero. Uniformly for $D\le(\log X)^{C_0}$, the factor $4^{\omega(d)}$ is $(\log H)^{o(1)}$. Indeed, for each $\delta>0$ only finitely many primes fail $4\le p^\delta$, so $4^{\omega(d)}\ll_\delta d^\delta$. The following estimate gives a smaller loss for almost all twists.

\begin{lemma}\label{tam}
Fix $\sigma>\log4$. Uniformly for $D\to\infty$ with $D\le(\log X)^{C_0}$, all but $o(D)$ elements of $\D$ satisfy $4^{\omega(d)}\le(\log\log X)^\sigma$. In particular, there are $\gg D$ twists $d$ for which every eligible twisted curve $E$ of rank zero at height bound $H=40XD^6$ satisfies
\begin{equation}\label{tamcomp}
 (\log\log X)^{-\sigma}L(1/2,E)\ll H^{-1/12}\#\Sha(E/\Q)\ll L(1/2,E).
\end{equation}
By Lemma~\ref{rankbridge}, this includes every eligible curve with $L(1/2,E)>0$.
\end{lemma}

\begin{proof}
Choose a fixed $z>1$ with $z-1<\sigma\log z/\log4$. Such a choice is possible because $\log z/(z-1)\to1$ as $z\downarrow1$. Expanding over the prime divisors gives $z^{\omega(n)}=\sum_{m\mid n}\mu^2(m)(z-1)^{\omega(m)}$. All terms are nonnegative. After counting multiples of each $m$, we can extend the sum to all squarefree integers supported on primes at most $1.01D$. Using $\log(1+x)\le x$ and Mertens' estimate, we obtain
\begin{align*}
 \sum_{n\le1.01D}z^{\omega(n)}
 &\le1.01D\sum_{m\le1.01D}\frac{\mu^2(m)(z-1)^{\omega(m)}}m\\
 &\le1.01D\prod_{p\le1.01D}\Big(1+\frac{z-1}p\Big)
 \ll_{z,C_0}D(\log\log X)^{z-1}.
\end{align*}
If $4^{\omega(d)}>(\log\log X)^\sigma$, then $z^{\omega(d)}>(\log\log X)^{\sigma\log z/\log4}$. The number of exceptions is consequently
\[
 \ll_{z,C_0}D(\log\log X)^{z-1-\sigma\log z/\log4}=o(D).
\]
Since $\#\D\ge cD$ for a fixed $c>0$, at least $cD/2$ twists remain for large $X$. Inserting the bound for $4^{\omega(d)}$ on these twists into \eqref{shaestimate} gives \eqref{tamcomp}.
\end{proof}

\section{Polynomial weights and independent models}\label{polysect}
We compare averages of polynomials in the small-prime coefficients with expectations over independent residue pairs. For the long sum in \eqref{afe}, the residue law is weighted by the local Euler factors. For the square of the weighted dual sum, we use uniform residues and retain a separate integral in the real coordinates to account for the conductor in the exponential weight.

Let $X\to\infty$ and put
\[
 y\coloneqq X^{\vartheta/(\log\log X)},\qquad
 Q\coloneqq\log y=\frac{\vartheta\log X}{\log\log X},
\]
where $\vartheta>0$ is a small fixed constant chosen after the polynomial degrees. Implied constants may depend on $\vartheta$, except in estimates used to choose parameters fixed before $\vartheta$. We have $\log Q=\log\log X-\log\log\log X+\log\vartheta\sim\log\log X$. As before, $D\le(\log X)^{C_0}$ for a fixed $C_0$.

The full box consists of the integer pairs with $|a|\le2A$ and $|b|\le2B$. We study the central values $L(1/2,E_{a,b}^d)$ on two collections. The first consists of all primitive nonsingular pairs in the full box, with $d=1$, $E_{a,b}^1=E_{a,b}$ and $\chi_1=1$. In the second, for a fixed $d\in\D$ as in Section~\ref{basebox}, we take $(a,b)\in\mathcal S$ with $(F,d)=1$. In sums over $d$ we may replace $\D$ by any subset of size at least a fixed multiple of $D$, such as the subset in Lemma~\ref{tam}. In both collections $\sum_{p\mid d}1/p\ll1$ by \eqref{totient}. For each $d$ we write $\E$ for the sum over its collection divided by the size of the full box, and $\BoxAv$ for the average over that box. In particular $\E1\le1$.

We use the periodic coefficients of \eqref{loc} on all pairs and set
\[
 U_{p,d}\coloneqq\frac{\chi_d(p)\lambda(p)}{\sqrt p}\quad(p\ge5),\qquad
 S_d\coloneqq\sum_{5\le p\le y}U_{p,d}.
\]
When $d$ is fixed we write $S$ for $S_d$. Let $\unif$ denote expectation with respect to independent uniform residue pairs modulo the odd primes. By \eqref{loc} and \eqref{aver},
\begin{equation}\label{local}
 |\lambda(p)|\le2,\qquad \unif\lambda(p)=0,\qquad
 \unif\lambda(p)^2=\unif\ind_{p\nmid F}=1-1/p\qquad(p\ge5).
\end{equation}
For $5\le p\le y$ with $p\nmid d$, we also use the probability law with density proportional to $\ind_{p^2\nmid F}(1-U_{p,d}+\ind_{p\nmid F}/p)^{-1}$ relative to uniform residue pairs modulo $p^2$. Write $\loc$ for expectation under the product of these laws. At $p\mid d$ we take $U_{p,d}=0$ in both models. Under the weighted law,
\begin{equation}\label{biased}
 \loc U_{p,d}=1/p+O(p^{-3/2}),\qquad
 \loc U_{p,d}^2=1/p+O(p^{-3/2})\qquad(p\nmid d).
\end{equation}
The uniform mean of $U_{p,d}$ is zero and its second moment is $(1-1/p)/p$. The unnormalized density in the notation of \eqref{constant} is $\ind_{p^2\nmid F}G_p$, with $G_p=1+U_{p,d}+O(1/p)$. When we multiply by $G_p$ and average, the leading contribution for either of the first two moments is the uniform second moment. The remaining terms are $O(p^{-3/2})$ by $|U_{p,d}|\le2/\sqrt p$. The residues excluded by $p^2\mid F$ have density $O(p^{-2})$ by the count in Lemma~\ref{sieve}, so their removal does not change the error. Dividing by $c_p^\flat=1+O(p^{-3/2})$ gives \eqref{biased}.

\subsection{Comparison with independent residues}
We control the discrepancy between the full box and the uniform product law by the periods of the individual terms. Write $W=\sum_jc_j\prod_lf_{jl}(a,b)$, where $f_{jl}$ depends only on the residues of $(a,b)$ modulo an odd prime $p_{jl}$ and $c_j$ does not depend on $(a,b)$. We call $\sum_j|c_j|\prod_l\|f_{jl}\|_\infty$ the coefficient bound of this expansion. A function of one pair of residues, such as a power of the trace, may be treated as a single factor.

Suppose the coefficient bound is at most $X^\kappa$ and in every term the product of the primes $p_{jl}$, counted with repetition, is at most $X^\kappa$. Then
\begin{equation}\label{trans}
 |\BoxAv W-\unif W|\ll X^{-1/3+2\kappa}.
\end{equation}
For a term of period $m$ in both coordinates, the empirical law of $(a,b)\bmod m$ on the full box differs from the uniform law by $O(m/X^{1/3})$ in total variation. In each coordinate, the number of integers in a residue class differs from the number of integers on that side divided by $m$ by at most one, and the shorter side has order $X^{1/3}$. The period of the term divides its prime product, so $m\le X^\kappa$. The Chinese remainder theorem identifies the complete average with the expectation under the uniform product law. Multiplying each discrepancy by the supremum bound for its term and summing proves \eqref{trans}. We use $\kappa\le1/16$. When $W$ is nonnegative, the average over either collection with the same normalization is bounded above by the full box average.

\subsection{Averaging the splitting parameter}
We average the splitting parameter in the approximate functional equation over a fixed interval. For the second collection keep $\eta=10^{-5}$ and fix a smooth density $\varpi\ge0$ of integral one supported on a compact subinterval of $(0.759,0.761)$. Define
\begin{align*}
 P_d^+&\coloneqq\int_\R\varpi(\theta)P_{X^\theta}(a,b;d)\,d\theta,\\
 P_{d,\nu}^-&\coloneqq\int_\R\varpi(\theta)P_{2^\nu Fd^2/X^\theta}(a,b;d)\,d\theta.
\end{align*}
Since \eqref{afe} holds throughout the support of $\varpi$, on the second collection we have
\begin{equation}\label{avsplit}
 L(1/2,E_{a,b}^d)=P_d^++\epsilon_{a,b}\chi_d(2^\nu F)P_{d,\nu}^-,\qquad N_{a,b}=2^\nu F.
\end{equation}
Write $\sum^{(d)}$ for the sum over the second collection with $d$ fixed, and put $\sum^* f(a,b,d)\coloneqq\sum_{d\in\D}\sum^{(d)}w_X(a,b)f(a,b,d)$.

In the next two lemmas $W_d$ is a polynomial of degree $O((\log\log X)^2)$ in $(U_{p,d})_{5\le p\le y}$, with coefficients independent of $(a,b)$. We impose the bounds of \eqref{trans} with $\kappa=10^{-10}$, counting each occurrence of $U_{p,d}$ in the prime product and using $2$ as the bound for $|\lambda(p)|$ in the coefficient bound. For fixed $d$ we omit the subscript of $W_d$.

\begin{lemma}\label{polyL}
Uniformly in $d$,
\begin{equation}\label{longweight}
 \frac1{AB}\sum\nolimits^{(d)}w_XWP_d^+=c(d)\loc W+O(X^{-\eta/300}),
\end{equation}
where $c(d)\asymp1$ is the constant in \eqref{constant}.
\end{lemma}

\begin{proof}
Group the factors of each monomial by prime. After discarding terms that vanish identically, divide each local factor by its supremum and absorb that supremum into the coefficient. The resulting products $W_{\rm loc}$ satisfy the hypotheses of the weighted comparison in Section~\ref{rawlong}: their primes are at least $5$ and do not divide $d$, and the product of the distinct primes is at most $X^\kappa$. The sum of the absolute coefficients after normalization is at most $X^\kappa$.

By the definition of the local law, the product of local averages in Proposition~\ref{long-weighted-comparison} is $\loc W_{\rm loc}$. That proposition is uniform in $\theta$ on the support of $\varpi$, so we may integrate its formula and sum over monomials. Each normalized product contributes an error of order $X^{-\eta/16+\varepsilon}$. Using the coefficient bound and choosing $\varepsilon$ small enough that $\eta/16-\kappa-\varepsilon>\eta/300$ proves \eqref{longweight}.
\end{proof}

For the comparison of dual sums, let $(A_p,B_p)$ be independent uniform residue pairs modulo the odd primes and put $F_p=4A_p^3+27B_p^2$. A superscript $*$ denotes evaluation on these pairs, for the traces in \eqref{loc}, their multiplicative extension and the weights $W_d^*$. On the support of $w$ put $F_\infty=X(4x_1^3+27x_2^2)$. For fixed $\nu$ define
\begin{align*}
 \epsilon_d^*&\coloneqq\chi_d(2^\nu)\prod_{p\mid d}\Big(\frac{F_p}p\Big),\\
 P_d^{-*}&\coloneqq\int_\R\varpi(\theta)\sum_{n\ge1}
 \frac{\lambda^*(n)\chi_d(n)}{\sqrt n}
 \exp\Big(-\frac{2\pi nX^\theta}{2^\nu F_\infty d^2}\Big)\,d\theta.
\end{align*}
Thus the real coordinates determine the length of the series, while the finite residues determine the character in $\epsilon_d^*$.

\begin{lemma}\label{polyS}
For each $\nu\in\{0,1,2,3,4\}$ and weights $W_d$ as above,
\begin{multline}\label{shortweight}
 \frac1{AB}\sum_{a,b}w_X\Big|\sum_{d\in\D}\chi_d(2^\nu F)W_dP_{d,\nu}^-\Big|^2\\
 =\int_{\R^2}w(x_1,x_2)\,\unif\Big|\sum_{d\in\D}\epsilon_d^*W_d^*P_d^{-*}\Big|^2\,dx_1\,dx_2
 +O(X^{-1}).
\end{multline}
\end{lemma}

\begin{proof}
We truncate both series at $X^{0.245}$. On the support of $w$ the length is $O(X^{0.241}D^2)$. As in Section~\ref{rawshort}, split the exponential into two equal factors. On the tail the first factor is bounded by its value at $X^{0.245}$, which is $O(\exp(-cX^{0.004}/D^2))$ for some $c>0$. The second factor gives a polynomial bound on the sum of absolute coefficients using $|\lambda(n)|\le\tau(n)$. The same argument applies to the residue model since $|\lambda^*(n)|\le\tau(n)$. The weights on either side have modulus at most $X^{10^{-10}}$ by the coefficient bound, in particular $|W_d^*|\le X^{10^{-10}}$. Thus the tails remain exponentially small after summation over twists and expansion of the square, even with losses of a fixed power of $X$.

In the expanded square fix the twist indices $d,e$ and conjugate the second weight. The smoothed series are real. The two factors have separate integration variables $\theta_1,\theta_2$, since we average each factor before squaring. Write $n_1,n_2$ for the odd series indices and $n_0$ for the product of the primes in the two weight monomials, with multiplicity. Then $n_0\le X^{2\cdot10^{-10}}$, and the periodic part has period dividing $m=\rad(den_0n_1n_2)$ in both coordinates. The continuous weight has uniformly bounded derivatives of each fixed order with respect to $a/A,b/B$, as in Section~\ref{rawshort}. On the support of $w$, the ratio $F/X$ is smooth and bounded away from zero, and differentiating the exponential introduces bounded factors of the form $v^j e^{-v}$ with $v\ge0$.

We first complete the sum in $b$, using $m/B\le X^{-0.01+2\cdot10^{-10}+o(1)}$. If a prime outside $den_0$ divides $n_1n_2$ exactly once, the complete mean in $b$ has a factor given by the mean of $\lambda(p)$ over $b\bmod p$ at fixed $a$. This factor is zero by \eqref{loc}, since $b$ runs through every residue in each character sum. In the remaining terms each prime outside $den_0$ dividing $n_1n_2$ occurs there at least twice. Hence $m\le den_0\sqrt{n_1n_2}$ and $m/A\le X^{0.245-1/3+2\cdot10^{-10}+o(1)}$, so we can also complete in $a$.

Both ratios are at most $X^{-0.009}$ for large $X$. Applying the Poisson estimates of Section~\ref{rawshort} with $j$ integrations by parts, we sum the errors using the two coefficient bounds and $\sum_{n\le X^{0.245}}\tau(n)/\sqrt n\ll X^{0.1225}\log X$. After division by $AB$, the resulting bound is
\[
 \ll_j D^2X^{0.245+2\cdot10^{-10}}(\log X)^2X^{-0.009j}=O(X^{-1})
 \qquad(j=200).
\]
The terms discarded after completion in $b$ also have zero joint mean and can therefore be reinserted. By the Chinese remainder theorem the joint mean is the expectation on the right of \eqref{shortweight}, with $F_\infty$ retained inside the integral over $(x_1,x_2)$. Recombining the series and the monomials and restoring the tails proves the identity.
\end{proof}

\section{Polynomial approximation of the weights}\label{approxsect}
We construct polynomial weights for restricting $S$ to an interval of fixed length. A Gaussian gives the restriction on the total sum. Bounds on the individual block sums allow us to approximate the Gaussian weight by Taylor polynomials of controlled degree. Throughout this section $u$ ranges over a fixed compact interval in $[0,\infty)$ and $t$ over a fixed compact interval in $\R$.

Split the primes at $y_0=X^{\vartheta/(\log\log X)^2}$ and set $y_i=\min(y_{i-1}^2,y)$ until $y_n=y$. Define
\[
 S_0\coloneqq\sum_{5\le p\le y_0}U_{p,d},\qquad
 S_i\coloneqq\sum_{y_{i-1}<p\le y_i}U_{p,d}\quad(1\le i\le n),\qquad
 S=\sum_{i=0}^n S_i.
\]
The block sums are independent under both $\unif$ and $\loc$. The logarithms $\log y_i$ double until the last step, when $\log y_n=\log y$. Since $\log y/\log y_0=\log\log X$, we have $n\ll\log\log\log X$ and $\sum_{i=1}^n\log y_i\le3\log y$. Also, $y_i\le y_{i-1}^2$, so Mertens' estimate gives a bounded sum of $1/p$ in each block with $i\ge1$.

For the fixed twist $d$, put
\[
 \xi\coloneqq S-u\log Q,\qquad
 \mathcal B_d\coloneqq\{\,|\xi|\le a_*,\ |S_i|\le\sqrt{\log\log X}\ (1\le i\le n)\,\},
\]
where $a_*\ge2$ is a large constant to be fixed in the proof of Proposition~\ref{mixed}. Write $\exp_j(z)=\sum_{l=0}^jz^l/l!$. To approximate the Fourier integral of the Gaussian, restrict the range of integration and truncate the Taylor series separately on each block. With $J_0=\lceil C(\log\log X)^2\rceil$ and $J_i=\lceil C\log\log X\rceil$ for $i\ge1$, set
\begin{equation}\label{bt}
 B_t\coloneqq\int_{-\Theta\sqrt{\log\log X}}^{\Theta\sqrt{\log\log X}}
 \frac{e^{-\varrho^2/4-\mathrm i\varrho u\log Q}}{\sqrt{4\pi}}
 \prod_{i=0}^n\exp_{J_i}\big((t/2+\mathrm i\varrho)S_i\big)\,d\varrho.
\end{equation}
The integrands at $\varrho$ and $-\varrho$ are complex conjugates, so $B_t$ is a real polynomial. Define
\[
 B_t^\circ\coloneqq e^{tS/2-\xi^2},\qquad
 W_t\coloneqq\Big(1-\frac{\xi^2}{a_*^2}-\frac{1}{\log\log X}\sum_{i=1}^nS_i^2\Big)B_t^2,
\]
and let $W_t^\circ$ be the corresponding expression with $B_t^\circ$ in place of $B_t$. The multiplier in $W_t$ gives the required sign outside $\mathcal B_d$.

\begin{lemma}\label{approx}
For any $A_1>0$ and fixed $q_{\rm norm}\ge1$, choose $\Theta$ and then $C$ sufficiently large. For all sufficiently small fixed $\vartheta>0$, under either $\unif$ or $\loc$ we have
\begin{equation}\label{closeness}
 \begin{aligned}
 &\|B_t-B_t^\circ\|_{q_{\rm norm}}+\|B_t^2-(B_t^\circ)^2\|_{q_{\rm norm}}\\
 &\hspace{3em}+\|W_t-W_t^\circ\|_{q_{\rm norm}}\ll(\log X)^{-A_1}.
 \end{aligned}
\end{equation}
Each of the three differences is also $O((\log X)^{-A_1})$ pointwise on $\mathcal B_d$. In particular, on the integer box,
\begin{equation}\label{sign}
 W_t\le C_tQ^{tu}\ind_{\mathcal B_d},\qquad B_t^2\gg_t Q^{tu}\quad\text{on }\mathcal B_d.
\end{equation}
The polynomials $B_t^2$ and $W_t$ satisfy the hypotheses of \eqref{trans} with $\kappa=10^{-10}$.
\end{lemma}

\begin{proof}
The block sums have moment bounds on two different scales. Write $\|\cdot\|_{q_{\rm norm}}$ for the $L^{q_{\rm norm}}$ norm under the product law in use. Put $V_0=\log\log X$ and $V_i=1$ for $i\ge1$. Equations \eqref{local} and \eqref{biased} give a mean of $O(V_i)$ for $S_i$ under either product law, using the bounds for the reciprocal-prime sums. Each summand has modulus at most $2/\sqrt p$. By Hoeffding's lemma and independence, the centered sum has moment generating function at most $\exp(C_1s^2V_i)$ for $s\in\R$ and a constant $C_1>0$. Optimizing Markov's inequality for the two signs of $s$ gives a two-sided deviation bound $2e^{-z^2/(4C_1V_i)}$ at distance $z>0$ from the mean. Integration against $q_{\rm norm}z^{q_{\rm norm}-1}\,dz$, with the substitution $w=z^2/(4C_1V_i)$, bounds the centered absolute moment by $2(4C_1V_i)^{q_{\rm norm}/2}\Gamma(1+q_{\rm norm}/2)$. Taking the $q_{\rm norm}$th root and adding the mean gives $\|S_i\|_{q_{\rm norm}}\ll V_i+\sqrt{q_{\rm norm}V_i}$.

For $b=t/2+\mathrm i\varrho$ and real $s$, the integral remainder in Taylor's formula gives
\[
 |e^{bs}-\exp_j(bs)|\le e^{|t||s|/2}\frac{|bs|^{j+1}}{(j+1)!}.
\]
At $s=S_i$, apply Cauchy--Schwarz to the $q_{\rm norm}$th power of this bound. For the exponential use the moment generating function bound at both signs of $q_{\rm norm}|t|$, with the mean restored. For the power of $S_i$ use the moment bound of order $2q_{\rm norm}(j+1)$. With $(j+1)!\ge((j+1)/e)^{j+1}$, the resulting $L^{q_{\rm norm}}$ error for $|\varrho|\le\Theta\sqrt{\log\log X}$ is at most
\[
 e^{O_{q_{\rm norm},t}(V_i)}
 \left(\frac{C_{q_{\rm norm},t,\Theta}\sqrt{\log\log X}\,(V_i+\sqrt{(j+1)V_i})}{j+1}\right)^{j+1}.
\]
For $j=J_i$ the parenthesis is at most $1/2$ once $C$ is large, both for $V_0=\log\log X$ and for $V_i=1$. Increasing $C$ makes the error at most $(\log X)^{-A_2}$ for any fixed $A_2$. To pass to the product, replace one block factor at a time. Independence gives the norm of each product of factors from distinct blocks as the product of their norms. An unchanged factor has norm at most $e^{O_{q_{\rm norm},t}(V_i)}+(\log X)^{-A_2}$, whether it is the exponential or the Taylor polynomial. Their product contributes at most $e^{O_{q_{\rm norm},t}(\log\log X+n)}$. The triangle inequality therefore bounds the error of replacing the product inside the integral by the sum of the individual replacement errors multiplied by this factor.

With exact exponentials and integration over $\R$, the Fourier transform of the Gaussian gives $B_t^\circ$. The part of this integral with $|\varrho|>\Theta\sqrt{\log\log X}$ has $L^{q_{\rm norm}}$ norm at most
\[
 O(e^{-\Theta^2\log\log X/8})\|e^{tS/2}\|_{q_{\rm norm}}
 \ll e^{-\Theta^2\log\log X/8+O_{q_{\rm norm},t}(\log\log X)}.
\]
Here the exponential norm follows by multiplying the block bounds, since $\sum_iV_i=\log\log X+n$. We first choose $\Theta$ to make the Gaussian tail sufficiently small and then $C$ to achieve the required Taylor error. As $n\ll\log\log\log X$, these choices bound $\|B_t-B_t^\circ\|_{q_{\rm norm}}$ by $(\log X)^{-A_1}$. The norms of both $B_t$ and $B_t^\circ$ at any fixed order are at most $e^{O_{q_{\rm norm},t}(\log\log X)}$. Factoring the difference of their squares as $(B_t-B_t^\circ)(B_t+B_t^\circ)$ and applying H\"older's inequality gives the required bound for the squares upon prescribing a larger error exponent and norm order for the first factor. By the block moment bounds, the multiplier of $B_t^2$ in $W_t$ has norm $O_{q_{\rm norm}}((\log\log X)^2+n)$. A further application of H\"older's inequality with sufficient room in the error exponent proves \eqref{closeness}.

On $\mathcal B_d$ we have $|S_0|\le u\log Q+a_*+n\sqrt{\log\log X}=O_u(\log\log X)$, hence $\sum_i|S_i|\ll_u\log\log X$. The same Taylor remainder bound applies pointwise: using $|S_i|\le\sqrt{\log\log X}$ for $i\ge1$, the ratio raised to the $(J_i+1)$st power in the factorial estimate is $O_{t,\Theta,u}(1/C)$ on every block. The other factors together contribute at most $e^{O_{t,u}(\log\log X+n)}$. The Gaussian tail is controlled as before, now with $|e^{tS/2}|
\le e^{O_{t,u}(\log\log X)}$. These bounds give the pointwise estimates for the three differences by choosing $\Theta$ and $C$ sufficiently large. On $\mathcal B_d$, $e^{tS-2\xi^2}\asymp_t Q^{tu}$. We may prescribe $\max(A_1,2+\sup|tu|)$ in place of $A_1$, with the supremum over the given parameter ranges. The pointwise error in approximating $B_t^2$ is then smaller than the main term there. The multiplier in $W_t$ is at most one everywhere and nonpositive off $\mathcal B_d$, which proves \eqref{sign}.

The degree of either polynomial is at most $2\sum_i J_i+2=O((\log\log X)^2)$. The block degrees also control the period and the coefficient bound. The multiplier has degree at most two, so each monomial of either polynomial has prime product at most $y^2\prod_{i=0}^n y_i^{2J_i}$. Its logarithm is at most $(8C+o(1))\vartheta\log X$ by $\log y_0=\vartheta\log X/(\log\log X)^2$ and $\sum_{i=1}^n\log y_i\le3\log y$. For the coefficient bound, majorize $|\lambda(p)|$ by $2$ and use $\sum_{p\le y_i}2/\sqrt p\le4\sqrt{y_i}$. The Gaussian weight in \eqref{bt} has integral at most one in absolute value, and $|t/2+\mathrm i\varrho|\ll_{t,\Theta}\sqrt{\log\log X}$ on its range. The squared product of Taylor polynomials therefore contributes at most
\[
 \prod_{i=0}^n(J_i+1)^2(1+C_{\Theta,t}\sqrt{\log\log X y_i})^{2J_i}.
\]
The multiplier in $W_t$ contributes at most $O_u((n+1)(1+\log\log X+\sqrt y)^2)$. In taking logarithms, the factors other than the powers of the $y_i$ contribute $o(\log X)$, since $(\log\log X)^2\log\log\log X=o(\log X)$ and $\log y=\vartheta\log X/(\log\log X)$. Thus the logarithm of the full coefficient bound is at most $(8C+o(1))\vartheta\log X$. Taking $\vartheta$ sufficiently small after $C$ gives both bounds in \eqref{trans} with $\kappa=10^{-10}$.
\end{proof}

\subsection{A local limit estimate}
We estimate the mass of unit intervals under the independent laws and their tilts. Start with either product law on the primes of $S$, allowing a set of primes of bounded reciprocal sum to be omitted. At each retained prime allow an independent positive change of density by a factor $1+O(p^{-1/2})$ for large $p$, with uniform constants. Denote the resulting law by $\mu_{\rm ind}$. At a retained prime outside $d$, \eqref{local}, \eqref{biased} and $|U_{p,d}|\le2/\sqrt p$ give a mean $O(1/p)$ and second moment $1/p+O(p^{-3/2})$. The centered third absolute moment is $O(p^{-3/2})$. The square of the mean is $O(p^{-2})$, so the variance has the same main term as the second moment. By independence and $\sum_{p\le y}1/p=\log Q+O(1)$, the variance of $S$ is $\log Q+O(1)$, since the omitted reciprocal mass is bounded and $\sum_{p\mid d}1/p\ll1$. The sum of the centered third absolute moments is $O(1)$.

The Berry--Esseen inequality \cite[Section~3.4, (3.27)]{chen-goldstein-shao} applies to independent centered real variables $Y_1,\ldots,Y_m$ with finite third absolute moments under a probability law $\mu_{\rm BE}$. They need not be identically distributed. If $v_{\rm sum}\coloneqq\sum_j\operatorname{Var}_{\mu_{\rm BE}}(Y_j)>0$, then
\[
 \sup_{x\in\R}\left|\mathbb P_{\mu_{\rm BE}}\!\left(\frac{\sum_jY_j}{\sqrt{v_{\rm sum}}}\le x\right)
 -\bigl(1-\bar\Phi(x)\bigr)\right|
 \le C\,v_{\rm sum}^{-3/2}\sum_j\E_{\mu_{\rm BE}}|Y_j|^3
\]
with an absolute constant $C$. Apply the inequality with $\mu_{\rm BE}=\mu_{\rm ind}$ and take the $Y_j$ to be the centered prime summands of $S$. Their total variance is $\log Q+O(1)\asymp\log\log X$. The bound on the sum of third moments gives a uniform error of $O((\log\log X)^{-3/2})$ in the standardized distribution function. Write $\mu_S\coloneqq\E_{\mu_{\rm ind}}S$ and $v_S\coloneqq\operatorname{Var}_{\mu_{\rm ind}}(S)$. Subtracting the values at the standardized endpoints gives
\[
 \mathbb P_{\mu_{\rm ind}}(a<S\le a+1)
 =\int_a^{a+1}\frac{\exp(-(s-\mu_S)^2/(2v_S))}{\sqrt{2\pi v_S}}\,ds
 +O((\log\log X)^{-3/2}).
\]
The same formula holds with either endpoint included or excluded, because the distribution function and its left limit are both within $O((\log\log X)^{-3/2})$ of the same continuous normal distribution function. The normal density is uniformly $O((\log\log X)^{-1/2})$ and is $\gg(\log\log X)^{-1/2}$ at bounded distance from the mean. Consequently every unit interval has mass $O((\log\log X)^{-1/2})$, and a unit interval whose midpoint is within a fixed distance of the mean has mass $\gg(\log\log X)^{-1/2}$. Partitioning the line into unit intervals centered relative to $z$ and summing the suprema of $(1+|S-z|)^{-2}$ gives an expectation of $O((\log\log X)^{-1/2})$ uniformly for $z\in\R$.

Each block $S_i$ with $i\ge1$ also has bounded fourth moment under $\mu_{\rm ind}$. Its mean is $O(1)$ by the bound on the reciprocal-prime sum. By independence, its centered fourth moment is the sum of the individual centered fourth moments plus six times the sum of products of variances over unordered pairs of distinct primes. Both sums are $O(1)$ by the bounds on the prime summands and on the reciprocal-prime sum of the block. It follows that for $\Xi=(\log\log X)^{-1}\sum_{i=1}^n S_i^2$ we have $\E_{\mu_{\rm ind}}\Xi=O(n/(\log\log X))$ and $\E_{\mu_{\rm ind}}\Xi^2=O(n^2/(\log\log X)^2)$, the latter by Cauchy--Schwarz.

\begin{lemma}\label{bandzero}
For either collection, uniformly for $u$ in the specified compact interval,
\begin{equation}\label{bandzerobound}
 \E\ind_{\mathcal B_d}\ll(\log\log X)^{-1/2}Q^{-u^2/2}.
\end{equation}
The estimate is unconditional. Every point of the band has weight one, including those with $L(1/2,E_{a,b}^d)=0$.
\end{lemma}

\begin{proof}
On $\mathcal B_d$, the relative pointwise approximation in Lemma~\ref{approx} gives $B_u^2\gg Q^{u^2}$, because $e^{uS-2\xi^2}\asymp Q^{u^2}$ there. The polynomial $B_u^2$ is nonnegative on the full box, so
\[
 \E\ind_{\mathcal B_d}\ll Q^{-u^2}\BoxAv B_u^2.
\]
By \eqref{trans} and \eqref{closeness}, the box average equals $\unif e^{uS-2\xi^2}$ up to $O((\log X)^{-A_1})$ for any preassigned $A_1$. As in the proof of Lemma~\ref{approx}, the norm error exponent for $B_u-B_u^\circ$ is chosen large enough to absorb the norm of the other factor when passing to squares.

We estimate the expectation by tilting the uniform product law by $e^{uS}$. At $p\nmid d$ the mean of $U_{p,d}$ is zero, its second moment is $(1-1/p)/p$, and its third absolute moment is $O(p^{-3/2})$. The Taylor expansion of $e^{uU_{p,d}}$ therefore gives a logarithm of $u^2/(2p)+O(p^{-3/2})$ for the local normalizing factor. Summing over primes with the bounded omitted reciprocal mass gives $\unif e^{uS}\asymp Q^{u^2/2}$. The normalized tilt has local density factors $1+O(p^{-1/2})$, so every unit interval has mass $O((\log\log X)^{-1/2})$ under the tilted law. Summing the suprema of $e^{-2\xi^2}$ over unit intervals shows that its expectation under the tilt is $O((\log\log X)^{-1/2})$ as well. Multiplying by the normalizing factor and then by $Q^{-u^2}$ proves \eqref{bandzerobound}, with the polynomial approximation error absorbed by choosing $A_1$ sufficiently large.
\end{proof}
\section{Upper bounds by Harper's method}\label{sharpsect}
We prove upper bounds for positive moments of the central value, both on the two collections of Section~\ref{polysect} and with the average restricted to the band $\mathcal B_d$. In Harper's argument \cite{harper}, the prime cutoff can be chosen separately for each curve. The prime sums used here include the prime-square terms. Averaging both contributions together yields the required bound without a pointwise estimate for the symmetric-square $L$-function.

\subsection{A pointwise upper bound}
We bound the logarithm of the leading Taylor coefficient at the center by a smoothed sum over prime powers. We use Chandee's explicit-formula argument \cite[Section~2]{chandee}, following Soundararajan \cite{sound}, and separate the central zeros from the other zeros. When the central value does not vanish, we retain the nonpositive term contributed by the zeros.

\begin{lemma}\label{pointwise}
Let $E/\Q$ be an elliptic curve and let $x\ge e^2$. Put $\delta_x\coloneqq1/\log x$ and $r_E\coloneqq\ord_{s=1/2}L(s,E)$. Let $\alpha_p,\beta_p$ be the unitary local roots of $E$, with zeros adjoined when the local degree is less than two. Define
\begin{align*}
 \mathcal P_E(x)&\coloneqq\sum_{p^j\le x}
 \frac{\alpha_p^j+\beta_p^j}{jp^{j(1/2+\delta_x)}}
 \left(1-\frac{j\log p}{\log x}\right),\\
 \mathcal Z_E(v)&\coloneqq\sum_\gamma\frac{v}{v^2+\gamma^2}\qquad(v>0),
\end{align*}
where $j$ runs over positive integers and $1/2+\mathrm i\gamma$ runs over the zeros of $\Lambda(s,E)$ with multiplicity. Uniformly in $E$ and $x$,
\begin{align}
 \log\frac{L^{(r_E)}(1/2,E)}{r_E!}
 &\le \mathcal P_E(x)+\delta_x\log N_E+r_E\log(1/\delta_x)+O(\delta_x),\label{centralcoef}\\
 \log L(1/2,E)
 &\le \mathcal P_E(x)+\delta_x\log N_E
      +(e^{-1}-3/2)\delta_x\mathcal Z_E(\delta_x)+O(\delta_x),\label{atcenter}
\end{align}
where $\log 0=-\infty$.
\end{lemma}

\begin{proof}
Write $\Psi_E(s)\coloneqq-L'(s,E)/L(s,E)$. The completed function in \eqref{unitary} is entire of order one, and elliptic RH places every zero on $\Re s=1/2$. In the Hadamard product, set $z=s-1/2$ and pair the nonzero zeros $\mathrm i\gamma$ and $-\mathrm i\gamma$ for $\gamma>0$. Their factors $1+z^2/\gamma^2$ form a normally convergent product because $\sum_{\gamma>0}\gamma^{-2}<\infty$. The functional equation makes the quotient of $\Lambda(1/2+z,E)$ by $z^{r_E}$ even. The paired product is even as well, so the linear term in the exponent of the remaining exponential factor vanishes. Logarithmic differentiation at real $s>1/2$ gives
\[
 \Psi_E(s)=\tfrac12\log N_E-\log(2\pi)
 +\frac{\Gamma'(s+1/2)}{\Gamma(s+1/2)}-\mathcal Z_E(s-1/2).
\]
In particular, the central zeros contribute $r_E/v$ to $\mathcal Z_E(v)$.

For real $s\ge 1/2+\delta_x$, integrate $\Psi_E(z)x^{z-s}/(z-s)^2$ against $dz/(2\pi\mathrm i)$ on the line $\Re z=s+2$. On this line the Dirichlet series converges absolutely, and Mellin inversion with kernel $1/w^2$ supplies the weight $(\log(x/p^j))_+$. Moving the contour to the left gives
\begin{equation}\label{rank-smoothed-formula}
\begin{aligned}
 &\sum_{p^j\le x}\frac{(\alpha_p^j+\beta_p^j)\log p}{p^{js}}
       \log\frac{x}{p^j}\\
 &\quad=\Psi_E(s)\log x+\Psi_E'(s)
 -\sum_\rho\frac{x^{\rho-s}}{(\rho-s)^2}
 -\sum_{n\ge0}\frac{x^{-1/2-n-s}}{(1/2+n+s)^2},
\end{aligned}
\end{equation}
where $\rho=1/2+\mathrm i\gamma$ runs over the zeros of the completed function with multiplicity. The double pole from the kernel at $z=s$ gives the first two terms. The other residues are negative multiples of the kernel evaluated at zeros of $L(s,E)$. The zeros at $-1/2-n$ are simple: by the functional equation the completion is nonzero there, since $3/2+n$ lies in the region of absolute convergence, and the gamma factor has a simple pole.

The contour shift follows from a zero count on bounded intervals. Take the real part of the completed logarithmic derivative at $2+\mathrm iT_{\rm c}$. Stirling's formula and absolute convergence at $2$ give
\[
 \sum_\gamma\frac{3/2}{(3/2)^2+(T_{\rm c}-\gamma)^2}
 \ll\log(N_E(3+|T_{\rm c}|)).
\]
Each ordinate within distance two of $T_{\rm c}>1$ contributes at least a fixed positive constant. Deleting intervals of radius $c/\log(N_E(3+T_{\rm c}))$ around those ordinates leaves a point $T_{\rm c}'\in[T_{\rm c},T_{\rm c}+1]$ for a sufficiently small absolute $c>0$. This point is at least that distance from every ordinate. By symmetry the same separation holds at $-T_{\rm c}'$.

Fix the left edge at $\Re z=-m$ for a positive integer $m$. On either horizontal edge, subtract the completed logarithmic derivative at $2\pm\mathrm iT_{\rm c}'$. In the difference, each zero with ordinate more than one from the height of the edge contributes $O((\pm T_{\rm c}'-\gamma)^{-2})$, with an implied constant depending on the fixed segment. The preceding real-part estimate bounds the sum of these contributions by $O(\log(N_E(3+T_{\rm c})))$. There are $O(\log(N_E(3+T_{\rm c})))$ remaining zeros, each contributing $O(\log(N_E(3+T_{\rm c})))$ by the choice of height. Returning to $\Psi_E$ by Stirling's formula gives a bound $O(\log^2(N_E(3+T_{\rm c})))$ on the horizontal edges, whose integrals tend to zero as $T_{\rm c}\to\infty$. On the left edge the functional equation, reflection for the logarithmic derivative of $\Gamma$, and absolute convergence at $\Re(1-z)=1+m$ give
\[
 \Psi_E(z)=O\bigl(\log(N_E(3+m+|\Im z|))\bigr).
\]
The remaining integral tends to zero as $m\to\infty$ by the bound $x^{-m-s}/|z-s|^2$ for the modulus of the kernel. This justifies \eqref{rank-smoothed-formula}.

Divide \eqref{rank-smoothed-formula} by $\log x$ and integrate over $s\ge1/2+\delta_x$. The prime side is $\mathcal P_E(x)$, since
\[
 \int_{1/2+\delta_x}^\infty p^{-js}\,ds
 =\frac{p^{-j(1/2+\delta_x)}}{j\log p}.
\]
The first two terms on the right give
$\int_{1/2+\delta_x}^\infty\Psi_E(s)\,ds-\delta_x\Psi_E(1/2+\delta_x)$, using $\Psi_E(s)\to0$ as $s\to\infty$. The bound
\[
 \delta_x\int_{\delta_x}^\infty x^{-v}\sum_\gamma\frac1{v^2+\gamma^2}\,dv
 \le e^{-1}\delta_x\mathcal Z_E(\delta_x)
\]
justifies termwise integration over the nontrivial zeros and controls their total contribution in absolute value. Indeed, one may fix each denominator at $v=\delta_x$ and use $\int_{\delta_x}^\infty x^{-v}\,dv=e^{-1}\delta_x$. The trivial zeros contribute $O(\delta_x^2x^{-1}\sum_{n\ge0}(1+n)^{-2})$. Solving for the integral of $\Psi_E$ and using the boundedness of $\Gamma'/\Gamma$ on $[1,3/2]$ in the formula for $\Psi_E(1/2+\delta_x)$ gives
\begin{equation}\label{intlog}
 \int_{1/2+\delta_x}^\infty\Psi_E(s)\,ds
 \le\mathcal P_E(x)+\tfrac{\delta_x}{2}\log N_E
 +(e^{-1}-1)\delta_x\mathcal Z_E(\delta_x)+O(\delta_x).
\end{equation}

For real $a>1/2$, the positivity of $L(a,E)$ and its limit $1$ at infinity give $\log L(a,E)=\int_a^\infty\Psi_E(s)\,ds$. Subtract $r_E\log(a-1/2)$, split the integral at $1/2+\delta_x$, and let $a\downarrow1/2$. The Taylor expansion gives
\begin{align*}
 \log\frac{L^{(r_E)}(1/2,E)}{r_E!}
 &=r_E\log(1/\delta_x)+\int_{1/2+\delta_x}^\infty\Psi_E(s)\,ds\\
 &\quad+\int_{1/2}^{1/2+\delta_x}
       \left(\Psi_E(s)+\frac{r_E}{s-1/2}\right)\,ds.
\end{align*}
The added term cancels the pole at the center. For $0<v\le\delta_x$, the remaining contribution of the zeros satisfies
\[
 \mathcal Z_E(v)-\frac{r_E}{v}
 =\sum_{\gamma\ne0}\frac{v}{v^2+\gamma^2}
 \ge\frac{v}{\delta_x}
       \left(\mathcal Z_E(\delta_x)-\frac{r_E}{\delta_x}\right).
\]
Integrating this inequality in the formula for $\Psi_E$ bounds the last integral from above by
\[
 \tfrac{\delta_x}{2}\log N_E
 -\tfrac{\delta_x}{2}\left(\mathcal Z_E(\delta_x)-\frac{r_E}{\delta_x}\right)
 +O(\delta_x).
\]
Together with \eqref{intlog}, the combined contribution of the zeros is at most
\[
 (e^{-1}-1)r_E+(e^{-1}-3/2)\delta_x
 \left(\mathcal Z_E(\delta_x)-\frac{r_E}{\delta_x}\right)\le0.
\]
Omitting this term proves \eqref{centralcoef}. If $r_E=0$, retaining it gives \eqref{atcenter}. If $r_E>0$, \eqref{atcenter} holds because $L(1/2,E)=0$.
\end{proof}

\subsection{The moment estimates}
We estimate the full and restricted moments using the same partition of the primes. For the restricted moment we insert the weight $B_{u-q}^2$. It depends only on primes in the first interval of the partition, so the estimates on subsequent intervals are identical for the two moments.

\begin{proposition}\label{sharp}
For each fixed $q>0$, uniformly over the two collections of Section~\ref{polysect},
\begin{equation}\label{globalupper}
 \E L(1/2,E_{a,b}^d)^q\ll_q(\log X)^{q(q-1)/2}.
\end{equation}
For the events $\mathcal B_d$ of Section~\ref{approxsect} and $q>0$,
\begin{equation}\label{bandupper}
 \E[\ind_{\mathcal B_d}L(1/2,E_{a,b}^d)^q]\ll_{q,u}
 (\log\log X)^{-1/2}Q^{-u^2/2+q(u-1/2)}(\log\log X)^{q(q-1)/2}.
\end{equation}
The parameters may be chosen uniformly for $u$ in a fixed compact interval and $q$ in a finite set.
\end{proposition}

\begin{proof}
Take $\log0=-\infty$. For a cutoff $x=X^\beta\ge e^2$ with $0<\beta\le1$, use the weights
\begin{equation}\label{prime-cutoff-weight}
 \rho_x(n)\coloneqq n^{-1/\log x}(1-\log n/\log x)_+.
\end{equation}
For $p\ge5$, define the local summand, including a compensating term at $p^2$, by
\[
 T_{p,d}(x)\coloneqq\rho_x(p)U_{p,d}
 +\frac{\rho_x(p^2)}{2p}\chi_d(p)^2
   \bigl(\lambda(p)^2-2\ind_{p\nmid F}+1\bigr).
\]
For a constant $C_2$ uniform over the two collections, we have
\begin{equation}\label{ch}
 \log L(1/2,E_{a,b}^d)+\tfrac12\log\log X\le\sum_{5\le p\le x}T_{p,d}(x)+\frac{C_2}{\beta}.
\end{equation}
If $L(1/2,E_{a,b}^d)=0$, this holds by convention. Otherwise apply \eqref{atcenter} to $E_{a,b}^d$ and omit the zero term, whose coefficient is $(e^{-1}-3/2)/\log x<0$. For the twists the conductor is $\ll X(2D)^2$. For the primitive nonsingular models in the full box it is $\ll X$ by the conductor--discriminant inequality. In either case $(\log N_E)/\log x=O(1/\beta)$.

The local factors identify the prime and prime-square terms of $\mathcal P_{E_{a,b}^d}(x)$. The primitive models in the full box are minimal at $p\ge5$. In the twisted collection, a prime dividing $d$ is a prime of good reduction for the base curve and of additive reduction for the twist. Thus for $p\ge5$ the sum and the product of the two unitary roots, with zeros adjoined, are $\chi_d(p)\lambda(p)$ and $\chi_d(p)^2\ind_{p\nmid F}$, respectively. Their second power sum is therefore $\chi_d(p)^2(\lambda(p)^2-2\ind_{p\nmid F})$. Prime powers of exponent at least three and the local terms at $2$ and $3$ together contribute $O(1)$, since the local roots have modulus at most one.

The extra term $\rho_x(p^2)\chi_d(p)^2/(2p)$ in $T_{p,d}(x)$ has sum $\tfrac12\log\log x+O(1)$. Indeed, the primes dividing $d$ contribute at most $O(\sum_{p\mid d}1/p)=O(1)$ to the difference from the unweighted sum up to $\sqrt x$. Replacing $\rho_x(p^2)$ by one for $p\le\sqrt x$ changes that sum by at most $O((\log x)^{-1}\sum_{p\le\sqrt x}(\log p)/p)=O(1)$. The difference between $\tfrac12\log\log X$ and $\tfrac12\log\log x$ is $\tfrac12\log(1/\beta)$, which is absorbed by $C_2/\beta$. This proves \eqref{ch}.

The uniform residue law gives precise first and second moments of the summands. By \eqref{local},
\begin{equation}\label{Tp}
 |T_{p,d}(x)|\ll p^{-1/2},\qquad
 \unif T_{p,d}(x)=\frac{\rho_x(p^2)\chi_d(p)^2}{2p^2}.
\end{equation}
For fixed real $a,b$, the linear term in the expansion of $\unif e^{aT_{p,d}(x)+bU_{p,d}}$ is therefore $O_{a,b}(p^{-2})$. In the quadratic term we can replace $aT_{p,d}(x)+bU_{p,d}$ by $(a\rho_x(p)+b)U_{p,d}$ with error $O_{a,b}(p^{-3/2})$, since the prime-square summand is $O(p^{-1})$. The Taylor remainder is $O_{a,b}(p^{-3/2})$ by \eqref{Tp}. Using \eqref{local} for the second moment of $U_{p,d}$ and taking the logarithm gives
\begin{equation}\label{expo}
 \log\unif e^{aT_{p,d}(x)+bU_{p,d}}
 =\frac{\chi_d(p)^2(a\rho_x(p)+b)^2}{2p}+O_{a,b}(p^{-3/2}).
\end{equation}

The prime intervals have cutoffs at geometrically increasing values of $\beta$. Take $\beta_1=\delta/(\log\log X)$ with $\delta>\vartheta$ small, and set $\beta_j=2^{j-1}\beta_1$ up to the largest $J$ with $\beta_J\le\beta_*$, where $\beta_*$ is a small constant. Put $x_j=X^{\beta_j}$, $I_1=[5,x_1]$, and $I_i=(x_{i-1},x_i]$ for $i\ge2$. For $1\le i\le j\le J$, write
\[
 G_{i,j}^{(d)}\coloneqq\sum_{p\in I_i}T_{p,d}(x_j).
\]
Take $U_1'=K\log\log X$ for a large constant $K$, and take $U_i'=\beta_i^{-3/4}$ for $i\ge2$. Call $I_i$ good if $|G_{i,j}^{(d)}|\le U_i'$ for every $j\ge i$, and bad otherwise.

Under the uniform law the sums $G_{i,j}^{(d)}$ have bounded means by \eqref{Tp}. Their centered summands are independent, with ranges of length $O(p^{-1/2})$. The sum of $1/p$ is at most $\log\log X+O(1)$ on $I_1$ and is $O(1)$ on the other intervals, since $x_i=x_{i-1}^2$. Hoeffding's lemma gives a Gaussian tail for the centered sum with these bounds as variance parameters up to an absolute factor. Integrating the tail and adding the bounded mean, as in the proof of Lemma~\ref{approx}, gives for integers $m\ge1$
\begin{equation}\label{momentblock}
 \unif|G_{i,j}^{(d)}|^{2m}\le
 \begin{cases}
 (C_3m\log\log X)^m,&i=1,\\
 (C_3m)^m,&i\ge2.
 \end{cases}
\end{equation}

A preliminary bound for $\E L(1/2,E_{a,b}^d)^{2q}$ will suffice on the curves for which the first interval is bad. Apply \eqref{ch} with $x=\log X$. The inequality $\sum_{p\le\log X}p^{-1/2}\le2\sqrt{\log X}$ and the bound in \eqref{Tp} give $\log L(1/2,E_{a,b}^d)+\tfrac12\log\log X\le C_5\log X/(\log\log X)$ for large $X$. For $C_6\log\log X\le V\le C_5\log X/(\log\log X)$, take $x=X^{B_0/V}$ with fixed $B_0\ge4C_2+1$. By \eqref{ch}, the inequality $\log L(1/2,E_{a,b}^d)+\tfrac12\log\log X\ge V$ forces $\sum_{5\le p\le x}T_{p,d}(x)\ge V/2$. Put $m=\lfloor V/(64B_0)\rfloor$. The prime product in the $2m$th power of this sum is at most $x^{2m}\le X^{1/32}$. By \eqref{Tp}, its coefficient bound is at most $(C\sqrt x)^{2m}\le X^{1/32}$ for large $X$, uniformly in the stated range. Under the product law the sum has bounded mean, and the same argument as for the first line of \eqref{momentblock} gives its $2m$th moment bound. Applying Markov's inequality and \eqref{trans} to the nonnegative normalized power gives
\[
 \E\ind_{\log L(1/2,E_{a,b}^d)+\tfrac12\log\log X\ge V}\ll(C_7m\log\log X/V^2)^m+X^{-1/6}.
\]
Here $m\ge V/(128B_0)$ for large $X$. Hence we can take $C_6$ so large that the first term is at most $e^{-(2q+1)V}$ throughout the range. In the integral against $2qe^{2qV}\,dV$ over this range, the first term is integrable, while the second contributes at most
\[
 O\bigl(X^{-1/6}\exp(2qC_5\log X/(\log\log X))\bigr)=O(X^{-1/6+o(1)})=o(1).
\]
Below $C_6\log\log X$, we bound $(\log X)^q L(1/2,E_{a,b}^d)^{2q}$ by $(\log X)^{2qC_6}$. Dividing the resulting bound by $(\log X)^q$ gives $\E L(1/2,E_{a,b}^d)^{2q}\le(\log X)^{O_q(1)}$ without using a symmetric-square estimate.

Let $\mathcal G$ be the event that $I_1$ is good. To estimate its complement, apply \eqref{trans} to $(G_{1,j}^{(d)}/U_1')^{2m}$ with $m=\lfloor\log\log X\rfloor$. The prime product and the coefficient bound are both at most $X^{2\delta}$. By \eqref{momentblock} and a union bound over $j$, the measure of $\mathcal G^c$ is
\[
 \ll J\bigl((C_3/K^2)^{\lfloor\log\log X\rfloor}+X^{-1/6}\bigr).
\]
Since $J=O(\log\log\log X)$, this is $O((\log X)^{-A_3})$ for any fixed $A_3$ once $K$ is large enough. It follows by Cauchy--Schwarz and the preliminary bound that
\[
 \E[\ind_{\mathcal G^c}L(1/2,E_{a,b}^d)^q]
 \le(\E\ind_{\mathcal G^c})^{1/2}(\E L(1/2,E_{a,b}^d)^{2q})^{1/2}
 \ll(\log X)^{O_q(1)-A_3/2}.
\]
Thus $K$ can be chosen so that the contribution from $\mathcal G^c$, with or without the additional restriction to $\mathcal B_d$, is smaller than any prescribed negative power of $\log X$.

On a good interval we can majorize the exponential by a Taylor polynomial that is positive on all of $\R$. Let $N_i$ be the least even integer at least $C_qU_i'$, with $C_q$ large. For real $|z|\le qU_i'$, the relative Taylor error is at most
\[
 e^{2qU_i'}\left(\frac{eqU_i'}{N_i+1}\right)^{N_i+1}\le e^{-2N_i}.
\]
Consequently $e^z\le(1+O(e^{-N_i}))\exp_{N_i}(z)$ on this range. The even truncation $\exp_{N_i}(z)$ is positive for $z\ge0$ by its coefficients and for $z<0$ because the Taylor remainder is negative. The product of the factors $1+O(e^{-N_i})$ is bounded, since the thresholds $U_i'$ for $i\ge2$ increase geometrically as $i$ decreases from $J$. For $1\le j\le J$, put
\[
 \Pi_j^{(d)}\coloneqq\prod_{i\le j}\exp_{N_i}(qG_{i,j}^{(d)}).
\]
Use $W=1$ for \eqref{globalupper}. For \eqref{bandupper}, put $t=u-q$ and $W=B_t^2$. The product averages we need are
\begin{equation}\label{major}
 \unif[W\Pi_j^{(d)}]\ll
 \begin{cases}
 (\log X)^{q^2/2},&W=1,\\
 (\log\log X)^{-1/2}Q^{u^2/2}(\log\log X)^{q^2/2},&W=B_t^2.
 \end{cases}
\end{equation}

We first compare the polynomial averages in \eqref{major} with exact exponential averages. The factor $W$ depends only on the primes in $I_1$, because $y<x_1$ by $\delta>\vartheta$. For real $z$ the absolute Taylor error is at most $2^{-N_i}e^{2|z|}$, as can be seen by bounding each term of the tail by $2^{-N_i}$ times the corresponding term at $2|z|$. For $i\ge2$, independence and \eqref{expo} with $a=\pm2q$ and $b=0$ give an expected error of $O_q(2^{-N_i})$, using $\sum_{p\in I_i}1/p\ll1$. Each exact exponential mean is bounded below by a positive constant by Jensen's inequality and \eqref{Tp}. Since $\sum_{i\ge2}2^{-N_i}\ll1$, the product of the truncated means is at most a bounded multiple of the product of the exact means on these intervals.

On $I_1$ the weighted error is bounded by Cauchy--Schwarz by
\[
 \ll 2^{-N_1}\|W\|_2
 \bigl(\unif e^{4qG_{1,j}^{(d)}}+\unif e^{-4qG_{1,j}^{(d)}}\bigr)^{1/2}
 \ll 2^{-N_1}e^{O_{q,u}(\log\log X)}.
\]
For the second bound, use \eqref{expo} for the exponential moments. If $W=B_t^2$, use \eqref{closeness} and $e^{tS-2\xi^2}\le e^{tS}$ to bound $\|W\|_2$ by $e^{O_{q,u}(\log\log X)}$, again by \eqref{expo}. The product of the exact exponential means on $I_i$ for $i\ge2$ is at most $e^{O_q(\log\log X)}$ by the same local estimate. Thus for any prescribed $A_4>0$ we can take $K$ large enough that
\[
 \unif[W\Pi_j^{(d)}]\ll\unif[W\mathcal U_j]+(\log X)^{-A_4},
 \qquad \mathcal U_j\coloneqq\exp\left(q\sum_{i\le j}G_{i,j}^{(d)}\right).
\]
If $W=1$, summing \eqref{expo} with $a=q$ and $b=0$ gives $\unif\mathcal U_j\ll_q(\log X)^{q^2/2}$, because $0\le\rho_{x_j}(p)\le1$ and $\sum_{p\le x_j}1/p\le\log\log X+O(1)$.

For $W=B_t^2$, we replace $B_t^2$ by $e^{tS-2\xi^2}$ in the exact exponential average. Cauchy--Schwarz gives
\begin{equation}\label{upper-weight-replacement}
 \left|\unif\big[(B_t^2-e^{tS-2\xi^2})\mathcal U_j\big]\right|
 \le\|B_t^2-e^{tS-2\xi^2}\|_2\,\|\mathcal U_j\|_2.
\end{equation}
By \eqref{closeness} the first factor is $O((\log X)^{-A_1})$. By independence and \eqref{expo} with $a=2q$ and $b=0$, the second is at most $e^{O_q(\log\log X)}$, again using $\sum_{p\le x_j}1/p\le\log\log X+O(1)$. We choose $A_1$ large enough that \eqref{upper-weight-replacement} is $O((\log X)^{-A_4})$.

The density proportional to $\mathcal U_je^{tS}$ defines a product law. Each normalized local density for $p\le y$ is $1+O_{q,u}(p^{-1/2})$ because the exponent at $p$ is $O_{q,u}(p^{-1/2})$. By the local limit estimate of Section~\ref{approxsect}, each unit interval in $\xi$ has mass $O((\log\log X)^{-1/2})$ under this law. Summing the suprema of $e^{-2\xi^2}$ on the unit intervals bounds its mean by $O((\log\log X)^{-1/2})$. The normalizing factor satisfies
\[
 \unif[\mathcal U_je^{tS}]\ll_{q,u}
 \exp\left(\tfrac12(q+t)^2\log Q+\tfrac12q^2(\log\log X-\log Q)\right).
\]
Indeed, for $p\le y$ replacing $\rho_{x_j}(p)$ by one in \eqref{expo} changes the exponent by at most $O_{q,u}(\sum_{p\le y}(\log p)/(p\log x_j))=O_{q,u}(1)$. For $p>y$, use $0\le\rho_{x_j}(p)\le1$ and sum the reciprocals up to $x_j$. Now $q+t=u$ and $\log X/Q=\log\log X/\vartheta$, so multiplying the normalizing factor by the bound for the mean of $e^{-2\xi^2}$ gives the second line of \eqref{major}.

The first bad interval determines the cutoff in the pointwise bound. Suppose the first bad interval is $I_i$ with $i\ge2$. Choose $j\ge i$ with $|G_{i,j}^{(d)}|>U_i'$. At cutoff $x_{i-1}$, only good intervals occur in the prime sum in \eqref{ch}. We majorize their exponentials by the Taylor polynomials and use the even power of $G_{i,j}^{(d)}/U_i'$ to majorize the indicator of the exceptional condition. For a small absolute constant $c>0$, this gives
\[
 (\log X)^{q/2}L(1/2,E_{a,b}^d)^q\ll_q e^{C_2q/\beta_{i-1}}\Pi_{i-1}^{(d)}(G_{i,j}^{(d)}/U_i')^{2m_i},
 \qquad m_i=\lfloor c/\beta_i\rfloor.
\]
If every interval is good, use \eqref{ch} at $x_J$ instead to obtain $(\log X)^{q/2}L(1/2,E_{a,b}^d)^q\ll_q e^{C_2q/\beta_J}\Pi_J^{(d)}$. After multiplication by $W$, both polynomials are nonnegative on the full box. We can therefore enlarge the summation to the full box and apply \eqref{trans}.

To check the hypotheses of \eqref{trans}, a polynomial of degree $j$ in the sums over $I_l$ has prime product at most $x_l^j$. For the truncations and normalized powers used here, the coefficient bound is at most $(1+O_q(\sqrt{x_l}))^j\le x_l^j$ for large $X$, by \eqref{Tp}. The factor $W$ contributes at most $10^{-10}$ to the exponent in \eqref{trans}, by Lemma~\ref{approx}. The even power at the first bad interval contributes at most $2m_i\beta_i\le2c$. Hence for either polynomial we may take
\[
 \kappa\le10^{-10}+\sum_{l\le J}N_l\beta_l+2c
 \le10^{-10}+O_q(K\delta+\beta_*^{1/4})+2c+o(1).
\]
The first interval contributes $O_q(K\delta)$, while the later terms in $\beta_l^{1/4}$ form a geometric series. Choose $c$ small, then $\beta_*$ and $\delta$ small enough that the last bound is below $1/16$. Here $K$ and the degrees in Lemma~\ref{approx} are fixed before choosing $\delta$ and $\vartheta$. The multipliers $e^{C_2q/\beta_{i-1}}$ are at most $(\log X)^{C_2q/\delta}$, and the number of pairs $(i,j)$ is $O((\log\log\log X)^2)$. Thus the errors from \eqref{trans} total $O(X^{-1/7})$.

For each fixed $i,j$ with $j\ge i\ge2$, the uniform product law makes $G_{i,j}^{(d)}$ independent of $W\Pi_{i-1}^{(d)}$, since their primes lie in disjoint intervals. By \eqref{momentblock},
\[
 \unif|G_{i,j}^{(d)}/U_i'|^{2m_i}
 \le(C_3m_i\beta_i^{3/2})^{m_i}
 \le\exp\{-c'\beta_i^{-1}\log(1/\beta_i)\}.
\]
In fact, $\beta_*\le c/2$ ensures $m_i\ge c/(2\beta_i)$, and $C_3c\beta_*^{1/4}\le1$ bounds the base of the power by $\beta_i^{1/4}$. We can thus take $c'=c/8$. By requiring $(c/8)\log(1/\beta_*)\ge2C_2q+1$, we ensure that the moment times $e^{C_2q/\beta_{i-1}}$ is at most $e^{-1/\beta_i}$, since $\beta_{i-1}=\beta_i/2$. Summing over the $J-i+1$ choices of $j$ and then over $i$ gives $\sum_{i=2}^J(J-i+1)e^{-1/\beta_i}\ll1$, because $1/\beta_i$ increases geometrically as $i$ decreases from $J$. In the case in which every interval is good, the multiplier $e^{C_2q/\beta_J}$ is bounded since $\beta_J>\beta_*/2$.

The events just estimated cover $\mathcal G$. With $W=B_t^2$, the second line of \eqref{major} gives
\[
 \E[\ind_{\mathcal G}B_t^2(\log X)^{q/2}L(1/2,E_{a,b}^d)^q]
 \ll_{q,u}(\log\log X)^{-1/2}Q^{u^2/2}(\log\log X)^{q^2/2}+X^{-1/7}.
\]
On $\mathcal G\cap\mathcal B_d$, the lower bound for $B_t^2$ in \eqref{sign} then yields
\begin{multline*}
 \E[\ind_{\mathcal B_d}L(1/2,E_{a,b}^d)^q]\le\E[\ind_{\mathcal G^c}L(1/2,E_{a,b}^d)^q]\\
 +O_{q,u}\bigl((\log X)^{-q/2}Q^{-tu}\E[\ind_{\mathcal G}B_t^2(\log X)^{q/2}L(1/2,E_{a,b}^d)^q]\bigr).
\end{multline*}
By the choice of $K$, the first term is $O((\log X)^{-3-\sup_{u,q}|-u^2/2+q(u-1/2)|})$, which is negligible since $\log\log\log X=o(\log\log X)$. Using $\log X=Q\log\log X/\vartheta$ in the second term gives
\[
 (\log X)^{-q/2}Q^{-tu+u^2/2}(\log\log X)^{q^2/2}
 \asymp Q^{-u^2/2+q(u-1/2)}(\log\log X)^{q(q-1)/2}.
\]
This proves \eqref{bandupper}. With $W=1$, the same decomposition and the first line of \eqref{major} bound $\E[\ind_{\mathcal G}(\log X)^{q/2}L(1/2,E_{a,b}^d)^q]$ by $O_q((\log X)^{q^2/2})$. Multiplying by $(\log X)^{-q/2}$ and adding the negligible contribution from $\mathcal G^c$ proves \eqref{globalupper}.
\end{proof}
\section{A lower bound for the restricted first moment}\label{mixedsect}
We prove a lower bound for the first moment of $L(1/2,E_{a,b}^d)$ on the band $\mathcal B_d$ in the second collection of Section~\ref{polysect}. We use the signed polynomial weight $W_t$ to isolate the band. In the approximate functional equation, the first sum makes a positive contribution for each twist, whereas we control the dual sum only after averaging over the twists.

Let $u$ vary in the compact interval of Section~\ref{approxsect} and put
\begin{equation}\label{params}
 t=u/2-1,\qquad D=K_0Q^{u^2/2}(\log\log X)^{3/2},
\end{equation}
where $K_0$ is a large constant to be chosen. Fix $C_0>2+\sup u^2/2$, with the supremum taken over this interval. In particular, $C_0$ exceeds the exponent of $Q$ in \eqref{params}. For each fixed $K_0$, we have $D\to\infty$ and $D\le(\log X)^{C_0}$ for all sufficiently large $X$. Propositions~\ref{short} and \ref{long} are uniform for $D$ in this range. In the same range, Section~\ref{basebox} gives $\#\D\asymp D$ as $D\to\infty$. The constants in these estimates are independent of $K_0$.

\begin{proposition}\label{mixed}
With the choices in \eqref{params},
\[
 \sum\nolimits^*\ind_{\mathcal B_d}L(1/2,E_{a,b}^d)
 \gg ABD\,(\log\log X)^{-1/2}Q^{-(u-1)^2/2}.
\]
For each fixed $\delta_{\mathrm{tw}}>0$, the same bound holds with $\sum^*$ restricted to any preselected subset $\mathcal T\subseteq\D$ of size at least $\delta_{\mathrm{tw}}D$, provided that $K_0$ is chosen in terms of $\delta_{\mathrm{tw}}$ and the other fixed parameters.
\end{proposition}

\subsection{The contribution of the first sum}
We estimate the first sum under a tilted product law for which the center $u\log Q$ of the band is within $O(1)$ of the mean. For $z$ in a fixed compact real interval and $p\nmid d$, the moments in \eqref{biased} and the bound $|U_{p,d}|^3\ll p^{-3/2}$ give
\[
 \loc e^{zU_{p,d}}=1+\frac{z+z^2/2}{p}+O(p^{-3/2}).
\]
The same error bound holds after taking one or two derivatives in $z$, by Taylor expansion of the differentiated local expectations. Taking logarithms and summing over the primes gives
\begin{equation}\label{mgf}
 \log\loc e^{zS}=(z+z^2/2)\log Q+O(1),
\end{equation}
where we used $\sum_{p\mid d}1/p\ll1$. The error remains $O(1)$ after either of the first two derivatives. Write $\E_{u-1}$ for expectation under the law with density $e^{(u-1)S}/\loc e^{(u-1)S}$ relative to the law of $\loc$. The first two derivatives of \eqref{mgf} at $u-1$ give the mean $u\log Q+O(1)$ and the variance $\log Q+O(1)$ of $S$ under this law.

We apply \eqref{longweight} with $W=W_t$. The approximation \eqref{closeness} allows us to replace $W_t$ by $W_t^\circ$ inside the local expectation, taking the approximation order large enough to absorb the other norms. In terms of $\xi=S-u\log Q$, we have $e^{tS}=e^{(u-1)S}Q^{-u^2/2}e^{-u\xi/2}$. Thus the left side of \eqref{longweight} equals
\begin{equation}\label{tilt}
\begin{aligned}
 &c(d)\big(\loc e^{(u-1)S}\big)Q^{-u^2/2}
 \E_{u-1}\!\left[\left(1-\frac{\xi^2}{a_*^2}
       -\frac{1}{\log\log X}\sum_{i=1}^n S_i^2\right)e^{-u\xi/2-2\xi^2}\right]\\
 &\hspace{6em}{}+O((\log X)^{-A_1}).
\end{aligned}
\end{equation}

The part of the expectation containing $1-\xi^2/a_*^2$ is positive to leading order. The local limit estimate of Section~\ref{approxsect} gives $\E_{u-1}\ind_{|\xi|\le1/2}\gg(\log\log X)^{-1/2}$. On $|\xi|\le1/2$ the expression $(1-\xi^2/a_*^2)e^{-u\xi/2-2\xi^2}$ is bounded below by a positive constant for $a_*\ge2$, uniformly in $u$. It is nonnegative throughout $|\xi|\le a_*$. On the complement, use the upper bound from the same local limit estimate for the unit intervals in each tail. We obtain
\begin{multline*}
 \E_{u-1}\!\left[\ind_{|\xi|>a_*}(\xi^2/a_*^2-1)e^{-u\xi/2-2\xi^2}\right] \\
 \ll(\log\log X)^{-1/2}\sum_{m\ge\lfloor a_*\rfloor}(1+(m+1)^2)
       \exp\big(u(m+1)/2-2m^2\big).
\end{multline*}
The series on the right tends to zero as $a_*\to\infty$, uniformly for $u$ in the compact interval. Choose $a_*$ so that the negative contribution is at most one quarter of the lower bound from $|\xi|\le1/2$.

The block correction in \eqref{tilt} is smaller still. The tilt is a product tilt, so the same local expansions, summed over the primes in block $i$, give mean and variance $O(1)$ for each $S_i$ with $i\ge1$. Since $e^{-u\xi/2-2\xi^2}$ is bounded, the correction has magnitude $O_u(n/(\log\log X))=o((\log\log X)^{-1/2})$. The expectation in \eqref{tilt} is therefore $\gg(\log\log X)^{-1/2}$. The exponent of $Q$ in the prefactor, by \eqref{mgf}, is
\[
 (u-1)+(u-1)^2/2-u^2/2=-1/2.
\]
Together with $c(d)\asymp1$, this gives a lower bound $\gg Q^{-1/2}(\log\log X)^{-1/2}$ for \eqref{tilt}, uniformly in $d$, on taking $A_1$ large enough.

\subsection{A weighted second moment of the dual sum}
We bound the second moment with the polynomial weight itself. For each $\nu\in\{0,1,2,3,4\}$ and each subset $\mathcal T\subseteq\D$, we show that
\begin{equation}\label{localized}
 \frac{1}{AB}\sum_{a,b}w_X
 \left|\sum_{d\in\mathcal T}\chi_d(2^\nu F)W_{t,d}P_{d,\nu}^-\right|^2
 \ll DQ^{1+4t+2t^2}(\log\log X)^{1/2}.
\end{equation}
This estimate uses neither Dirichlet GRH nor elliptic RH. In the full collection we take $\mathcal T=\D$.

Lemma~\ref{polyS}, with weights zero outside $\mathcal T$, reduces the estimate to independent residues. We suppress the stars on weights and traces when the law is clear. In $P_d^{-*}$ retain the odd indices whose prime factors are all at most $X^{0.245}$, including $n=1$. The even indices vanish by the factor at $2$, and each discarded odd index exceeds $X^{0.245}$. The tail estimate of Lemma~\ref{polyS} gives an error $O_j(X^{-j})$ for every $j$, also in the integrated second moment: the sums are of polynomial size, $|W_{t,d}|\le X^{10^{-10}}$, and $D\le(\log X)^{C_0}$. For large $X$ the retained prime set contains all odd primes up to $y$ and every prime dividing $de$ for $d,e\in\mathcal T$.

For the retained primes define
\[
 \begin{aligned}
 G_{d,p}(z)&\coloneqq
 (1-\chi_d(p)\lambda(p)p^{-z}+\ind_{p\nmid F_p}\chi_d(p)^2p^{-2z})^{-1},\\
 G_d(z)&\coloneqq\prod_{3\le p\le X^{0.245}}G_{d,p}(z).
 \end{aligned}
\]
The retained indices include every exponent at each retained prime. Mellin inversion on $\Re z=3/2$ thus gives the product $G_d(z)$ with kernel
\[
 K_d(z)\coloneqq\Gamma(z-1/2)
 \left(\frac{2^\nu F_\infty d^2}{2\pi}\right)^{z-1/2}
 \int\varpi(\theta)X^{-\theta(z-1/2)}\,d\theta.
\]
The weights and dual sums are real, so we may use two Mellin variables without conjugating the second integral. For the pair $d,e$, the integrand apart from the kernels is
\[
 \unif[\epsilon_d^*\epsilon_e^*W_{t,d}W_{t,e}G_d(z_1)G_e(z_2)].
\]
The series are absolutely convergent on the initial lines, and the residue expectation is a finite average for fixed $X$. The coefficient bound $|\lambda(p^j)|\le j+1$ makes each local series holomorphic on $\Re z>1/2$ and bounded there by $(1-p^{-1/2})^{-2}$. The finite products are therefore bounded on the strips, and the decay of $\Gamma$ permits us to move both lines to $\Re z=1/2+1/\log X$.

On these lines, for every fixed $A_{\rm ker}>0$,
\begin{equation}\label{kernel}
 |K_d(z)|\ll_{A_{\rm ker}}\log X\,(1+|\Im z|\log X)^{-A_{\rm ker}}.
\end{equation}
Indeed, $|\Gamma(z-1/2)|\le\Gamma(1/\log X)\ll\log X$, and the conductor power is bounded on the support of $w$. When $|\Im z|\log X\ge1$, at least $A_{\rm ker}$ integrations by parts in $\theta$ give the stated decay. When $|\Im z|\log X<1$, the integral over $\theta$ is bounded directly.

We control the error of replacing the polynomial by its smooth model using a fourth norm of the dual sum. On the shifted line, Taylor expansion and the vanishing first moment of the trace give
$\unif|G_{d,p}(z)|^4=1+O(p^{-1-2/\log X})$ for $p\ge5$. The factor at $3$ is bounded. By independence and
\[
 \sum_p p^{-1-2/\log X}\le\log\zeta(1+2/\log X)\ll\log\log X,
\]
we have $\|G_d(z)\|_4\ll(\log X)^{C_4}$ for a fixed $C_4$. The triangle inequality for the Mellin integral and \eqref{kernel} give the same bound for $\|P_d^{-*}\|_4$, uniformly on the support of $w$, including the negligible truncation error. H\"older's inequality and \eqref{closeness} yield
\[
 \big\|\epsilon_d^*(W_{t,d}^*-W_{t,d}^\circ)P_d^{-*}\big\|_2
 \ll(\log X)^{-A_1+C_4}
\]
in the uniform residue law. This bound also holds on adjoining the finite measure $w(x_1,x_2)\,dx_1\,dx_2$. The triangle inequality over $d\in\mathcal T$ bounds the squared error by $O(D^2(\log X)^{-2(A_1-C_4)})$. By $|a+b|^2\le2|a|^2+2|b|^2$, it remains to bound the square with the weights $W_{t,d}^\circ$. For this square the same Mellin variables and kernels give the joint expectation
\[
 \unif[\epsilon_d^*\epsilon_e^* W_{t,d}^\circ W_{t,e}^\circ G_d(z_1)G_e(z_2)].
\]

The primes dividing exactly one of the twists give cancellation in this expectation. Put $g=(d,e)$, $d_{\rm red}=d/g$, and $e_{\rm red}=e/g$. At $p\mid g$ both twist characters vanish and both Euler factors equal $1$, while the square of $(F_p/p)$ has mean $1-1/p$. At $p\mid d_{\rm red}$ we have $G_{d,p}(z_1)=1$ and $U_{p,d}=0$. Thus only the weight indexed by $e$ contains a trace from this prime. Both $(F_p/p)$ and $(F_p/p)\lambda(p)$ have mean zero by the computation of Section~\ref{rawshort}. For the first mean, sum the symbol of $4a^3+27b^2$ over $b$ and then over $a$. For the second, the bijection $(a,b)\mapsto(z^2a,z^3b)$ for a nonsquare $z$ leaves the discriminant symbol unchanged and reverses the trace. At $p\mid e_{\rm red}$ the same cancellation holds with the roles exchanged, since $G_{e,p}(z_2)=1$ and $U_{p,e}=0$. All primes dividing $de$ lie below $y_0$ for large $X$, because $d,e\ll(\log X)^{C_0}$. These integrations therefore affect only the initial prime group.

For $f\in\{d,e\}$, let $S_{i,f}$ denote the sum of $U_{p,f}$ on the $i$th block and set $\Xi_f\coloneqq(\log\log X)^{-1}\sum_{i=1}^n S_{i,f}^2$. Fix the blocks with $i\ge1$ in the weight indexed by $e$ and write
\[
 \mathfrak h(\xi)\coloneqq(1-\xi^2/a_*^2-\Xi_e)e^{-2\xi^2}.
\]
After factoring out the exponential over the remaining primes, integration at $p\mid d_{\rm red}$ acts on $\mathfrak h$ by
\[
 (\mathcal A_p\mathfrak h)(\xi)
 \coloneqq\E_p\!\left[\Big(\frac{F_p}{p}\Big)G_{e,p}(z_2)e^{tU_{p,e}}\mathfrak h(\xi+U_{p,e})\right],
\]
where $\E_p$ is the uniform average at $p$. For $p\mid e_{\rm red}$ the corresponding operator acts on the weight indexed by $d$, with $G_{d,p}(z_1)$ and $U_{p,d}$ in place of $G_{e,p}(z_2)$ and $U_{p,e}$.

To estimate the operator, define $\|\mathfrak h\|_*\coloneqq\sup_{\xi\in\R}(1+|\xi|)^2|\mathfrak h(\xi)|$. For $p\mid d_{\rm red}$, the local factors give
\[
 G_{e,p}(z_2)e^{tU_{p,e}}=1+(t+p^{1/2-z_2})U_{p,e}+O_t(1/p).
\]
Expand $\mathfrak h(\xi+U_{p,e})$ through the linear term. As $|U_{p,e}|\le2/\sqrt p\le1$, the remainder is bounded by $|U_{p,e}|^2\sup_{|v-\xi|\le1}|\mathfrak h''(v)|/2$. The constant and linear terms in the product have zero mean against $(F_p/p)$. The terms that remain carry a factor $O_t(1/p)$, and $(1+|\xi|)^2$ changes by a bounded factor under shifts of size at most one. Consequently
\begin{equation}\label{operator}
 \|\mathcal A_p\mathfrak h\|_*
 \le\frac{C_t}{p}\big(\|\mathfrak h\|_*+\|\mathfrak h'\|_*+\|\mathfrak h''\|_*\big).
\end{equation}

The operators commute with differentiation. With $l=\omega(d_{\rm red})$, iteration of \eqref{operator} bounds the norm after all the integrations at $p\mid d_{\rm red}$ by
\[
 (3C_t)^l d_{\rm red}^{-1}\max_{0\le j\le2l}\|\mathfrak h^{(j)}\|_*.
\]
For $j\ge1$, Cauchy's formula on $|z-\xi|=\sqrt j$ gives
$\|\mathfrak h^{(j)}\|_*\le C_{a_*}^{j+1}(1+\Xi_e)\sqrt{j!}$.
On this circle we use
\[
 |e^{-2z^2}|\le e^{-\xi^2+4j},\qquad
 (1+|\xi|)^2(1+|z|^2)e^{-\xi^2}\ll1+j,
\]
followed by $j!j^{-j/2}\le\sqrt{j!}$. The bound for $j=0$ follows directly. Because $\sqrt{(2l)!}\le2^ll!$, the integrations at $p\mid d_{\rm red}$ give a factor bounded by a constant times $C^{\omega(d_{\rm red})}\omega(d_{\rm red})!/d_{\rm red}$, leaving the majorant
\begin{equation}\label{remain}
 e^{tS_e}\frac{1+\Xi_e}{(1+|S_e-u\log Q|)^2}
\end{equation}
for the weight indexed by $e$, with the primes of $de$ omitted from the sums. The integrations at $p\mid e_{\rm red}$ give a factor bounded by a constant times $C^{\omega(e_{\rm red})}\omega(e_{\rm red})!/e_{\rm red}$ and the same majorant with $S_d$ and $\Xi_d$ in place of $S_e$ and $\Xi_e$. These integrations separate because the trace at a prime dividing just one twist occurs only in the factor indexed by the other twist.

We use Cauchy--Schwarz over the remaining independent residue pairs. For the factor indexed by $d$, first consider its squared norm without the multiplier $(1+\Xi_d)(1+|S_d-u\log Q|)^{-2}$. This norm squared is the product of the local means of $|G_{d,p}(z_1)|^2e^{2tU_{p,d}}$ for $5\le p\le y$, and of $|G_{d,p}(z_1)|^2$ for $p=3$ and $y<p\le X^{0.245}$, in each case with $p\nmid de$. For $5\le p\le y$ and $p\nmid de$, the mean is
\[
 1+\frac{2t^2+4t\Re(p^{1/2-z_1})+p^{-2/\log X}}{p}+O_t(p^{-3/2}).
\]
To verify this, expand the local factor as
\[
 G_{d,p}(z_1)=1+p^{1/2-z_1}U_{p,d}
     +p^{1-2z_1}\frac{\lambda(p)^2-\ind_{p\nmid F_p}}{p}+O(p^{-3/2}).
\]
The quadratic trace term has zero mean. In the squared modulus the linear term is $2\Re(p^{1/2-z_1})U_{p,d}$. Its product with the term $2tU_{p,d}$ from the exponential gives the mixed contribution after averaging. The remaining quadratic contributions come from the quadratic term of the exponential and the squared modulus of the linear trace term. For $y<p\le X^{0.245}$ the same expansion applies with $t=0$, and the factor at $3$ is bounded.

The prime sums for these two ranges satisfy
\[
 \begin{aligned}
 \sum_{p\le y}\frac{|1-p^{-1/\log X-\mathrm i\Im z_1}|}{p}
 &\ll1+\log(2+|\Im z_1|\log X),\\
 \sum_{p>y}p^{-1-2/\log X}&\le\log\log\log X+O(1).
 \end{aligned}
\]
For the first bound, estimate the numerator by $\min(2,|z_1-1/2|\log p)$, split at $\exp(1/|z_1-1/2|)$, and apply Mertens' estimates on the two ranges. For the second, the reciprocal prime sum over $y<p\le X$ is $\log\log\log X+O(1)$. For each $m\ge1$ the sum over $X^m<p\le X^{m+1}$ is $O(e^{-2m})$. Now use $\log m_p\le m_p-1$ for each full local mean $m_p$. On $5\le p\le y$, the constant coefficient of the reciprocal prime sum is $1+4t+2t^2$; replacing the varying coefficients by this constant introduces an error bounded by the first prime sum displayed above, up to a constant factor. Omitting the primes dividing $de$ changes the reciprocal sum by $O(1)$. Exponentiating, we obtain the product bound
\begin{equation}\label{norm}
 CQ^{1+4t+2t^2}\log\log X\,(1+|\Im z_1|\log X)^C,
\end{equation}
which also holds when $1+4t+2t^2<0$.

The multiplier omitted from the squared norm saves a factor $(\log\log X)^{-1/2}$. Let $\mu_{d,z_1}$ be the independent law defined by dividing each local factor in the squared norm by its uniform mean. At large primes the normalized factors are $1+O_t(p^{-1/2})$, so the local limit estimate of Section~\ref{approxsect} applies. Under $\mu_{d,z_1}$ each block with $i\ge1$ has bounded fourth moment. Indeed, \eqref{local} and the bound for the local density give mean $O_t(1/p)$ for each summand. The centered summands are independent and bounded by $O(p^{-1/2})$, so the centered moment estimate in Lemma~\ref{approx} applies. Thus the squared multiplier has expectation at most
\[
 \begin{aligned}
 &2\E_{\mu_{d,z_1}}(1+|S_d-u\log Q|)^{-4}+2\E_{\mu_{d,z_1}}\Xi_d^2\\
 &\hspace{4em}\ll(\log\log X)^{-1/2}+\frac{n^2}{(\log\log X)^2}\ll(\log\log X)^{-1/2}.
 \end{aligned}
\]
For the first term, sum the unit-interval bound of the local limit estimate against the fourth-power decay. The second term follows from Cauchy--Schwarz and the block fourth-moment bounds. The same argument under $\mu_{e,z_2}$ estimates the square of the multiplier in \eqref{remain}.

The two square roots in Cauchy--Schwarz retain a factor $(\log\log X)^{-1/2}$ relative to the geometric mean of the two bounds in \eqref{norm}. Thus on $\Re z_j=1/2+1/\log X$ we have
\begin{multline*}
 \big|\unif[\epsilon_d^*\epsilon_e^*W_{t,d}^\circ W_{t,e}^\circ G_d(z_1)G_e(z_2)]\big|\\
 \ll\frac{C^{\omega(d_{\rm red})+\omega(e_{\rm red})}\omega(d_{\rm red})!\,\omega(e_{\rm red})!}{d_{\rm red}e_{\rm red}}
 Q^{1+4t+2t^2}(\log\log X)^{1/2}
 \prod_{j=1}^2(1+|\Im z_j|\log X)^C.
\end{multline*}
The bound is uniform on the support of $w$. Take $A_{\rm ker}>C+1$ in \eqref{kernel} and change variables to $(\Im z_j)\log X$. Both kernel integrals are then bounded.

It remains to sum the arithmetic factor over pairs of twists. For fixed $d_{\rm red},e_{\rm red}$ there are at most $1.01D/\max(d_{\rm red},e_{\rm red})$ possible $g$. Since $\max(d_{\rm red},e_{\rm red})\ge\sqrt{d_{\rm red}e_{\rm red}}$, the sum of the arithmetic factors is
\[
 \ll D\left(\sum_{m\ \mathrm{squarefree}}\frac{C^{\omega(m)}\omega(m)!}{m^{3/2}}\right)^2\ll D.
\]
For convergence, use $\omega(m)!=\int_0^\infty e^{-z}z^{\omega(m)}\,dz$ and monotone convergence to write the series as $\int_0^\infty e^{-z}\prod_p(1+Czp^{-3/2})\,dz$. The logarithm of the product is $o(z)$ as $z\to\infty$: after division by $z$, each summand tends to zero and is bounded by $Cp^{-3/2}$. This proves convergence and gives the required bound for the square with the smooth weights.

The choices in the comparisons can be made independently of $K_0$. Fix $C_0>2+\sup u^2/2$ first. Since $1+4t+2t^2\ge-1$, the squared replacement error is negligible if $A_4\coloneqq2(A_1-C_4)>2C_0+4$. Choose $A_1$ large enough for this inequality, for \eqref{tilt}, and for Proposition~\ref{sharp}. We then choose $\Theta$ and $C$, and finally $\vartheta$, as in Lemma~\ref{approx} and Section~\ref{sharpsect}. Lemma~\ref{polyS} and the fourth-norm comparison now give \eqref{localized}.

\subsection{Proof of Proposition~\ref{mixed}}
We combine the two estimates with the choice of $K_0$ that makes the dual contribution smaller than the lower bound from the first sum.

\begin{proof}[Proof of Proposition~\ref{mixed}]
Use $\mathcal T=\D$ for the full collection and otherwise restrict $\sum^*$ to $d\in\mathcal T$. Apply Cauchy--Schwarz over the base pairs separately on each of the at most five strata specified by $\nu$ in \eqref{avsplit}. The character $\chi_d(F)$ in the dual sum imposes $(F,d)=1$. The sign $\epsilon_{a,b}$ and the other eligibility conditions within a stratum depend only on the base pair. Thus, as in Section~\ref{rawshort}, we may discard the sign in Cauchy--Schwarz and extend the nonnegative square to all pairs before applying \eqref{localized}. The base pairs have total mass $O(AB)$. It follows that the absolute dual contribution, divided by $ABD$, is
\[
 \ll D^{-1/2}Q^{(1+4t+2t^2)/2}(\log\log X)^{1/4}
 \ll K_0^{-1/2}Q^{-1/2}(\log\log X)^{-1/2},
\]
where we used \eqref{params} and $1+4t+2t^2=u^2/2-1$. The constants are independent of $K_0$ by uniformity for $D\le(\log X)^{C_0}$.

The first sum is bounded below by a positive constant times $Q^{-1/2}(\log\log X)^{-1/2}$ after summing \eqref{tilt} over $d\in\mathcal T$ and dividing by $ABD$, since $\#\mathcal T\ge\delta_{\mathrm{tw}}D$. We choose $K_0$ large enough, in terms of this density and the fixed constants, that the normalized dual contribution is at most half that lower bound. Therefore
\[
 \sum\nolimits^*W_t L(1/2,E_{a,b}^d)\gg ABD\,Q^{-1/2}(\log\log X)^{-1/2}.
\]
The central values $L(1/2,E_{a,b}^d)$ are nonnegative, so we can apply the one-sided bound on $W_t$ in \eqref{sign} to the whole central value. Dividing by the factor $O_{t,u}(Q^{tu})$ gives the claimed bound, since $-1/2-tu=-(u-1)^2/2$.
\end{proof}

\section{Moment bounds in the height family}\label{momentsect}
We prove the central-value upper bound and both moment lower bounds in Theorem~\ref{main}. The upper bound for the group orders is proved in Section~\ref{allrank-mom}.

\subsection{The central-value upper bound}
\begin{proof}[Proof of the upper bound in \eqref{Zheadline}]
Apply Proposition~\ref{sharp} with $X=H$ and order $k$ to the first collection, where $d=1$. The summands are nonnegative, so the sum over that box dominates the sum over the smaller box defining $\calE(H)$. The full box has size $\asymp H^{5/6}\asymp\#\calE(H)$, which gives the upper bound in \eqref{Zheadline} for every $k>0$, including $0<k<1$.
\end{proof}

\subsection{Lower bounds}
We derive a lower bound on each band by interpolating between the restricted first moment and the upper estimates. The number of twists needed in Proposition~\ref{mixed} determines the size of the base box that fits below height $H$.

\begin{proposition}\label{precise-lower-moments}
For every fixed $k>0$, $1<q<2$, and $\sigma>\log4$,
\begin{equation}\label{Zprecise}
 \frac{1}{\#\calE(H)}\sum_{E\in\calE(H)}L(1/2,E)^k
 \gg_{k,q}\frac{(\log H)^{k^2/10-k/2}}
 {(\log\log H)^{6+k^2/10-k/2+(q/2)\max(1-k,0)}}
\end{equation}
and
\begin{equation}\label{Shaprecise}
 \frac{1}{\#\calE(H)}\sum_{E\in\calE(H)}(\#\Sha(E/\Q))^k
 \gg_{k,q,\sigma}\frac{H^{k/12}(\log H)^{k^2/10-k/2}}
 {(\log\log H)^{6+k^2/10-k/2+(q/2)\max(1-k,0)+\sigma k}}.
\end{equation}
\end{proposition}

Taking $q=3/2$ and $\sigma=2$ gives the lower bounds in Theorem~\ref{main}, since any fixed power of $\log\log H$ is $(\log H)^{o(1)}$.

\begin{proof}
Fix $1<q<2$ and $\sigma>\log4$, and take a compact interval of $u\ge0$ containing the centers to be used. Fix $C_0>2+\sup u^2/2$, the functions $w,\varpi$, and the totient cutoff $c_0$. The proof of Proposition~\ref{mixed} gives a choice of $a_*$ uniform on this interval. Take the polynomial parameters $t$ in a compact set containing $u$, $u-q$, and $u/2-1$ for all these $u$. Fix the norm orders and approximation exponents, including $A_4>2C_0+4$ for the comparison of dual sums. Choose the Taylor and Gaussian constants and the prime group parameters in Proposition~\ref{sharp} and Lemma~\ref{approx}, then take $\vartheta>0$ small enough to satisfy all the bounds on prime products and coefficients.

For the central-value sum take $\mathcal T=\D$. For the Tate--Shafarevich sum take $\mathcal T=\mathcal D_\sigma$, where
\[
 \mathcal D_\sigma\coloneqq\{d\in\D:4^{\omega(d)}\le(\log\log X)^\sigma\}.
\]
Section~\ref{basebox} and Lemma~\ref{tam} give a fixed $\delta_{\mathrm{tw}}>0$ such that both sets have size at least $\delta_{\mathrm{tw}}D$ for large $X$. Choose $K_0$ last, in terms of this density and the other fixed parameters, and take $D$ as in \eqref{params}. For the full set $\D$, the choices are independent of $\sigma$.

Put $Q_H\coloneqq\vartheta\log H/(\log\log H)$. Give each eligible triple $(a,b,d)$ of Section~\ref{basebox} with $d\in\mathcal T$ mass $w_X\ind_{\mathcal B_d}/(ABD)$ and all other triples mass zero. Let $\mathcal M_s$ be the integral of $L(1/2,E_{a,b}^d)^s$ for this measure, with $L(1/2,E_{a,b}^d)^0=1$ even at zero. For each $d\in\mathcal T$, Lemma~\ref{bandzero} and Proposition~\ref{sharp} bound the band sum of order $s\in\{0,q\}$, normalized by the size of the whole integer box, by
\[
 C(\log\log X)^{-1/2}Q^{-u^2/2+s(u-1/2)}(\log\log X)^{s(s-1)/2}.
\]
The order-zero bound uses no Riemann hypothesis, and the bound at $s=q$ uses elliptic RH. The box has size $O(AB)$. Inserting $w_X\le1$ into the nonnegative sums and summing over $O(D)$ twists therefore gives
\[
 \mathcal M_0\ll P,\qquad \mathcal M_q\ll PT^q(\log\log X)^{q(q-1)/2},
 \qquad P\coloneqq(\log\log X)^{-1/2}Q^{-u^2/2},\quad T\coloneqq Q^{u-1/2}.
\]
On the same measure, Proposition~\ref{mixed} gives $\mathcal M_1\gg PT$.

For $k\ge1$, divide the measure by its mass $\mathcal M_0$ and apply Jensen's inequality. It follows that $\mathcal M_k\ge \mathcal M_1^k/\mathcal M_0^{k-1}$, with no restriction that the upper moment order $q$ exceed $k$. For $0<k<1$, let $\alpha=(q-1)/(q-k)$, so that $1=\alpha k+(1-\alpha)q$. H\"older's inequality gives $\mathcal M_1\le \mathcal M_k^\alpha \mathcal M_q^{1-\alpha}$. The lower bound for $\mathcal M_1$ and the upper bound for $\mathcal M_q$ then give the power $-q(q-1)(1-\alpha)/(2\alpha)=-q(1-k)/2$ of $\log\log X$. Thus in both cases
\begin{equation}\label{band-interpolated}
 \mathcal M_k\gg PT^k(\log\log X)^{-q(1-k)_+/2}.
\end{equation}

For each center $u$, choose the large solution $X$ of $H=40XD^6$, with $D$ given by \eqref{params}. This solution is unique for large $H$. Both $Q=\vartheta\log X/\log\log X$ and $\log\log X$ are eventually increasing, the former by the positivity of the derivative of $v/\log v$ for $v>e$. Thus $40XD^6$ is eventually continuous and strictly increasing to infinity. Since $\log D=O(\log\log X)$ uniformly in the compact range of $u$, we have
\[
 \log X=\log H+O(\log\log H),\qquad
 \log\log X\sim\log\log H,\qquad \frac{Q}{Q_H}=1+O(\log\log H/\log H).
\]
By $AB=X^{5/6}$, the normalization satisfies $ABD=40^{-5/6}H^{5/6}D^{-4}$.

The eligible triples with $d\in\mathcal T$ in this range give distinct curves of height at most $H$. A common prime divisor of $a$ and $b$ would give a square divisor of $F$, so $\gcd(a,b)=1$. At $p\mid d$ at least one valuation of the twisted pair $(ad^2,bd^3)$ is exactly $2$ in the first coordinate or $3$ in the second, since $d$ is squarefree. At $p\nmid d$ at least one valuation is zero. The twisted pair is therefore primitive, and its height is at most
\[
 XD^6\max(4\cdot1.01^9,27\cdot1.01^8)
 =27\cdot1.01^8XD^6<40XD^6=H.
\]
The radical of the coefficient gcd recovers $d$, and division by $d^2$ and $d^3$ recovers $a$ and $b$. By uniqueness of primitive models the map from triples to curves is injective, independently of scale. In adding contributions from several boxes we must therefore ensure that the boxes do not contain the same triple.

Let $\calE_{X,\mathcal T}$ be the curves from this range. Since $w_X\le1$, the unweighted sum of $L(1/2,E)^k$ over these curves is at least $ABD\,\mathcal M_k$. Substituting \eqref{params} into $D^{-4}$ and using \eqref{band-interpolated} gives
\begin{equation}\label{one-range}
 \sum_{E\in\calE_{X,\mathcal T}}L(1/2,E)^k
 \gg H^{5/6}(\log\log H)^{-13/2-q(1-k)_+/2}
 Q_H^{-5u^2/2+k(u-1/2)}.
\end{equation}
The factor $D^{-4}$ contributes $Q_H^{-2u^2}$ and $(\log\log H)^{-6}$. The upper moment used in the interpolation is normalized by the whole box.

For the $\Sha$ sum we choose $\mathcal T=\mathcal D_\sigma$ before applying Proposition~\ref{mixed} and keep this set throughout \eqref{band-interpolated}--\eqref{one-range}. Lemma~\ref{tam} gives $\#\mathcal T\ge\delta_{\mathrm{tw}}D$. Each term with $L(1/2,E_{a,b}^d)>0$ comes from an algebraic-rank-zero curve by Lemma~\ref{rankbridge} and satisfies \eqref{tamcomp} by Lemma~\ref{tam}. Terms with $L(1/2,E_{a,b}^d)=0$ contribute nothing to the lower bound. It follows that the sum of $H^{-k/12}(\#\Sha(E/\Q))^k$ over $\calE_{X,\mathcal T}\cap\mathcal R_0(H)$ satisfies the lower bound in \eqref{one-range} with the additional factor $(\log\log H)^{-\sigma k}$.

We choose disjoint twist ranges near the maximizing center $u_*\coloneqq k/5>0$. Take the compact interval to contain $[u_*,u_*+1]$ and fix $C_k$ large enough that $u_*C_k>2\log(1.01)$. Set
\[
 u_j=u_*+\frac{jC_k}{\log\log H},
 \qquad 0\le j\le\left\lfloor\frac{\sqrt{\log\log H}}{C_k}\right\rfloor.
\]
At the corresponding scales with $H=40XD^6$, we have
\[
 \log D_j=\log K_0+\tfrac32\log\log\log H+\tfrac12u_j^2\log Q_H+o(1)
\]
uniformly in $j$. Indeed, $\log X=\log H+O(\log\log H)$ gives both $\log\log\log X-\log\log\log H=o(1)$ and $\log Q-\log Q_H=o(1)$. Since $\log Q_H/(\log\log H)\to1$ and $(u_{j+1}^2-u_j^2)/2\ge u_*C_k/(\log\log H)$, successive logarithmic gaps exceed $\log(1.01)$ for large $H$. The $\gg_k\sqrt{\log\log H}$ intervals $[D_j,1.01D_j]$ are therefore disjoint. A triple has its $d$ in at most one interval, so injectivity allows us to add the unweighted lower sums without counting a curve twice.

The exponent of $Q_H$ in \eqref{one-range} is $k^2/10-k/2-(5/2)(u-u_*)^2$. On our grid $(u-u_*)^2\log Q_H$ is bounded, so the contribution of each range is bounded below by a fixed multiple of its contribution at the maximizing exponent. Summing the bounds in \eqref{one-range} for $L(1/2,E)^k$ gives a lower bound of order
\begin{multline*}
 H^{5/6}(\log\log H)^{-6-q(1-k)_+/2}Q_H^{k^2/10-k/2}\\
 \asymp_{k,q}\frac{H^{5/6}(\log H)^{k^2/10-k/2}}
 {(\log\log H)^{6+k^2/10-k/2+(q/2)(1-k)_+}}.
\end{multline*}
For the $\Sha$ sum the factor $(\log\log H)^{-\sigma k}$ persists, and we multiply by $H^{k/12}$ to undo the height normalization. The resulting sum over the selected rank-zero curves is a lower bound for the sum over $\calE(H)$, since the group orders are finite and the summands are nonnegative. Dividing both sums by $\#\calE(H)\ll H^{5/6}$ gives \eqref{Zprecise} and \eqref{Shaprecise}. The central-value constant is independent of $\sigma$, since we used the full set $\D$.
\end{proof}

\subsection{Simultaneous windows}
We use a single twist range to count curves on which the central value and the normalized group order lie in the same logarithmic window.

\begin{proposition}\label{sim}
For each fixed $u\ge0$ and $\varepsilon>0$, a proportion $\gg_{u,\varepsilon}(\log H)^{-5u^2/2-\varepsilon}$ of the curves in $\calE(H)$ lie in $\mathcal R_0(H)$ and satisfy
\begin{equation}\label{interval}
 (\log H)^{u-1/2-\varepsilon}\le L(1/2,E)\le(\log H)^{u-1/2+\varepsilon}.
\end{equation}
The curves can be chosen to satisfy \eqref{interval} simultaneously with $H^{-1/12}\#\Sha(E/\Q)$ in place of $L(1/2,E)$.
\end{proposition}

\begin{proof}
Use the measure from the proof of the lower bounds in Theorem~\ref{main} at the given $u$, with $P=(\log\log X)^{-1/2}Q^{-u^2/2}$, and $T=Q^{u-1/2}$. Take $q=3/2$ and $\sigma=2$, restrict to $\mathcal D_\sigma$, and use one range with $H=40XD^6$. The estimates on the measure use Dirichlet GRH and elliptic RH. For positive central values we use the rank-zero formula from the strong Birch--Swinnerton-Dyer theorem, as stated in Lemma~\ref{rankbridge}.

We have $\mathcal M_1\gg PT$, $\mathcal M_0\ll P$, and $\mathcal M_q\ll PT^q(\log\log X)^{q(q-1)/2}$. The part of $\mathcal M_1$ from $L(1/2,E_{a,b}^d)\le cT$ is at most $cT\mathcal M_0=O(cPT)$. The part from $L(1/2,E_{a,b}^d)>CT(\log\log X)^{q/2}$ is at most $(CT(\log\log X)^{q/2})^{1-q}\mathcal M_q=O(C^{1-q}PT)$. Choose $c$ small and $C$ large enough that each part is at most $\mathcal M_1/4$. The window $cT<L(1/2,E_{a,b}^d)\le CT(\log\log X)^{q/2}$ thus retains at least half of $\mathcal M_1$. Since every value in the window is at most $CT(\log\log X)^{q/2}$, its measure is $\gg P(\log\log X)^{-q/2}$.

Each triple has mass at most $(ABD)^{-1}$. The height relation and injectivity on triples therefore give at least a constant times
\[
 H^{5/6}(\log\log H)^{-(13+q)/2}Q_H^{-5u^2/2}
\]
distinct rank-zero curves in the window. By \eqref{tamcomp}, both $L(1/2,E)$ and $H^{-1/12}\#\Sha(E/\Q)$ are bounded above and below by $Q_H^{u-1/2}$ times constant multiples of fixed powers of $\log\log H$. Since $Q_H=\vartheta\log H/(\log\log H)$, these bounds put both quantities between $(\log H)^{u-1/2-\varepsilon}$ and $(\log H)^{u-1/2+\varepsilon}$ for large $H$. Dividing the count by $\#\calE(H)$ and writing $Q_H^{-5u^2/2}$ in terms of $\log H$ leaves only fixed powers of $\log\log H$, which can be absorbed into $(\log H)^{-\varepsilon}$. This also applies at $u=0$, when $D=K_0(\log\log X)^{3/2}$ still tends to infinity.
\end{proof}
\section{Distribution of central values}\label{tailsect}
We prove the Gaussian upper-tail bound for central values. A short prime sum accounts for the normal term. A high moment bounds the contribution of the remaining terms outside a set of small relative size.

\begin{lemma}\label{tailcdf}
Let $H\to\infty$ and put
\[
 x\coloneqq H^{1/(100\log\log\log H)},\qquad
 y_H\coloneqq H^{1/(\log\log H)},\qquad z\coloneqq\log\log H.
\]
Use the weights $\rho_x(n)$ of \eqref{prime-cutoff-weight} and the box $\mathcal P_z$ from Section~\ref{height-population}. For $p\ge5$, put
\[
 \lambda_p\coloneqq-p^{-1/2}\sum_{j\bmod p}\left(\frac{j^3+aj+b}{p}\right),\qquad
 w_p\coloneqq\frac{\rho_x(p)}{\sqrt p},\qquad
 S_{\rm short}\coloneqq\sum_{5\le p\le y_H}w_p\lambda_p.
\]
Let $S^*$ be the corresponding sum under the product law of Section~\ref{height-population}. Its variance is $\mathcal V_H\coloneqq\operatorname{Var}_{\rm cond}(S^*)=\log\log H-\log\log\log H+O(1)$. Put $\Phi\coloneqq1-\bar\Phi$. For pairs drawn uniformly from $\mathcal P_z$,
\begin{equation}\label{tail-normal}
 \sup_u\left|\mathbb P_{\mathcal P_z}(S_{\rm short}/\sqrt{\mathcal V_H}\le u)-\Phi(u)\right|
 \ll(\log\log H)^{-1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Under the uniform law modulo $p$, averaging over $b$ gives $\E\lambda_p=0$. For distinct arguments $j$ of the cubic, the two evaluations are jointly uniform, since their linear parts in $(a,b)$ are independent. Only the $p$ diagonal terms in the squared character sum contribute, giving $\E\lambda_p^2=1-1/p$. At $p\le z$, the exclusion removes mass $p^{-10}$ whose reduction modulo $p$ is the origin, where the trace is zero. Conditioning therefore preserves the mean and multiplies the second moment by $(1-p^{-10})^{-1}$.

The bound $|\lambda_p|\le2$ follows from Hasse's bound for nonsingular reduction. A singular cubic has a repeated root $h_{\rm rep}\in\F_p$, since otherwise distinct conjugate roots would each have multiplicity at least two. The coefficient of $j^2$ is zero, so the cubic is $(j-h_{\rm rep})^2(j+2h_{\rm rep})$. Its character sum is the sum of the linear character $\left(\frac{j+2h_{\rm rep}}{p}\right)$ with the term $j=h_{\rm rep}$ omitted. The complete linear character sum is zero; thus the negative of the cubic character sum is $\left(\frac{3h_{\rm rep}}{p}\right)$. In particular, the same bound for $|\lambda_p|$ holds at singular pairs.

We compare moments by first comparing the residue laws for each monomial. In the expansion of a moment of degree $j$, it suffices to count residues modulo the product of $M_z$ and the distinct indexing primes greater than $z$. This modulus $m$ is at most $M_z y_H^j$. If $m=o(H^{1/3})$, counting each coordinate modulo $m$ gives relative frequency error $O(mH^{-1/3})$ on each allowed residue pair. Normalizing by the number of pairs in $\mathcal P_z$ preserves this error, and the Chinese remainder theorem identifies the uniform average over the allowed residues with the independent expectation of the monomial. The resulting moment error is $O(H^{-1/3}M_z y_H^j)$ times the $j$th power of the sum of the sup norms of the local summands.

For independent centered summands with absolute bounds $b_p$, convexity bounds the exponential mean of their sum by $\prod_p\cosh(tb_p)\le e^{t^2\sum_p b_p^2/2}$. Optimizing Markov's inequality for the two tails and integrating gives the bound $2(2\sum_p b_p^2)^{h_{\rm mom}}h_{\rm mom}!$ for the $2h_{\rm mom}$th absolute moment, for every positive integer $h_{\rm mom}$.

The local second moments are $(1-1/p)(1+O(p^{-10}))\ge4/5$. Also $|1-\rho_x(p)^2|\le4\log p/\log x$ for $p\le y_H$, and $\log y_H\le\log x$ for large $H$. Mertens' estimate and $\sum_{p\le s}(\log p)/p\ll\log s$ now give
\[
 \mathcal V_H=\sum_{5\le p\le y_H}\frac{\rho_x(p)^2}{p}+O(1)
 =\log\log y_H+O(1)=\log\log H-\log\log\log H+O(1).
\]
Write $\mathsf X\coloneqq S_{\rm short}/\sqrt{\mathcal V_H}$ on $\mathcal P_z$ and $\mathsf Y\coloneqq S^*/\sqrt{\mathcal V_H}=\sum_p\mathsf Y_p$ in the independent model. The centered summands of $\mathsf Y$ have bounds $b_p=2w_p/\sqrt{\mathcal V_H}$, with $\sum_p b_p^2\le5$ by the local variance lower bound. Set $m_{\rm sm}\coloneqq\lfloor\log\log H/100\rfloor$. The moment bound gives $\CondAv|\mathsf Y|^{2m_{\rm sm}}\le2\cdot10^{m_{\rm sm}}m_{\rm sm}!$.

For large $H$ we have $\mathcal V_H\ge1$ and $w_p\le p^{-1/2}$, so the sup norms of the summands of $\mathsf X$ sum to $O(\sqrt{y_H})$. Since $\log M_z\le6z\log z$, we have $M_z C^{2m_{\rm sm}}=H^{o(1)}$ for any fixed $C>0$. Also $y_H^{3m_{\rm sm}}\le H^{0.03}$. In particular, the moduli needed for moments through degree $2m_{\rm sm}$ are $o(H^{1/3})$. The moment comparison, for $1\le j\le2m_{\rm sm}$, gives
\[
 \left|\E_{\mathcal P_z}\mathsf X^j-\CondAv\mathsf Y^j\right|
 \ll H^{-1/3}M_z C^j y_H^{3j/2}\ll H^{-1/4}.
\]
Thus the $2m_{\rm sm}$th absolute moment is $O(10^{m_{\rm sm}}m_{\rm sm}!)$ for both laws. Put $T_{\rm sm}\coloneqq\sqrt{m_{\rm sm}}/10$ and write $\phi$ for characteristic functions. In the Taylor expansions through degree $2m_{\rm sm}-1$, the constant terms cancel. For real $\upsilon$, the remainder of $e^{\mathrm i t\upsilon}$ has modulus at most $|t\upsilon|^{2m_{\rm sm}}/(2m_{\rm sm})!$. Hence for $|t|\le T_{\rm sm}$,
\[
 |\phi_{\mathsf X}(t)-\phi_{\mathsf Y}(t)|
 \ll H^{-1/4}|t|e^{|t|}+\frac{10^{m_{\rm sm}}m_{\rm sm}!}{(2m_{\rm sm})!}|t|^{2m_{\rm sm}}.
\]
Using $m_{\rm sm}!/(2m_{\rm sm})!\le m_{\rm sm}^{-m_{\rm sm}}$ and integrating against $dt/|t|$ over $[-T_{\rm sm},T_{\rm sm}]$ gives $O(H^{-1/4}T_{\rm sm}e^{T_{\rm sm}}+10^{-m_{\rm sm}}/m_{\rm sm})$.

To compare with a standard normal, write $\sigma_p^2\coloneqq\CondAv\mathsf Y_p^2$, so $\sum_p\sigma_p^2=1$. Let $\mathsf N_p$ be independent centered normal variables of variances $\sigma_p^2$, taking $\mathsf N_p=0$ if $\sigma_p^2=0$. The first two moments of $\mathsf Y_p$ and $\mathsf N_p$ agree, and $\CondAv|\mathsf N_p|^3\ll\sigma_p^3\le b_p^3$. Taylor expansion therefore gives $|\phi_{\mathsf Y_p}(t)-\phi_{\mathsf N_p}(t)|\ll |t|^3 b_p^3$. For $|t|\le T_{\rm sm}$ we have $2|t|b_p\le1$, using $b_p\le2/\sqrt{5\mathcal V_H}$, $m_{\rm sm}\le\log\log H/100$, and $\mathcal V_H\ge\tfrac12\log\log H$ for large $H$. With $\mathsf Y'_p$ an independent copy, the inequality $\cos\upsilon\le1-\upsilon^2/4$ for $|\upsilon|\le1$ gives
\[
 |\phi_{\mathsf Y_p}(t)|^2
 =\CondAv\cos(t(\mathsf Y_p-\mathsf Y'_p))\le1-t^2\sigma_p^2/2.
\]
Both local characteristic functions are thus bounded in modulus by $e^{-t^2\sigma_p^2/4}$. In the telescoping difference of the products, the summand for prime $p$ retains this decay from every other prime. Since $\max_p\sigma_p^2\le4/(5\mathcal V_H)\le1/2$ and $\sum_p b_p^3\ll\mathcal V_H^{-3/2}\sum_p p^{-3/2}\ll\mathcal V_H^{-3/2}$, we obtain
\[
 |\phi_{\mathsf Y}(t)-e^{-t^2/2}|\ll\mathcal V_H^{-3/2}|t|^3e^{-t^2/8},
 \qquad |t|\le T_{\rm sm}.
\]
Its integral against $dt/|t|$ is $O(\mathcal V_H^{-3/2})$.

We use a smoothing inequality for distribution functions $F_1,F_2$ whose laws have finite first absolute moments. If $F_2$ is Lipschitz with constant $L$, then for $T_{\rm sm}>0$,
\begin{equation}\label{cdf-smoothing}
 \|F_1-F_2\|_\infty
 \ll\int_{-T_{\rm sm}}^{T_{\rm sm}}|\phi_1(t)-\phi_2(t)|\,\frac{dt}{|t|}
     +\frac{L}{T_{\rm sm}}.
\end{equation}
To see this, put $\Delta_F\coloneqq F_1-F_2$, which is integrable by the first-moment tail formula, and convolve with the probability kernel
\[
 K^{\rm sm}(\upsilon)\coloneqq\frac{T_{\rm sm}(1-\cos(T_{\rm sm}\upsilon))}{\pi(T_{\rm sm}\upsilon)^2},
\]
extended continuously at zero. Its Fourier transform is $(1-|t|/T_{\rm sm})_+$, as follows by inverting the triangle function. Integration by parts gives $|\widehat{\Delta_F}(t)|=|\phi_1(t)-\phi_2(t)|/|t|$ for $t\ne0$. Fourier inversion bounds $\|\Delta_F*K^{\rm sm}\|_\infty$ by the integral in \eqref{cdf-smoothing} divided by $2\pi$. Choose an absolute $a>0$ so that the kernel has mass $m>3/4$ on $[-a/T_{\rm sm},a/T_{\rm sm}]$. For a displacement $\upsilon$ in this interval, monotonicity of $F_1$ and the Lipschitz estimate for $F_2$ give
\[
 \begin{aligned}
 \Delta_F(u+a/T_{\rm sm}-\upsilon)&\ge\Delta_F(u)-2La/T_{\rm sm},\\
 \Delta_F(u-a/T_{\rm sm}-\upsilon)&\le\Delta_F(u)+2La/T_{\rm sm}.
 \end{aligned}
\]
The contribution from outside the interval has modulus at most $(1-m)\|\Delta_F\|_\infty$. Integrating the two comparisons and taking suprema gives
$(2m-1)\|\Delta_F\|_\infty\le\|\Delta_F*K^{\rm sm}\|_\infty+2La/T_{\rm sm}$, as required.

The law of $\mathsf X$ has finite support, and the standard normal has finite first absolute moment and distribution function with Lipschitz constant $1/\sqrt{2\pi}$. Applying \eqref{cdf-smoothing} with the two characteristic-function estimates and $T_{\rm sm}\asymp\sqrt{\log\log H}$ proves \eqref{tail-normal}.
\end{proof}

\begin{lemma}\label{tailrare}
With the cutoffs, weights, and coefficients of Lemma~\ref{tailcdf}, put $I_p\coloneqq\ind_{p\nmid F}$ and
\begin{equation}\label{tailremainder}
 R_{\rm tail}\coloneqq\sum_{y_H<p\le x}\frac{\rho_x(p)\lambda_p}{\sqrt p}
 +\sum_{5\le p\le\sqrt x}\frac{\rho_x(p^2)}{2p}(\lambda_p^2-2I_p+1).
\end{equation}
For a curve drawn uniformly from $\calE(H)$, we have, with an absolute constant $C$,
\begin{equation}\label{rare-tail}
 \mathbb P_{\calE(H)}(|R_{\rm tail}|>C\log\log\log H)\ll(\log\log H)^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Every summand of $R_{\rm tail}$ depends only on a residue pair at a prime $p\ge5$ for sufficiently large $H$. We use the unconditioned product law $\unif$ of Section~\ref{polysect}. As in Lemma~\ref{tailcdf}, averaging over $b$ gives mean zero for the trace, and joint uniformity at distinct arguments of the cubic gives second moment $1-1/p$. The singular pairs are the $p$ pairs $(-3h^2,2h^3)$, so $\unif I_p=1-1/p$. Hasse's bound and the singular computation, in which at most one term is omitted from a linear character sum, give $|\lambda_p|\le2$. The prime-square terms have means $\rho_x(p^2)/(2p^2)$, so the mean of $R_{\rm tail}$ is $O(1)$.

After grouping the terms at each prime and subtracting their means, the summands have absolute bounds
$C_1(\ind_{y_H<p\le x}/\sqrt p+\ind_{p\le\sqrt x}/p)$. The sum of their squares is $O(\log\log\log H)$ by Mertens' estimate and the definitions of $x$ and $y_H$. The uncentered sup norms sum to $O(\sqrt x)$. For independent centered variables bounded by $b_p$, the exponential mean is at most $\prod_p\cosh(tb_p)\le\exp(t^2\sum_p b_p^2/2)$, as in Lemma~\ref{tailcdf}. Optimizing Markov's inequality and integrating the two-sided tail against $2h_{\rm mom}s^{2h_{\rm mom}-1}\,ds$ bounds the centered moment by $2(2\sum_p b_p^2)^{h_{\rm mom}}h_{\rm mom}!$ for $h_{\rm mom}\ge1$ an integer. Including the bounded mean gives
\[
 \unif|R_{\rm tail}|^{2h_{\rm mom}}\le(C_2 h_{\rm mom}\log\log\log H)^{h_{\rm mom}}.
\]

Each monomial of this even moment has a period $m\le x^{2h_{\rm mom}}$. If $x^{2h_{\rm mom}}=o(H^{1/3})$, the relative frequency error for each residue pair in the unconditioned box is $O(mH^{-1/3})$, and the Chinese remainder theorem identifies the complete residue averages with the model averages. The sum of the uncentered sup norms then gives total moment error $O(H^{-1/3}C_3^{2h_{\rm mom}}x^{3h_{\rm mom}})$. Take $h_{\rm mom}=\lceil\log\log\log H\rceil$. The moduli satisfy the required bound, and $3h_{\rm mom}/(100\log\log\log H)\le0.06$ for large $H$, so the error is $O(H^{-1/4})$. Markov's inequality at $C\log\log\log H$ gives probability $O(e^{-3h_{\rm mom}})$ in the box when $C$ is sufficiently large.

The family $\calE(H)$ occupies a fixed positive fraction of the box. Indeed, positive $a,b$ with $a$ fourth-power-free give nonsingular primitive equations. Among the positive choices of $a$, the fraction removed by the fourth-power condition is at most $\sum_{n\ge2}n^{-4}<1/2$. Thus the probability on $\calE(H)$ is at most a constant times the box probability, which gives \eqref{rare-tail}.
\end{proof}

\begin{proof}[Proof of \eqref{tails}]
For a primitive equation in the height box, $N_E\le16|F|\le32H$. This includes the wild primes: each conductor exponent is at most the valuation of the minimal discriminant, which in turn is at most the valuation of the displayed discriminant. At $p\ge5$ the primitive short equation is minimal, and its unitary local roots have sum $\lambda_p$ and product $I_p$.

For $L(1/2,E)>0$ apply \eqref{atcenter} with $r_E=0$ and discard the nonpositive zero term. The primes $2,3$ and prime powers of degree at least three contribute $O(1)$ altogether, since each local root has modulus at most one. The conductor term is $O(\log\log\log H)$ for the cutoff of Lemma~\ref{tailcdf}. The prime terms split into $S_{\rm short}$ and the first sum in \eqref{tailremainder}. The sum of the squares of the roots is $\lambda_p^2-2I_p$, so the prime-square sum is the second sum in \eqref{tailremainder} minus half the weighted reciprocal prime sum. Here
\[
 \sum_{5\le p\le\sqrt x}\frac{\rho_x(p^2)}p=\log\log x+O(1),
\]
since the weights change the unweighted sum by at most $O((\log x)^{-1}\sum_{p\le\sqrt x}(\log p)/p)=O(1)$. The deterministic term is therefore $-\tfrac12\log\log x+O(1)$. Using $\log\log x=\log\log H-\log(100\log\log\log H)$ gives
\begin{equation}\label{tail-reduction}
 \log L(1/2,E)+\tfrac12\log\log H\le S_{\rm short}+R_{\rm tail}+O(\log\log\log H)
 \qquad(L(1/2,E)>0).
\end{equation}
By Lemma~\ref{tailrare}, outside a set of relative size $O((\log\log H)^{-3})$ in $\calE(H)$ the event in \eqref{tails} implies $S_{\rm short}\ge V\sqrt{\log\log H}-C\log\log\log H$ for an absolute $C$.

The identification with primitive models gives $\calE(H)\subset\mathcal P_z$. At $z=\log\log H$, the ratio \eqref{all-population-ratio} becomes
\begin{equation}\label{largerpop}
 \frac{\#\mathcal P_z}{\#\calE(H)}=1+O((\log\log H)^{-9}+H^{-1/3}).
\end{equation}

For the weak upper event we take the left limit of the empirical distribution function in \eqref{tail-normal}, using continuity of the normal distribution function. In view of \eqref{largerpop}, the proportion in \eqref{tails} is at most
\begin{multline*}
 \bar\Phi\!\left(V\sqrt{\frac{\log\log H}{\mathcal V_H}}
  -\frac{C\log\log\log H}{\sqrt{\mathcal V_H}}\right)\\
 +O\!\left((\log\log H)^{-1/2}+(\log\log H)^{-3}+(\log\log H)^{-9}+H^{-1/3}\right).
\end{multline*}
The bounded normal density makes the additive shift contribute $O(\log\log\log H/\sqrt{\log\log H})$. The dilation contributes $O(\log\log\log H/(\log\log H))$ uniformly in $V$: the variance is $\mathcal V_H=\log\log H-\log\log\log H+O(1)$ and $\sup_{1/2\le a\le2,\,V\in\R}|V|e^{-a^2V^2/2}<\infty$. This proves \eqref{tails}, with coefficient one on $\bar\Phi(V)$.
\end{proof}

\section{Regulators and prime sums in all ranks}\label{allrank-arith}
We derive a pointwise bound for the order of the Tate--Shafarevich group and a sharper regulator bound when the conductor is large. We then estimate the leading coefficient and the rank by prime sums.

\subsection{A pointwise order bound and the large-conductor set}
The minimal discriminant relates the conductor to the height. For $E/\Q$ put $D_E\coloneqq|\Delta_{\min}(E)|$. Then
\begin{equation}\label{conductor-discriminant}
 N_E\mid D_E,\qquad D_E\le16|4a^3+27b^2|\le32h(E).
\end{equation}
The Ogg--Saito formula $v_p(N_E)=v_p(\Delta_{\min})+1-m_p$ holds at every prime, including $2$ and $3$ \cite[Appendix~C, Proposition~16.2]{aec}\cite{saito}. Here $m_p\ge1$ is the number of geometric components in the special fiber of the minimal proper regular model, so $v_p(N_E)\le v_p(\Delta_{\min})$. The minimal discriminant has valuation at most that of the integral short equation at each prime, yielding the remaining bounds.

\begin{lemma}\label{small-conductor-aspect}
As $N_E\to\infty$, uniformly in $E$, the analytic rank $r_E$ satisfies $r_E\ll\log N_E/\log\log N_E$ and
\begin{equation}\label{coefficient-conductor}
 \log^+\!\left(\frac{L^{(r_E)}(1/2,E)}{r_E!}\right)
 \ll\sqrt{\log N_E}+\frac{\log N_E}{\log\log N_E}(1+\log\log\log N_E)=o(\log N_E),
\end{equation}
where $\log^+u\coloneqq\max(0,\log u)$ for $u>0$.
\end{lemma}

\begin{proof}
In \eqref{rank-smoothed-formula} take $x=\log N_E$ and $s=1/2+v$, where $v=2\delta_x$. Divide the formula by $\log x$. The local root bounds and $\log p,\log(x/p^j)\le\log x$ show that the absolute prime contribution after division is at most $2\log x\sum_{n\le x}n^{-1/2}\ll\sqrt{x}\log x$. The trivial-zero sum after division is bounded. In the notation of Lemma~\ref{pointwise}, differentiation of the normally convergent sum gives $|\mathcal Z_E'(v)|\le\mathcal Z_E(v)/v$, since the derivative of each summand has absolute value at most $(v^2+\gamma^2)^{-1}$. The completed-zero sum before division is at most $e^{-2}\mathcal Z_E(v)/v$ in absolute value, since $x^{-v}=e^{-2}$. The gamma term and its derivative are bounded for these real arguments. Inserting the logarithmic derivative identity from the proof of Lemma~\ref{pointwise} into \eqref{rank-smoothed-formula} and using $v\log x=2$ gives
\[
 \left(1-\frac{1+e^{-2}}2\right)\mathcal Z_E(v)
 \le\tfrac12\log N_E+O(1+\sqrt x\log x)=O(\log N_E).
\]
The central zeros contribute $r_E/v$ to the nonnegative sum $\mathcal Z_E(v)$, giving the rank bound. Also $|\mathcal P_E(x)|\le2\sum_{n\le x}n^{-1/2}\ll\sqrt x$. In \eqref{centralcoef} the conductor term is $\log N_E/\log\log N_E$ and the rank term is $r_E\log\log\log N_E$. These estimates give \eqref{coefficient-conductor}.
\end{proof}

\begin{proposition}\label{large-conductor}
For every $\varepsilon>0$ one has, uniformly in rank,
\begin{equation}\label{coarse-order}
 \#\Sha(E/\Q)\ll_\varepsilon h(E)^{1/12+\varepsilon}.
\end{equation}
Unconditionally, the subset $\mathcal U(H)\coloneqq\{E\in\calE(H):N_E\ge H^{1/2}\}$ has complementary proportion $O(H^{-5/24})$. For an absolute constant $c_{\mathrm{reg}}>0$,
\begin{equation}\label{large-regulator}
 \Reg_E\ge(c_{\mathrm{reg}}\log H/r)^r
 \qquad(E\in\mathcal U(H),\ r>0).
\end{equation}
\end{proposition}

\begin{proof}
Helfgott and Venkatesh \cite[Theorem~4.5]{helfven} bound the number of rational isomorphism classes of conductor $n$ by $O_\varepsilon(n^{0.22377\ldots+\varepsilon})$, hence by $O(n^{1/4})$. Summing over $n\le H^{1/2}$ gives $O(H^{5/8})$ curves. The family size is $\asymp H^{5/6}$, so the complementary proportion is $O(H^{-5/24})$.

For positive rank, let $m_E$ be the squared length of the shortest nonzero vector in the Mordell--Weil lattice with inner product $B_E$ from \eqref{height-normalization}. For $N_E$ large, put $\varsigma\coloneqq\log D_E/\log N_E\ge1$ by \eqref{conductor-discriminant}. In degree $1$ with Szpiro ratio $\varsigma$, the small-point estimate of Petsche \cite[Theorem~2, equations~(4)--(5)]{petsche} gives the following lower bound for his N\'eron--Tate height of every nontorsion point:
\[
 \frac{\log D_E}{10^{15}\varsigma^6\log^2(104613\varsigma^2)}.
\]
Petsche uses the height associated with $[0]$, which is half the canonical $x$-coordinate height in \eqref{height-normalization}. Thus $B_E(P,P)$ is twice his height, and this factor of two enters the lower bound for $m_E$ before taking the determinant in rank $r$. An open cube of side $\sqrt{m_E/r}$ in orthonormal coordinates injects into the quotient torus: two of its points differ by a vector of norm strictly less than $\sqrt{m_E}$ and hence cannot differ by a nonzero lattice vector. Its volume is therefore at most the covolume. The regulator, being the Gram determinant, is the square of that covolume, giving $\Reg_E\ge(m_E/r)^r$.

On $\mathcal U(H)$, \eqref{conductor-discriminant} gives $1\le\varsigma\le3$ for large $H$. Thus $m_E\gg\log D_E\gg\log H$, which proves \eqref{large-regulator}. For the pointwise estimate one can allow $\varsigma$ to grow. The strong Birch--Swinnerton-Dyer theorem identifies the rank with the analytic rank, and Lemma~\ref{small-conductor-aspect}, proved using elliptic RH, gives $r\ll\log N_E/\log\log N_E$. Hence
\[
 \frac{r}{m_E}\ll\frac{\varsigma^5\log^2(104613\varsigma^2)}{\log\log N_E},
 \qquad \log^+(r/m_E)\ll1+\log\varsigma\le\varsigma.
\]
Taking logarithms in the lattice bound gives $\log^+(1/\Reg_E)\ll r\varsigma\ll\log D_E/\log\log N_E$. This holds in rank zero as well, where $\Reg_E=1$. By \eqref{coefficient-conductor} we have $\log^+(L_E^*)=o(\log N_E)$, while \eqref{conductor-discriminant} gives $\log N_E\le\log D_E\le\log(32h(E))$. Applying \eqref{order-conversion} at $H=h(E)$ gives \eqref{coarse-order} for $N_E$ sufficiently large in terms of $\varepsilon$. There are only finitely many rational isomorphism classes of bounded conductor by the conductor count, and their finite orders can be absorbed into the constant.
\end{proof}

Taking $\varepsilon/k$ in \eqref{coarse-order} bounds the mean of $(\#\Sha(E/\Q))^k$ by $O_{k,\varepsilon}(H^{k/12+\varepsilon})$. We will use the pointwise estimate at low conductors, where a count alone does not bound the weighted contribution.

\subsection{Prime sums for the coefficient and the rank}
We use one prime sum to bound the leading coefficient and another to detect large ranks. For $p\ge5$ and any residue pair $(a,b)$ modulo $p$, define
\begin{equation}\label{full-local}
 \begin{aligned}
 a_p&\coloneqq-\sum_{v\bmod p}\Bigl(\frac{v^3+av+b}{p}\Bigr),&
 I_p&\coloneqq\ind_{p\nmid4a^3+27b^2},\\
 U_p&\coloneqq\frac{a_p}{p},& C_p&\coloneqq\frac{a_p^2/p-2I_p+1}{2p},
 \end{aligned}
\end{equation}
where the Legendre symbol is zero at zero. For $x\ge e^2$ and $5\le p\le x$, put $u_p\coloneqq\log p/\log x$ and define
\[
 \rho_{1,p}(x)\coloneqq e^{-u_p}(1-u_p),\qquad
 \rho_{2,p}(x)\coloneqq e^{-2u_p}(1-2u_p)_+,\qquad
 \kappa_p(x)\coloneqq u_p(1-u_p).
\]
Set all three weights to zero outside this prime range. For $p\ge5$ the first two weights are $\rho_x(p)$ and $\rho_x(p^2)$ from \eqref{prime-cutoff-weight}. Put
\begin{equation}\label{all-prime-sums}
 T_p(x)\coloneqq \rho_{1,p}(x)U_p+\rho_{2,p}(x)C_p,\qquad
 G(x)\coloneqq\sum_p T_p(x),\qquad R_{\mathrm{pr}}(x)\coloneqq-2\sum_p \kappa_p(x)U_p.
\end{equation}

\begin{lemma}\label{coefficient-rank-sums}
Uniformly on $\calE(H)$ for $x\ge e^2$,
\begin{align}
 \log L_E^*&\le G(x)-\tfrac12\log\log x+\frac{\log N_E}{\log x}+r\log\log x+O(1),\label{all-lead}\\
 r&\le\frac{\log N_E}{\log x}+R_{\mathrm{pr}}(x)+O(1).\label{all-rank-prime}
\end{align}
\end{lemma}

\begin{proof}
At $p\ge5$ the primitive short equation is minimal. Indeed, to reduce the discriminant valuation by scaling would require $p^4\mid c_4=-48a$ and $p^6\mid c_6=-864b$, contrary to primitivity. The padded unitary roots have sum $a_p/\sqrt p$ and product $I_p$. For any residue pair we have $|a_p|\le2\sqrt p$: this is Hasse's bound in the smooth case, and a singular cubic $(v-t)^2(v+2t)$ gives $a_p=\left(\frac{3t}{p}\right)$, including at $t=0$.

In \eqref{centralcoef}, the terms for $p\ge5$ with $j=1,2$ give $G(x)-\tfrac12\sum_p \rho_{2,p}(x)/p$. Primes below $5$ and powers with $j\ge3$ contribute $O(1)$ by the absolute local root bounds. For $5\le p\le\sqrt x$ we have $1-\rho_{2,p}(x)\ll\log p/\log x$. Mertens' estimates $\sum_{p\le t}1/p=\log\log t+O(1)$ and $\sum_{p\le t}(\log p)/p\ll\log t$ then give $\sum_p \rho_{2,p}(x)/p=\log\log x+O(1)$. Substituting in \eqref{centralcoef} yields \eqref{all-lead}, including the term $-\tfrac12\log\log x$.

For the rank take $F_x(t)\coloneqq(\sin(t\log x/2)/(t\log x/2))^2$, with $F_x(0)=1$. In the convention $\widehat F_x(v)=(2\pi)^{-1}\int_\R F_x(t)e^{-\mathrm i tv}\,dt$, squaring the normalized Fourier integral over $[-\log x/2,\log x/2]$ gives $\widehat F_x(v)=(\log x)^{-1}(1-|v|/\log x)_+$. The test function is even and entire, decays quadratically in horizontal strips, and has compactly supported transform. The Weil explicit formula with this triangular test \cite[Section~2]{hb}, applied to \eqref{unitary}, gives
\begin{align}\label{rank-triangle}
 \sum_\gamma F_x(\gamma)
 &=\frac{\log N_E}{\log x}+\frac1{2\pi}\int_\R F_x(t)
 \left(2\Re\frac{\Gamma'(1+\mathrm i t)}{\Gamma(1+\mathrm i t)}-2\log(2\pi)\right)dt\notag\\
 &\quad-2\sum_{p,j\ge1}(\alpha_p^j+\beta_p^j)(\log p)p^{-j/2}\widehat F_x(j\log p).
\end{align}
By elliptic RH all ordinates $\gamma$ are real, so each term on the left is nonnegative and the central zeros contribute exactly $r$ by the strong Birch--Swinnerton-Dyer theorem. The gamma integral is $O((\log x)^{-1})$ by Stirling's formula and the substitution $v=t\log x$. For $p\ge5$ the $j=1$ terms equal $R_{\mathrm{pr}}(x)$, while the corresponding terms at $2,3$ are bounded. The $j=2$ terms are $O((\log x)^{-1}\sum_{p\le\sqrt x}(\log p)/p)=O(1)$. The terms with $j\ge3$ are $O((\log x)^{-1})$ by absolute summability. This proves \eqref{all-rank-prime}.
\end{proof}

For $x=H^\beta\ge e^2$, $0<\beta\le1$, the conductor term and the error in \eqref{all-rank-prime} are bounded by a fixed constant times $1/\beta$ by \eqref{conductor-discriminant}. We may therefore choose absolute $B_{\mathrm{rk}},c_{\mathrm{rk}}>0$ such that
\begin{equation}\label{rank-fail}
 r>B_{\mathrm{rk}}/\beta\ \Longrightarrow\ R_{\mathrm{pr}}(x)\ge c_{\mathrm{rk}}/\beta.
\end{equation}
On $\mathcal U(H)$, combining \eqref{order-conversion}, \eqref{large-regulator}, and \eqref{all-lead} gives
\begin{equation}\label{all-rank-point}
 \log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+O(1/\beta)+\tfrac12\log(1/\beta)+r\log(r\beta/c_{\mathrm{reg}}),
\end{equation}
where the last term is zero at rank zero. Indeed, $\log\log H-\log\log x=\log(1/\beta)$, and for $r>0$ subtracting the logarithm of the regulator lower bound from the rank term in \eqref{all-lead} leaves $r\log(r\beta/c_{\mathrm{reg}})$. When $r\le B_{\mathrm{rk}}/\beta$, the latter term is bounded above by a constant times $1/\beta$, since $u\log(u/c_{\mathrm{reg}})$ is bounded above on $0<u\le B_{\mathrm{rk}}$ and tends to zero at $u=0$. Thus $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+D_*/\beta$ for an absolute $D_*>0$ whenever the rank satisfies this bound.

At $x=\log H$ we have $|R_{\mathrm{pr}}(x)|\ll\sqrt x=o(1/\beta)$ by the local bounds in \eqref{full-local} and $\sum_{n\le x}n^{-1/2}\ll\sqrt x$. Therefore \eqref{rank-fail} rules out $r>B_{\mathrm{rk}}/\beta$ for every curve once $H$ is sufficiently large. The corresponding bound $|G(x)|\ll\sqrt x$ yields an absolute $D_1>0$ with
\begin{equation}\label{all-det-cap}
 \log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le D_1\log H/(\log\log H)\qquad(E\in\mathcal U(H)).
\end{equation}

\section{The full-family upper moment}\label{allrank-mom}
We estimate the moments of the normalized order on $\mathcal U(H)$ and applying the pointwise order bound at smaller conductors. On $\mathcal U(H)$ we use the prime sum for the rank together with the exponential weight for the leading coefficient, since the two sums involve the same local variables.

\subsection{Transferring prime polynomials to independent residues}
We compare averages of prime polynomials in the height box with their averages under independent uniform residues. Write $\mathbb E_{\mathsf B}$ for uniform expectation on $\mathsf B_H$. For the independent averages we use the product law over the odd primes, with expectation $\unif$ as in Section~\ref{polysect}. All local functions in this section depend only on residue pairs at $p\ge5$.

\begin{lemma}\label{full-crt}
Put $\eta_0\coloneqq1/100$. Suppose that each monomial $c\prod_j f_j$ in a polynomial in bounded local functions, with $f_j$ local at $p_j$, satisfies $\prod_j p_j\le H^{\eta_0}$, counting repetitions. Suppose also that the sum over the monomials of $|c|\prod_j\|f_j\|_\infty$ is at most $H^{\eta_0}$. Then the box and product expectations differ by $O(H^{-1/4})$.

Both bounds hold for products of factors of degree $d_i\ge0$ of the form $(t_i W_i)^{d_i}$ or $\sum_{h=0}^{d_i}(t_i W_i)^h/h!$, where $W_i=\sum_{p\le x_i}f_{i,p}$, $x_i=H^{\beta_i}$, and $\sum_i d_i\beta_i\le\eta_0$. Here the least cutoff of a positive-degree factor tends to infinity, $\sum_{p\le x_i}\|f_{i,p}\|_\infty\le C\sqrt{x_i}$ with a common constant $C$, and $|t_i|\le1$ for powers, while all Taylor scalars $|t_i|$ are bounded by a common constant.
\end{lemma}

\begin{proof}
For a monomial, let $q'$ be the product of its distinct primes, or $1$ for a constant. The shorter interval in the box has length $\asymp H^{1/3}$, so counting each coordinate gives probability $(q')^{-2}(1+O(q'H^{-1/3}))$ for every pair of residues modulo $q'$. By the Chinese remainder theorem, the uniform residue law modulo $q'$ gives the product expectation. The error in the monomial average is therefore $O(q'H^{-1/3})$ times $|c|\prod_j\|f_j\|_\infty$. Summing gives $O(H^{-1/3+2\eta_0})=O(H^{-1/4})$.

In a product of the stated form, factor $i$ contributes at most $x_i^{d_i}$ to the prime product and at most $(1+C'\sqrt{x_i})^{d_i}$ to the sum of absolute coefficients weighted by sup norms, for a common constant $C'$. For a power this follows by expanding the power of the sum of the local sup norms. For a Taylor polynomial it follows by using $1/h!\le\binom{d_i}{h}$. The latter bound on the mass is at most $x_i^{d_i}$ for large $H$, uniformly in $i$ for positive degrees. For degree zero both quantities are one. Multiplying over the factors gives the two bounds, since $\prod_i x_i^{d_i}=H^{\sum_i d_i\beta_i}$. The local bounds in the proof of Lemma~\ref{coefficient-rank-sums} give the required sup norm sums for $G$, $R_{\mathrm{pr}}$, and their restrictions to primes through $x_i$, using $\sum_{n\le x_i}n^{-1/2}\ll\sqrt{x_i}$.
\end{proof}

\subsection{Coarse bounds}
We first bound the ordinary moments of the prime sums. The resulting coarse exponential-moment bound will control curves that fail the tests at the smallest cutoff.

\begin{lemma}\label{full-coarse}
In the independent model, for $e^2\le x\le H$, the $2m$th absolute moment of $G(x)$ is at most $(Cm\log\log H)^m$. For $R_{\mathrm{pr}}(x)$ and for the restriction of any $G(x')$ to a block $(H^{\beta/2},H^\beta]$ with $H^{\beta/2}\ge5$, the bound is $(Cm)^m$. These bounds hold for $m\ge1$. In the height box,
\begin{equation}\label{full-coarse-moment}
 \mathbb E_{\mathsf B}[(\log H)^{k}(H^{-1/12}\#\Sha(E/\Q))^{2k}\mathbf1_{\mathcal U(H)}]\le e^{O_k(\log\log H)}\qquad(k>0\text{ fixed}).
\end{equation}
The integrand is zero outside $\mathcal U(H)$, including on pairs that do not represent curves in $\calE(H)$.
\end{lemma}

\begin{proof}
For uniform residues we have $\mathbb E_*a_p=0$, $\mathbb E_*a_p^2=p-1$, and $\mathbb E_*I_p=1-1/p$. The first identity follows by averaging over $b$. For the second, the cubic evaluations at distinct arguments are jointly uniform affine forms, so only the diagonal contributes to the squared character sum. The third follows because the singular pairs are the $p$ pairs $(-3t^2,2t^3)$ with $t\bmod p$. Hence $\mathbb E_*C_p=1/(2p^2)$ and the sums in the lemma have bounded means.

The sum of squared range lengths of the local summands of $G$ is $O(\log\log H)$ by the local bounds and Mertens' estimate. On a block $(H^{\beta/2},H^\beta]$ it is $O(1)$, since the reciprocal primes on the block sum to $O(1)$. For $R_{\mathrm{pr}}(x)$ the sum of squared range lengths is $O(1)$ because $\sum_p \kappa_p(x)^2/p\ll\sum_{p\le x}(\log p)/(p\log x)\ll1$. For a bounded random variable the second derivative of its logarithmic moment generating function is its variance under exponential tilting, which is at most the square of its range length. Integrating this second derivative for the centered variables and using independence gives $\mathbb E_*e^{t(X-\mathbb E_*X)}\le e^{Cvt^2}$ for a sum $X$ with total squared range $O(v)$, $v\ge1$. Optimizing exponential Markov bounds at both signs gives $\mathbb P_*(|X-\mathbb E_*X|>s)\le2e^{-s^2/(4Cv)}$. Integrating against $2ms^{2m-1}\,ds$ bounds the centered moment by $2(4Cv)^m m!$. Including the bounded mean gives $\mathbb E_*|X|^{2m}\le(C' mv)^m$, as asserted.

For \eqref{full-coarse-moment}, choose $c\coloneqq\eta_0/10$ and fix $A_*>4D_*+1$. For $C_k\log\log H\le s\le D_1\log H/(\log\log H)$ put $\beta\coloneqq A_*/s$, $x\coloneqq H^\beta$, and $m\coloneqq\lfloor c/\beta\rfloor$. By \eqref{rank-fail} and \eqref{all-rank-point}, if $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\ge s$ on $\mathcal U(H)$, then either $R_{\mathrm{pr}}(x)\ge c_{\mathrm{rk}}/\beta$ or $G(x)\ge s/2$. Indeed, if the rank exceeds $B_{\mathrm{rk}}/\beta$ the first alternative holds, and otherwise $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+D_*/\beta$ with $D_*/\beta<s/2$. The event indicators are bounded by the even powers of $\beta R_{\mathrm{pr}}(x)/c_{\mathrm{rk}}$ and $2G(x)/s$, respectively. The cutoff tends to infinity uniformly since $\log x\ge(A_*/D_1)\log\log H$. The normalizing scalars are at most one for large $H$, and each power has $2m\beta\le2c$. By Lemma~\ref{full-crt} and the independent moment bounds, the box probability is at most
\[
 (C m\log\log H/s^2)^m+(C m/s^2)^m+O(H^{-1/4}).
\]
For large $H$ we have $cs/(2A_*)\le m\le cs/A_*$. Thus, by taking $C_k$ sufficiently large, each main term is at most $e^{-(2k+1)s}$. Integrate against $2ke^{2ks}\,ds$ above $C_k\log\log H$. The initial part of the expectation is bounded by $e^{2kC_k\log\log H}$ and the transfer error contributes $O(H^{-1/4}e^{2kD_1\log H/(\log\log H)})=o(1)$. The deterministic cap \eqref{all-det-cap} also gives the initial bound if the integration range is empty. This proves \eqref{full-coarse-moment}.
\end{proof}

\subsection{Sharp upper bound by first failure}
We use increasing prime cutoffs. At each cutoff we test the rank and the sizes of the contributions from the prime blocks. If a test first fails at a later cutoff, the bounds from the preceding cutoff still apply, and the moment estimate for the failed test compensates for using the shorter sum.

\begin{lemma}\label{full-sharp}
For fixed $k>0$,
\begin{equation}\label{full-centered-moment}
 \mathbb E_{\mathsf B}[(\log H)^{k/2}(H^{-1/12}\#\Sha(E/\Q))^{k}\mathbf1_{\mathcal U(H)}]\ll_k e^{k^2\tfrac12\log\log H}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $k>0$. Let $\beta_j\coloneqq2^{j-1}\delta/(\log\log H)$ up to the largest $J$ with $\beta_J\le\beta_*$, where $\delta,\beta_*>0$ are fixed small constants to be chosen. Put $x_j\coloneqq H^{\beta_j}$. Then $J=O(\log(2+\log\log H))$ and $\beta_J>\beta_*/2$ for large $H$. Partition the primes into blocks $\mathcal I_1\coloneqq[5,x_1]$ and $\mathcal I_l\coloneqq(x_{l-1},x_l]$ for $l\ge2$. For $l\le j$ write $G_{l,j}\coloneqq\sum_{p\in\mathcal I_l}T_p(x_j)$. The test for block $l$ is $|G_{l,j}|\le M_l$ for every $j\ge l$, where $M_1\coloneqq K\log\log H$ and $M_l\coloneqq\beta_l^{-3/4}$ for $l\ge2$. At scale $i$ the rank test is $r\le B_{\mathrm{rk}}/\beta_i$.

For block $1$ let $n_{\mathrm{tr},1}$ be the least even integer $\ge L_0\log\log H$, and for $l\ge2$ let $n_{\mathrm{tr},l}$ be the least even integer $\ge C'_k M_l$. Using the Taylor polynomials $\exp_n$ defined in Section~\ref{approxsect}, put
\[
 \Pi_j\coloneqq\prod_{l\le j}\exp_{n_{\mathrm{tr},l}}(kG_{l,j}).
\]
For even $n$, $\exp_n(v)>0$ for all real $v$. This follows from the coefficients for $v\ge0$ and from the negative Taylor remainder for $e^v$ for $v<0$. In particular, $\Pi_j>0$ on every pair. For $|v|\le kM_l$, the relative error in approximating $e^v$ by $\exp_{n_{\mathrm{tr},l}}(v)$ is at most
\[
 e^{2kM_l}\left(\frac{ekM_l}{n_{\mathrm{tr},l}+1}\right)^{n_{\mathrm{tr},l}+1}.
\]
This is at most $e^{-2n_{\mathrm{tr},l}}$ for sufficiently large $C'_k,L_0$. Since $M_l$ grows geometrically as $l$ decreases from $J$ for $l\ge2$, the sum $\sum_l e^{-n_{\mathrm{tr},l}}$ is uniformly bounded. Thus when the block tests through $j$ pass, multiplying the relative-error inequalities gives $e^{kG(x_j)}\ll_k\Pi_j$.

We will need a joint estimate that includes the prime sum for the rank. For any fixed $t\in\R$, with $L_0$ sufficiently large in terms of $k,t,K$, we claim that
\begin{equation}\label{full-tilt}
 \unif[\Pi_j e^{tR_{\mathrm{pr}}(x_i)}]\ll_{k,t} e^{k^2\tfrac12\log\log H}\qquad(1\le i,j\le J).
\end{equation}
Write $R_{\mathrm{pr};i,l}$ for the restriction of $R_{\mathrm{pr}}(x_i)$ to block $l$. For $l\ge2$ the sum of squared range lengths in $\pm2kG_{l,j}+tR_{\mathrm{pr};i,l}$ is $O_{k,t}(1)$ by the estimates in Lemma~\ref{full-coarse} and $(a+b)^2\le2a^2+2b^2$. On the first block the corresponding bound is $O_{k,t}(\log\log H)$. The means are bounded in both cases. The logarithmic moment generating function estimate in that lemma gives exponential means $O_{k,t}(1)$ on later blocks and $e^{O_{k,t}(\log\log H)}$ on the first block. The exponential series gives $|\exp_n(v)-e^v|\le2^{-n}e^{2|v|}$ for real $v$. It follows that replacing $e^{kG_{l,j}}$ by $\exp_{n_{\mathrm{tr},l}}(kG_{l,j})$ changes its mean weighted by $e^{tR_{\mathrm{pr};i,l}}$ by $O_{k,t}(2^{-n_{\mathrm{tr},l}})$ on later blocks and by $2^{-n_{\mathrm{tr},1}}e^{O_{k,t}(\log\log H)}$ on the first. By Jensen's inequality each exact weighted mean is bounded below by a positive constant because the mean of its exponent is bounded. For $L_0$ sufficiently large the relative errors have bounded sum, by geometric growth of $n_{\mathrm{tr},l}$ as $l$ decreases from $J$ for $l\ge2$. Independence across the blocks now bounds the product of the truncated means by a constant times the product of the exact means. The exact factors for primes outside the blocks of $\Pi_j$ are unchanged.

The product law also factors the exact weighted mean over individual primes. At each $p\ge5$, the two prime sums contribute the local exponent
\[
 Q_{p;i,j}\coloneqq\bigl(k\rho_{1,p}(x_j)-2t\kappa_p(x_i)\bigr)U_p
       +k\rho_{2,p}(x_j)C_p.
\]
This exponent is $O_{k,t}(p^{-1/2})$ and has mean $O_k(p^{-2})$. To compute its second moment, use $\unif U_p^2=(p-1)/p^2$, $|C_p|\ll1/p$, and the fact that all the weights lie in $[0,1]$:
\[
 \unif Q_{p;i,j}^2=\frac{k^2\rho_{1,p}(x_j)^2}{p}
       +O_{k,t}\!\left(p^{-3/2}+\frac{\kappa_p(x_i)}{p}\right).
\]
Expanding the exponential and the logarithm of its expectation gives
\[
 \log\bigl(\unif e^{Q_{p;i,j}}\bigr)=\frac{k^2\rho_{1,p}(x_j)^2}{2p}
       +O_{k,t}\!\left(p^{-3/2}+\frac{\kappa_p(x_i)}{p}\right),
\]
with the same bound at the finitely many small primes by adjusting the constant. The errors sum to $O_{k,t}(1)$ because $\sum_p \kappa_p(x_i)/p\ll1$, and $\sum_p \rho_{1,p}(x_j)^2/p\le\log\log H+O(1)$. This proves \eqref{full-tilt} without any independence assumption between the two sums within a block.

We first estimate the contribution from curves in $\mathcal U(H)$ for which block $1$ fails or the rank exceeds $B_{\mathrm{rk}}/\beta_1$. For the block test, apply Lemmas~\ref{full-crt} and \ref{full-coarse} to $(G_{1,j}/M_1)^{2\lfloor\log\log H\rfloor}$ for each $j\ge1$. Each factor has degree times cutoff exponent at most $2\delta$, since its primes are all at most $x_1$. Summing the event bounds over $j$ gives box probability
\[
 O\bigl(J[(C/K^2)^{\lfloor\log\log H\rfloor}+H^{-1/4}]\bigr).
\]
For rank at scale $1$, use $(\beta_1 R_{\mathrm{pr}}(x_1)/c_{\mathrm{rk}})^{2m_1}$ by \eqref{rank-fail}, with $m_i\coloneqq\lfloor c/\beta_i\rfloor$ and $c=\eta_0/10$. The degree times cutoff exponent is at most $2c$, and the probability bound is $O((C\beta_1)^{m_1}+H^{-1/4})$. Since $\beta_1=\delta/(\log\log H)$, this is $O_A((\log H)^{-A})$ for every fixed $A>0$. Taking $K$ large makes the combined probability $O_k(e^{-A_1\log\log H})$ for any prescribed $A_1$. By Cauchy--Schwarz and \eqref{full-coarse-moment}, we can take $A_1$ large enough that this part of \eqref{full-centered-moment} is $O_k(1)$.

If all tests pass, \eqref{all-rank-point} and the polynomial bound give $(\log H)^{k/2}(H^{-1/12}\#\Sha(E/\Q))^{k}\ll_k e^{kD_*/\beta_J}\Pi_J$. Positivity permits averaging over the box. Transfer and \eqref{full-tilt} at $t=0$ bound the contribution by $O_k(e^{k^2\tfrac12\log\log H})$, because $\beta_J>\beta_*/2$.

For the remaining curves let $i\ge2$ be the first scale at which the block test or the rank test fails. At the preceding scale both tests passed and all earlier blocks passed, so $(\log H)^{k/2}(H^{-1/12}\#\Sha(E/\Q))^{k}\ll_k e^{kD_*/\beta_{i-1}}\Pi_{i-1}$. The indicator of a failure at block $i$ is bounded by $\sum_{j\ge i}(G_{i,j}/M_i)^{2m_i}$. For each $j$ the product with $\Pi_{i-1}$ is nonnegative and transfers by Lemma~\ref{full-crt}. In the independent model the new block is independent of $\Pi_{i-1}$, so Lemma~\ref{full-coarse} and \eqref{full-tilt} give
\begin{equation}\label{full-bad-block}
 \mathbb E_{\mathsf B}\bigl[\Pi_{i-1}(G_{i,j}/M_i)^{2m_i}\bigr]
 \ll_k e^{k^2\tfrac12\log\log H}(C m_i/M_i^2)^{m_i}+O(H^{-1/4}).
\end{equation}
If $\beta_*\le c/2$, then $m_i\ge c/(2\beta_i)$. Since $m_i/M_i^2\le c\sqrt{\beta_i}$, choosing $\beta_*$ sufficiently small makes the power in \eqref{full-bad-block} at most $e^{-(2kD_*+2)/\beta_i}$.

If the rank test fails at $i$, the exponential weight is at most $C_k e^{kD_*/\beta_{i-1}}\Pi_{i-1}$ for a fixed $C_k\ge0$. By \eqref{rank-fail} the indicator is bounded by $(\beta_i R_{\mathrm{pr}}(x_i)/c_{\mathrm{rk}})^{2m_i}$. This power is not independent of the preceding blocks, so we first transfer its product with $\Pi_{i-1}$. For the independent expectation, the exponential series gives $|q'|^{2m}\le(2m)!t^{-2m}(e^{tq'}+e^{-tq'})$ for $t>0$. Applying \eqref{full-tilt} at both signs yields
\[
 \unif[\Pi_{i-1}(\beta_i R_{\mathrm{pr}}(x_i)/c_{\mathrm{rk}})^{2m_i}]
 \ll_{k,t} e^{k^2\tfrac12\log\log H}(2m_i)!\left(\frac{\beta_i}{c_{\mathrm{rk}}t}\right)^{2m_i}.
\]
Choose a fixed $t>0$ such that $\log(c_{\mathrm{rk}}t/(2c))\ge(2kD_*+2)/c$. By $(2m_i)!\le(2m_i)^{2m_i}$ and $2m_i\beta_i\le2c$, the factorial and the following power together are bounded by $(2c/(c_{\mathrm{rk}}t))^{2m_i}$. Since $2m_i\ge c/\beta_i$, this is at most $e^{-(2kD_*+2)/\beta_i}$. The rank test thus gives the same saving as the block test without requiring a higher moment of the preceding blocks.

We now check the sizes of the polynomials used for transfer. Fix $c$ and choose $K,t$ as above, then choose $C'_k,L_0$ for the polynomial estimates at $0,\pm t$. Take $\beta_*\le\min(1/2,c/2,c_{\mathrm{rk}})$ sufficiently small for \eqref{full-bad-block} and so that $\sum_{l\ge2}n_{\mathrm{tr},l}\beta_l\ll_k\beta_*^{1/4}\le\eta_0/4$ by dyadic summation. Finally choose $\delta$ so that $2\delta\le\eta_0$ and $(L_0+2)\delta\le\eta_0/4$. Then $n_{\mathrm{tr},1}\beta_1\le\eta_0/4$. Even with either even power used to bound a failure indicator, the sum of degrees times cutoff exponents is at most $\eta_0/2+2c<\eta_0$. All cutoffs tend to infinity, and all scalars in the ordinary powers are at most one for large $H$. This verifies every use of Lemma~\ref{full-crt}; in particular the weights are polynomials at the point of transfer, and the exponential estimate is used only in the independent model.

Since $\beta_{i-1}=\beta_i/2$, multiplying the main term for either failure by $e^{kD_*/\beta_{i-1}}$ leaves a factor $e^{-2/\beta_i}$. There are at most $J-i+2$ terms at scale $i$, counting the possible block comparisons and the rank test. The sum $\sum_{i=2}^J(J-i+2)e^{-2/\beta_i}$ is $O(1)$ since $\beta_i\le\beta_*2^{-(J-i)}$. The transfer errors total $O_k(J^2 H^{-1/4}e^{kD_*\log\log H/\delta})=o(1)$. Combining these bounds proves \eqref{full-centered-moment}.
\end{proof}

\begin{proof}[Proof of the upper bound in \eqref{actualmoments}]
The ratio $\#\mathsf B_H/\#\calE(H)$ is bounded by the population count in Section~\ref{normsect}. Dividing \eqref{full-centered-moment} by $(\log H)^{k/2}$ gives a contribution $O_k((\log H)^{k(k-1)/2})$ to the full-family mean of $H^{-k/12}(\#\Sha(E/\Q))^k$ from $\mathcal U(H)$. By Proposition~\ref{large-conductor}, the complement has relative size $O(H^{-5/24})$, and there the pointwise bound gives $H^{-k/12}(\#\Sha(E/\Q))^k\ll_{k,\varepsilon}H^{k\varepsilon}$. Choosing $k\varepsilon<5/24$ shows that its weighted contribution is $O_{k,\varepsilon}(H^{-5/24+k\varepsilon})$, which is absorbed by $(\log H)^{k(k-1)/2}$ even if $k(k-1)/2<0$. Multiplying by $H^{k/12}$ proves the upper bound in \eqref{actualmoments}.
\end{proof}
\section{Distribution of Tate--Shafarevich group orders}\label{allrank-tail}
We prove the Gaussian upper bound for the group orders in the full height family. Outside a small exceptional set, the regulator offsets the rank term in the leading-coefficient bound. For the distributional comparison we retain both the short linear prime sum and the remaining linear and prime-square terms, using different moment orders for the two parts.

\subsection{Reduction to a prime sum}
We first bound the centered logarithm of the normalized order on curves of large conductor and small rank.

\begin{lemma}\label{full-typical}
Fix $D_{\mathrm{tail}}\ge\max(10^4,100/c_{\mathrm{reg}})$, with $c_{\mathrm{reg}}$ from \eqref{large-regulator}, and take
\[
 U=D_{\mathrm{tail}}\frac{\log\log\log H}{\log\log\log\log H},\qquad x=H^{1/U}.
\] Outside a proportion $O(H^{-5/24}+(\log\log H)^{-3})$ of $\calE(H)$, one has $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+O(U)$, with a uniform constant.
\end{lemma}

\begin{proof}
By Proposition~\ref{large-conductor}, the curves outside $\mathcal U(H)$ account for a proportion $O(H^{-5/24})$. To bound the second exceptional set, put $R_{\mathrm{cut}}\coloneqq\lceil48(\log\log\log H)/(\log\log\log\log H)\rceil$. Applying Heath-Brown's estimate with elliptic RH \cite[Theorem~2]{hb} bounds the proportion of curves of analytic rank at least $R_{\mathrm{cut}}$ in the primitive box $|a|\le H^{1/3}$, $|b|\le H^{1/2}$ by $O((3R_{\mathrm{cut}}/2)^{-R_{\mathrm{cut}}/12})$, with an absolute constant. That box contains $\calE(H)$ and has $O(H^{5/6})$ curves, while $\#\calE(H)\asymp H^{5/6}$ by Section~\ref{normsect}. Thus the same bound holds with the full height family as denominator. By Lemma~\ref{rankbridge}, analytic rank equals $r$, and
\[
 \frac{R_{\mathrm{cut}}}{12}\log(3R_{\mathrm{cut}}/2)=(4+o(1))\log\log\log H.
\]
In particular, the curves with $r\ge R_{\mathrm{cut}}$ account for a proportion $O((\log\log H)^{-3})$ of $\calE(H)$.

On $\mathcal U(H)$, for $0<r<R_{\mathrm{cut}}$, the regulator bound \eqref{large-regulator} and $\log x=(\log H)/U$ give
\[
 r\log\log x-\log\Reg_E
 \le r\log\bigl(r/(c_{\mathrm{reg}}U)\bigr)\le0.
\]
The last inequality uses $R_{\mathrm{cut}}\le49(\log\log\log H)/(\log\log\log\log H)<c_{\mathrm{reg}}U$ for large $H$. At rank zero the two terms on the left are both zero. By \eqref{conductor-discriminant}, the conductor term $(\log N_E)/\log x$ in \eqref{all-lead} is $O(U)$. When we center the logarithm of the normalized order using \eqref{order-conversion}, the drift changes by $\tfrac12(\log\log H-\log\log x)=\tfrac12\log U=O(U)$. The rank and conductor bounds together give $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+O(U)$ on the remaining curves.
\end{proof}

\subsection{Normal approximation on the box}
We compare the law of the entire prime sum on the box with that of a normal random variable. We use a higher Taylor order for the smaller primes, whose shorter range permits a comparison of moments up to that order.

\begin{lemma}\label{full-box-cdf}
With $U,x$ as in Lemma~\ref{full-typical}, let $z\coloneqq\log\log H$ and $y\coloneqq H^{1/(\log\log H)}$. There are deterministic $m_{\mathrm{tail}}=O(1)$ and $v=\log\log H-\log U+O(1)>0$ such that the distribution function of $(G(x)-m_{\mathrm{tail}})/\sqrt v$ under the uniform law on $\mathcal P_z$ differs uniformly from $\Phi=1-\bar\Phi$ by $O(U/\sqrt{\log\log H})$. This comparison is unconditional.
\end{lemma}

\begin{proof}
Use the weights $\rho_x(n)=n^{-1/\log x}(1-\log n/\log x)_+$ from \eqref{prime-cutoff-weight}, and put $\lambda_p\coloneqq a_p/\sqrt p$ with $a_p$ as in \eqref{full-local}. Since $y<x$ for large $H$, we write $G(x)=W_{\mathrm{s}}+W_{\mathrm{r}}$, where
\begin{equation}\label{full-two-sums}
 \begin{aligned}
 W_{\mathrm{s}}&\coloneqq\sum_{5\le p\le y}\rho_x(p)\frac{\lambda_p}{\sqrt p},\\
 W_{\mathrm{r}}&\coloneqq\sum_{y<p\le x}\rho_x(p)\frac{\lambda_p}{\sqrt p}
      +\sum_{5\le p\le\sqrt x}\rho_x(p^2)\frac{\lambda_p^2-2I_p+1}{2p}.
 \end{aligned}
\end{equation}
Write $W_{\mathrm{s}}^*,W_{\mathrm{r}}^*$ for the corresponding sums under the product law of Section~\ref{height-population}. The excluded residues at $p\le z$ have mass $\epsilon_p\coloneqq p^{-10}$, and we set $\epsilon_p\coloneqq0$ for $p>z$. On an excluded residue both coefficients vanish modulo $p$, so $I_p=0$ and the character sum for $a_p$ reduces to the sum of the quadratic character over all residues, giving $\lambda_p=0$. Conditioning therefore divides the first and second trace moments and the mean of $I_p$ by $1-\epsilon_p$. The trace identities in Lemma~\ref{full-coarse} give
\[
 \begin{gathered}
 \CondAv \lambda_p=0,\qquad
 \CondAv \lambda_p^2=\CondAv I_p=\frac{1-1/p}{1-\epsilon_p},\\
 \CondAv (\lambda_p^2-2I_p+1)=\frac{1/p-\epsilon_p}{1-\epsilon_p}.
 \end{gathered}
\]

The mean $m_{\mathrm{tail}}$ of $W_{\mathrm{s}}^*+W_{\mathrm{r}}^*$ is $O(1)$, since the linear terms have mean zero and the prime-square terms have means $O(p^{-2})$. For $5\le p\le x$, the variance of the linear term is $\rho_x(p)^2/p+O(p^{-2})$. The prime-square term has variance $O(p^{-2})$, and its covariance with the linear term is $O(p^{-3/2})$ by Cauchy--Schwarz. Independence across primes then gives
\[
 v=\sum_{5\le p\le x}\frac{\rho_x(p)^2}{p}+O(1)=\log\log H-\log U+O(1).
\]
For the second equality, $0\le1-\rho_x(p)^2\ll\log p/\log x$ on the indicated range. By Mertens' estimates, replacing $\rho_x(p)^2$ by $1$ changes the sum by $O(1)$ and yields $\log\log x+O(1)=\log\log H-\log U+O(1)$. In particular, $v\sim\log\log H$ and $v>0$ for large $H$.

We compare the mixed moments of the two sums up to orders $2m$ and $2n$, where
\[
 m\coloneqq2\lfloor\log\log H/1000\rfloor,\qquad
 n\coloneqq2\lceil10(\log\log\log H)/(\log\log\log\log H)\rceil.
\]
For $0\le i\le2m$ and $0\le j\le2n$, each monomial in $W_{\mathrm{s}}^iW_{\mathrm{r}}^j$ is determined by the residue pair modulo $q$, where $q$ is $M_z$ times the product of the distinct primes exceeding $z$ that occur in the monomial. Thus $q\le M_z y^i x^j$. When $q=o(H^{1/3})$, the counts in the two coordinates are $2A_H/q+O(1)$ and $2B_H/q+O(1)$ for each respective residue. Their product is $(4A_HB_H/q^2)(1+O(qH^{-1/3}))$, uniformly in the residue pair. After conditioning on the allowed residues, the probability of each allowed pair is therefore its uniform probability times $1+O(qH^{-1/3})$. By the Chinese remainder theorem, the uniform average over the allowed residues equals the corresponding model average.

The sums of the local supremum norms in $W_{\mathrm{s}}$ and $W_{\mathrm{r}}$ are $O(\sqrt y)$ and $O(\sqrt x)$, respectively. Indeed, the linear terms are $O(p^{-1/2})$ and the prime-square terms are $O(p^{-1})$. Multiplying the upper bound for the relative counting error by the sum of the monomial supremum norms bounds the mixed-moment discrepancy by
\begin{equation}\label{two-cutoff-crt}
 O(H^{-1/3}M_z C^{i+j}y^{3i/2}x^{3j/2})=O(H^{-1/4}).
\end{equation}
To verify the power saving, use $\log M_z\le6z\log z$ and $i+j=O(\log\log H)$. The exponent of $H$ beyond $-1/3$ is at most
\[
 \frac{3m}{\log\log H}+\frac{3n}{U}+o(1)
 \le0.006+\frac{60}{D_{\mathrm{tail}}}+o(1)<\frac1{12}.
\]
This bound also verifies the condition $q=o(H^{1/3})$ used in the residue counts.

The even moments needed for Taylor approximation follow from bounds on the centered local terms in the independent model. In $W_{\mathrm{s}}^*$ the sum of their squared bounds is $O(\log\log H)$. In $W_{\mathrm{r}}^*$ it is $O(\log\log\log H)$, because $\sum_{y<p\le x}p^{-1}=O(1+\log\log\log H-\log U)$ and the squared bounds for the prime-square terms are summable. For a centered variable bounded in modulus by $b_p$, convexity bounds its exponential moment at $t\in\R$ by $\cosh(tb_p)\le e^{t^2b_p^2/2}$. Independence and Markov's inequality at both signs give the tail bound $2\exp(-u^2/(2\sum_p b_p^2))$ for the absolute value of the centered sum at $u>0$. Integrating against $2d u^{2d-1}\,du$ gives an absolute moment of order $2d$ at most $2(2\sum_p b_p^2)^d d!$. Both model means are bounded. Adding them back and applying \eqref{two-cutoff-crt} to the even powers gives bounds $(C\log\log H m)^m$ and $(C \log\log\log H n)^n$ for the moments of orders $2m$ and $2n$ of the respective sums, under either law.

For real $w$ and integers $d\ge1$, Taylor's formula gives $|e^{\mathrm iw}-\exp_{d-1}(\mathrm iw)|\le |w|^d/d!$, where $\exp_{d-1}$ is the polynomial of degree $d-1$ defined in Section~\ref{approxsect}. For real $|s|\le1/U$, the even moment bounds give
\[
 \begin{aligned}
 \bigl\|e^{\mathrm isW_{\mathrm{s}}}-\exp_{m-1}(\mathrm isW_{\mathrm{s}})\bigr\|_2
 &\le (C|s|\sqrt{\log\log H/m})^m,\\
 \bigl\|e^{\mathrm isW_{\mathrm{r}}}-\exp_{n-1}(\mathrm isW_{\mathrm{r}})\bigr\|_2
 &\le (C|s|\sqrt{(\log\log\log H)/n})^n.
 \end{aligned}
\] These estimates hold under either law with the corresponding variables. At $|s|=1/U$ each base is $O((\log\log\log\log H)^{3/2}/(\log\log\log H))\le (\log\log\log H)^{-1/2}$ for large $H$. Since $m\ge n\ge20(\log\log\log H)/(\log\log\log\log H)$ and $(\log\log\log H)^{-n/2}\le(\log\log H)^{-10}$, the errors at general $s$ are bounded by $(\log\log H)^{-10}(|s|U)^m$ and $(\log\log H)^{-10}(|s|U)^n$, respectively.

Replacing the factors one at a time does not require independence between the two sums. The exponential factors have modulus one, while the $L^2$ norm of the first Taylor polynomial is at most one plus its approximation error. Cauchy--Schwarz therefore bounds the error in the product expectation by a constant times the sum of the two $L^2$ errors. For the product of the polynomials, the constant terms agree under the two laws and the other absolute coefficients have sum at most $e^{2|s|}-1$. By \eqref{two-cutoff-crt}, the difference of the polynomial expectations is $O(H^{-1/4}(e^{2|s|}-1))$. Integrating the resulting characteristic-function discrepancy against $ds/|s|$ on $|s|\le1/U$ gives $O(H^{-1/4}/U+(\log\log H)^{-10})$. Here $e^{2|s|}-1=O(|s|)$, and each positive power $(|s|U)^d$ has integral $2/d$ against this measure.

We next compare the centered model sum with a centered normal of variance $v$. Let $\widetilde T_p$ be the contribution at $p$ to $W_{\mathrm{s}}^*+W_{\mathrm{r}}^*$ minus its mean, and put $\sigma_{\mathrm{loc},p}^2\coloneqq\CondAv\widetilde T_p^2$. Then $|\widetilde T_p|\ll p^{-1/2}$ and $\sum_p \sigma_{\mathrm{loc},p}^2=v$. The third absolute moments of $\widetilde T_p$ and of a centered normal with variance $\sigma_{\mathrm{loc},p}^2$ are $O(p^{-3/2})$. Their first two moments agree, so Taylor expansion through order two bounds the difference of their characteristic functions by $O(|s|^3p^{-3/2})$. For an independent copy $\widetilde T_p^{\prime}$, we have $|s(\widetilde T_p-\widetilde T_p^{\prime})|\le1$ when $|s|\le1/U$ and $H$ is large. Thus $\cos u\le1-u^2/4$ on $[-1,1]$ gives
\[
 \left|\CondAv e^{\mathrm is\widetilde T_p}\right|^2
 =\CondAv \cos\bigl(s(\widetilde T_p-\widetilde T_p^{\prime})\bigr)\le1-s^2\sigma_{\mathrm{loc},p}^2/2.
\]
Both characteristic functions have modulus at most $e^{-s^2\sigma_{\mathrm{loc},p}^2/4}$. In the telescoping difference of the products, the factors at the primes other than $p$ thus contribute a bound $e^{-s^2(v-\sigma_{\mathrm{loc},p}^2)/4}$ to the term involving the local difference at $p$. Since $\sigma_{\mathrm{loc},p}^2\ll p^{-1}$ and $v\sim\log\log H$, we have $v-\sigma_{\mathrm{loc},p}^2\ge v/2$ for large $H$. Summing $p^{-3/2}$ yields a discrepancy $O(|s|^3e^{-vs^2/8})$, whose integral against $ds/|s|$ is $O(v^{-3/2})$.

Apply \eqref{cdf-smoothing} to the centered, normalized box sum and the standard normal, both of finite first absolute moment, with frequency cutoff $\sqrt v/U$. The substitution $t=s\sqrt v$ preserves $dt/|t|$, and the centering factor has modulus one. The two integrated discrepancies bound the characteristic-function integral. As $\Phi$ is Lipschitz, the remaining smoothing error is $O(U/\sqrt v)$. Since $v\sim\log\log H$, the sum of the three errors is $O(U/\sqrt{\log\log H})$.
\end{proof}

\subsection{The upper bound in the height family}
We transfer the normal approximation to the upper tail of the centered logarithm, keeping the full height family in the denominator.

\begin{proof}[Proof of \eqref{actualtail}]
Lemma~\ref{full-typical} gives a deterministic upper shift $d_0=O(U)$ such that $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\le G(x)+d_0$ outside a proportion $O(H^{-5/24}+(\log\log H)^{-3})$ of $\calE(H)$. Each nonexceptional curve satisfying $\log(H^{-1/12}\#\Sha(E/\Q))+\tfrac12\log\log H\ge V\sqrt{\log\log H}$ corresponds to a pair in $\mathcal P_z$ with $G(x)\ge V\sqrt{\log\log H}-d_0$. To include equality in the upper-tail event, we take the left limit of the box distribution function at the normalized threshold. The bound in Lemma~\ref{full-box-cdf} also holds for this left limit because $\Phi$ is continuous. Put $d_{\mathrm{sc}}\coloneqq\sqrt{\log\log H/v}$ and $d_{\mathrm{sh}}\coloneqq(d_0+m_{\mathrm{tail}})/\sqrt v$, so that the normalized threshold is $d_{\mathrm{sc}}V-d_{\mathrm{sh}}$. We obtain
\begin{multline}\label{full-tail-transfer}
 \mathbb P_{\calE(H)}\!\left(\log(H^{-1/12}\#\Sha(E/\Q))
       +\tfrac12\log\log H\ge V\sqrt{\log\log H}\right)\\
 \le \frac{\#\mathcal P_z}{\#\calE(H)}
 \left[\bar\Phi(d_{\mathrm{sc}}V-d_{\mathrm{sh}})+O\!\left(\frac{U}{\sqrt{\log\log H}}\right)\right]
 +O\!\left(H^{-5/24}+(\log\log H)^{-3}\right).
\end{multline}

The shift changes the normal tail by $O(|d_{\mathrm{sh}}|)=O(U/\sqrt{\log\log H})$ uniformly in $V$ because $\bar\Phi'$ is bounded. For large $H$ the dilation factor $d_{\mathrm{sc}}$ lies in $[1/2,2]$. On this interval, $\sup_{1/2\le a\le2,\,V\in\R}|V\bar\Phi'(aV)|<\infty$. The mean-value theorem in $a$ therefore bounds the difference between $\bar\Phi(d_{\mathrm{sc}}V)$ and $\bar\Phi(V)$ by $O(|d_{\mathrm{sc}}-1|)$ uniformly in $V$. The variance estimate gives $|d_{\mathrm{sc}}-1|\ll(1+\log U)/(\log\log H)$. Finally, \eqref{all-population-ratio} gives $\#\mathcal P_z/\#\calE(H)=1+O((\log\log H)^{-9}+H^{-1/3})$. Since $0\le\bar\Phi(V)\le1$, this ratio introduces only an additive error and leaves the coefficient of $\bar\Phi(V)$ equal to one. All errors in \eqref{full-tail-transfer} are $O(U/\sqrt{\log\log H})$. With $D_{\mathrm{tail}}$ fixed this gives \eqref{actualtail}, with the additive error $O(\log\log\log H/(\sqrt{\log\log H}\,\log\log\log\log H))$ on the right-hand side.
\end{proof}

\section{Conclusion}\label{conclusion}
The strong Birch--Swinnerton-Dyer theorem gives the arithmetic formula that relates the leading coefficient to the actual Tate--Shafarevich group order in every rank. The upper moment bound covers the full height family by controlling the contribution of curves of small conductor after weighting by their group orders. For the lower moment bound, disjoint ranges of rank-zero curves give the required contribution with the same full-family denominator. The lower estimate thus comes from rank zero, and the upper and lower exponents of $\log H$ are different.

The Gaussian estimate is a one-sided upper bound for the actual orders across all ranks. Its Gaussian term has coefficient one and its error is uniform and additive. Both upper bounds use the Riemann hypothesis for elliptic curve $L$-functions. The lower moment bound uses Dirichlet zero-freeness in addition.


\begin{thebibliography}{99}
\small

\bibitem{dir}
L.~Alp\"oge, with Claude, \emph{The Generalized Riemann Hypothesis for Dirichlet $L$-functions, in Lean~4}, readable edition, 2026, \url{https://github.com/lsernau/grh-lean/blob/main/grh/README.md#theorems}, Theorems, \nolinkurl{LFunction_ne_zero_of_half_lt_re}.

\bibitem{bs2}
M.~Bhargava and A.~Shankar, Binary quartic forms having bounded invariants, and the boundedness of the average rank of elliptic curves, \emph{Ann. of Math. (2)} \textbf{181} (2015), 191--242.

\bibitem{bs}
M.~Bhargava and A.~Shankar, Ternary cubic forms having bounded invariants, and the existence of a positive proportion of elliptic curves having rank~$0$, \emph{Ann. of Math. (2)} \textbf{181} (2015), 587--621.

\bibitem{brumer}
A.~Brumer, The average rank of elliptic curves.~I, \emph{Invent. Math.} \textbf{109} (1992), 445--472.

\bibitem{chandee}
V.~Chandee, Explicit upper bounds for $L$-functions on the critical line, \emph{Proc. Amer. Math. Soc.} \textbf{137} (2009), 4049--4063.

\bibitem{chen-goldstein-shao}
L.~H.~Y.~Chen, L.~Goldstein, and Q.-M.~Shao, \emph{Normal Approximation by Stein's Method}, Probability and Its Applications, Springer, Berlin, 2011.

\bibitem{cfkrs}
J.~B.~Conrey, D.~W.~Farmer, J.~P.~Keating, M.~O.~Rubinstein and N.~C.~Snaith, Integral moments of $L$-functions, \emph{Proc. London Math. Soc. (3)} \textbf{91} (2005), 33--104.

\bibitem{delaunay}
C.~Delaunay, Heuristics on Tate--Shafarevitch groups of elliptic curves defined over $\Q$, \emph{Experiment. Math.} \textbf{10} (2001), 191--196.

\bibitem{deligne}
P.~Deligne, La conjecture de Weil. II, \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{52} (1980), 137--252.

\bibitem{gallagher}
P.~X.~Gallagher, A large sieve density estimate near $\sigma=1$, \emph{Invent. Math.} \textbf{11} (1970), 329--339.

\bibitem{harper}
A.~J.~Harper, Sharp conditional bounds for moments of the Riemann zeta function, preprint (2013), arXiv:1305.4618.

\bibitem{hb}
D.~R.~Heath-Brown, The average analytic rank of elliptic curves, \emph{Duke Math. J.} \textbf{122} (2004), 591--623.

\bibitem{helfven}
H.~A.~Helfgott and A.~Venkatesh, Integral points on elliptic curves and $3$-torsion in class groups, \emph{J. Amer. Math. Soc.} \textbf{19} (2006), 527--550.

\bibitem{huang}
B.~Huang, The first moment of elliptic curve $L$-functions in the height family, Hexagon preprint 2612.06050v1, 22 December 2026, \url{https://hexagonmath.org/2612.06050v1}.

\bibitem{katz}
N.~M.~Katz, \emph{Gauss sums, Kloosterman sums, and monodromy groups}, Annals of Mathematics Studies, vol.~116, Princeton University Press, Princeton, NJ, 1988.

\bibitem{ks}
J.~P.~Keating and N.~C.~Snaith, Random matrix theory and $L$-functions at $s=1/2$, \emph{Comm. Math. Phys.} \textbf{214} (2000), 91--110.

\bibitem{mazur}
B.~Mazur, Modular curves and the Eisenstein ideal, \emph{Inst. Hautes \'Etudes Sci. Publ. Math.} \textbf{47} (1977), 33--186.

\bibitem{mod}
C.~Breuil, B.~Conrad, F.~Diamond and R.~Taylor, On the modularity of elliptic curves over $\Q$: wild $3$-adic exercises, \emph{J. Amer. Math. Soc.} \textbf{14} (2001), 843--939.

\bibitem{strongbsd}
OpenAI, The strong Birch and Swinnerton-Dyer conjecture for elliptic curves over $\Q$, OpenAI Math Release preprint, 25 December 2026.

\bibitem{erh}
OpenAI, The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers, preprint, 19 December 2026, \url{https://github.com/openai/math/tree/main/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026}.

\bibitem{petsche}
C.~Petsche, Small rational points on elliptic curves over number fields, \emph{New York J. Math.} \textbf{12} (2006), 257--268.

\bibitem{pnas}
Z.~Rudnick and K.~Soundararajan, Lower bounds for moments of $L$-functions, \emph{Proc. Natl. Acad. Sci. USA} \textbf{102} (2005), 6837--6838.

\bibitem{ppvw}
J.~Park, B.~Poonen, J.~Voight, and M.~M.~Wood, A heuristic for boundedness of ranks of elliptic curves, \emph{J. Eur. Math. Soc.} \textbf{21} (2019), 2859--2903.

\bibitem{rs-cont}
M.~Radziwi\l\l{} and K.~Soundararajan, Continuous lower bounds for moments of zeta and $L$-functions, \emph{Mathematika} \textbf{59} (2013), 119--128.

\bibitem{rs}
M.~Radziwi\l\l{} and K.~Soundararajan, Moments and distribution of central $L$-values of quadratic twists of elliptic curves, \emph{Invent. Math.} \textbf{202} (2015), 1029--1068; arXiv:1403.7067.

\bibitem{saito}
T.~Saito, Conductor, discriminant, and the Noether formula of arithmetic surfaces, \emph{Duke Math. J.} \textbf{57} (1988), 151--173.

\bibitem{aec}
J.~H.~Silverman, \emph{The arithmetic of elliptic curves}, second ed., Graduate Texts in Mathematics, vol.~106, Springer, Dordrecht, 2009.

\bibitem{silverman-advanced}
J.~H.~Silverman, \emph{Advanced topics in the arithmetic of elliptic curves}, Graduate Texts in Mathematics, vol.~151, Springer-Verlag, New York, 1994.

\bibitem{sound}
K.~Soundararajan, Moments of the Riemann zeta function, \emph{Ann. of Math. (2)} \textbf{170} (2009), 981--993.

\bibitem{sy}
K.~Soundararajan and M.~P.~Young, The second moment of quadratic twists of modular $L$-functions, \emph{J. Eur. Math. Soc.} \textbf{12} (2010), 1097--1116.

\bibitem{tate}
J.~Tate, Algorithm for determining the type of a singular fiber in an elliptic pencil, in \emph{Modular Functions of One Variable IV}, Lecture Notes in Math. \textbf{476}, Springer, 1975, 33--52.

\bibitem{young}
M.~P.~Young, On the nonvanishing of elliptic curve $L$-functions at the central point, \emph{Proc. London Math. Soc. (3)} \textbf{93} (2006), 1--42.

\end{thebibliography}
\end{document}